\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,array}
\usepackage[a4paper,top=28mm,bottom=28mm,left=30mm,right=30mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{EPIblue}{RGB}{23,67,103}
\definecolor{EPIgreen}{RGB}{0,90,83}
\definecolor{EPIochre}{RGB}{154,69,21}
\usepackage[bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
            colorlinks,linkcolor=EPIblue,citecolor=EPIgreen,urlcolor=EPIgreen]{hyperref}
\usepackage{bookmark}
\hypersetup{bookmarksdepth=2}
\newcommand{\epigroup}[1]{\par\addvspace{3.4pt}\noindent
  \textcolor{EPIgreen}{\textbf{#1}}\par\nobreak}
\newcommand{\readinggroup}[1]{\addtocontents{toc}{\protect\epigroup{#1}}}

\newcommand{\guidehead}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\guide}[1]{\guidehead{#1.}}
\newcommand{\examplemark}{\llap{\textcolor{EPIochre}{\rule[-.25ex]{1.9pt}{1.95ex}}\hspace{5pt}}}
\newcommand{\worked}[2]{\par\medskip\noindent\examplemark
  \hypertarget{ex-#1}{\strut}\hyperlink{ex-index}{\textbf{#2.}}\enspace}
\newcommand{\exref}[2]{\hyperlink{ex-#1}{#2}}
\hypersetup{pdfauthor={Han Zhou},pdftitle={Exact Plane Interpolation II: Biran-Type Gluing and Collisions of Fat Points},pdfsubject={Gluing linear systems and collisions of fat points},pdfkeywords={Biran-type gluing, collisions of fat points, exact degeneration, Lean 4}}
\allowdisplaybreaks[2]

\newtheorem{introresult}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\PP}{\mathbb P}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\one}{\mathbf{1}}
\newcommand{\calO}{\mathcal O}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\jetlen}{\mathsf{j}}
\newcommand{\repl}{\mathcal P}
\newcommand{\strictE}{\widetilde E}
\newcommand{\Iev}{I_{\mathrm e}}
\newcommand{\Iodd}{I_{\mathrm o}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\cK}{\mathcal K}
\newcommand{\cC}{\mathcal C}
\newcommand{\mm}{\mathbf m}
\numberwithin{equation}{section}

\title[Exact Plane Interpolation II: gluing and collisions]{Exact Plane Interpolation II:\\
Biran-Type Gluing and Collisions of Fat Points}
\author{Han Zhou}
\address{Independent researcher}
\email{hanzhou092@gmail.com}
\date{1 January 2027}
\AddToHook{cmd/@settitle/before}{\global\topskip=14pt\relax}
\begin{document}
\begin{abstract}
We prove a Biran-type gluing theorem for linear systems of plane
curves with prescribed multiplicities at very general points.
Call an open cone of positive weights \emph{asymptotically exact}
if, on each compact set of directions in the cone, all sufficiently
large integral multiplicity vectors give the expected dimension in
every degree. Given two such cones, we may replace one weight in
the first by any block of weights in the second whose squares add
up to the square of the original weight. The resulting cone is
again open and asymptotically exact.

The proof rests on a finite gluing criterion for fat points on
smooth complex projective surfaces. For several simultaneous
replacements we compute the dimension of the space of matching
sections for general gluing maps. Applying the cone theorem to
the ten-point result of Part~I gives explicit bounds at nineteen
points.

At four points, equal multiplicities give the expected dimension
in every degree, yet no open cone is asymptotically exact. To
vary the four multiplicities independently, we use \emph{exact
degeneration} to track all Taylor degrees at once. For simultaneous
collisions of groups of four points, we give a criterion for
asymptotic exactness in terms of nefness and intersection numbers
on a marked blow-up of the plane.
\end{abstract}
\maketitle
\raggedbottom
\pdfbookmark[1]{Contents}{contents}
{\fontsize{9.7}{11.1}\selectfont
\tableofcontents
\medskip
\par\smallskip\noindent\textbf{\hyperref[sec:proofmap]{Proof map}}\enspace
\hyperref[sec:proofmap]{p.~\pageref*{sec:proofmap}}\quad
Gluing (Thms.~\ref{thm:finite}, \ref{thm:transport}, \ref{thm:multi})\quad
Quartets (Thms.~\ref{thm:oddtest}, \ref{thm:nefquart}, \ref{thm:asym})
\par\smallskip\noindent\examplemark\hypertarget{ex-index}{\textbf{Examples.}}\enspace
\exref{four}{Four double points} (\S\ref{sec:intro}),
\exref{septic}{a septic} and \exref{grouping}{two groupings} (\S\ref{sec:defect}),
\exref{nineteen}{nineteen points} (\S\ref{proof:transport}),
\exref{sextic}{a sextic} and \exref{lifts}{its first differential} (\S\ref{sec:sextic}),
\exref{orders}{residual multiplicities} (\S\ref{sec:symbol}),
and \exref{return}{the sextic by ranks} (\S\ref{sec:matching}).\par}
\clearpage

\section{What changes when a point splits?}\label{sec:intro}
Vanishing to order four at a point prescribes ten Taylor
coefficients. Four double points prescribe twelve. Yet the
sum of the squares of the multiplicities is the same, $4^2=4\cdot2^2$.
Where do the two extra conditions go when the points coalesce?

Blow up the center and attach a plane along the exceptional curve.
On the outer surface a section vanishing to order at least four
restricts to a binary quartic on the exceptional curve. On the
attached plane a quartic double at four general points restricts
to a member of a three-dimensional space of binary quartics
(\exref{four}{the calculation below}). Matching the two restrictions
therefore imposes two linear conditions on the five coefficients
of the outer quartic. Sections vanishing to order at least five satisfy
both conditions automatically.

Theorem~\ref{thm:finite} gives a finite test for one replacement.
On the outer surface it asks for the ranks at two adjacent multiplicities,
four and five in this example. Theorem~\ref{thm:transport} turns
this test into a rule for combining asymptotically exact open
cones of plane multiplicities. Both results are independent of Part~I.

At several centers all traces come from one outer section.
Theorem~\ref{thm:multi} counts the sections that match for general
identifications of the lines. In degree seven, \exref{grouping}{two
groupings} of the same points give different counts. When the count
is too large, we use \emph{exact degeneration} to test one outer
section in every Taylor degree at all centers. We then ask which
limiting sections lift to first order. In the \exref{sextic}{sextic of
Section~\ref*{sec:sextic}}, two sections survive every limiting
equation, but neither survives the first differential.

\guide{Surfaces and divisor classes}
We work over $\CC$. Let $X$ be a smooth projective integral surface
with canonical class $K_X$. Write $N^1(X)_{\RR}$ for the space of
real divisor classes modulo numerical equivalence. For two classes
$A,C\in N^1(X)_{\RR}$ we write $AC$ for their intersection number
$A\cdot C$ and $A^2$ for the self-intersection of $A$. For a curve $C$ we denote its class by $[C]$ and write
$AC$ for $A\cdot[C]$ when the meaning is clear.
We abbreviate $K_X$ to $K$ when the surface is clear.

For a divisor $A$ on $X$ we write
\[
 h^q_X(A)=h^q(X,A)=\dim H^q(X,\calO_X(A)),\qquad
 \chi(A)=\sum_{q=0}^2(-1)^q h^q_X(A).
\]
We identify a divisor with its line bundle in cohomology and omit
$X$ when clear. Put $[x]_+=\max(x,0)$. When $h^2(A)=0$, we call
the system \emph{exact} if $h^0(A)=[\chi(A)]_+$ and \emph{special}
if $h^0(A)>[\chi(A)]_+$. All dimensions of spaces of sections are
vector-space dimensions. The system is \emph{empty} if $h^0(A)=0$.

\guide{Points and multiplicities}
On an irreducible parameter space, \emph{general} means on a
nonempty Zariski open subset and \emph{very general} means outside
a countable union of proper closed subsets. We call points of the original
surface \emph{ordinary} to distinguish them from infinitely near points. A multiplicity
$m\in\ZZ_{\ge0}$ at a point $p$ requires the section to vanish
modulo $\mathfrak m_p^m$, where $\mathfrak m_p$ is the maximal
ideal of $\calO_{X,p}$. The length
\[
 \jetlen(m)=\dim_{\CC}(\calO_{X,p}/\mathfrak m_p^m)=m(m+1)/2
\]
counts the Taylor coefficients of total degree less than $m$.
Multiplicity zero imposes no condition. For distinct points
$p_i$ with multiplicities $m_i$, the \emph{jet evaluation map}
sends a section to its residue classes at the $p_i$. Its target
has dimension $\sum_i\jetlen(m_i)$. As in Part~I we use
$\jetlen$ for the function denoted by $\lambda$ in Parts~III--V.
In Riemann--Roch calculations we also use the polynomial value
$\jetlen(-1)=0$.

If $\pi\colon X'\to X$ blows up $p$ with exceptional curve $E$,
the sections of $A$ satisfying this condition correspond to the
sections of $\pi^*A-mE$ on $X'$. We usually write $A-mE$,
suppressing the pullback along $\pi$. On a sequence of blow-ups
the same convention gives the total transform of each earlier
exceptional divisor.

\newpage
\subsection{One replacement}
Let $D_0$ be a line bundle on a smooth projective integral
surface $Y$. We want to impose multiplicities
$\mm_{\mathrm{in}}=(m_1,\ldots,m_s)\in\ZZ_{\ge0}^s\setminus\{0\}$
at $s$ very general points of $Y$. We specialize the points to
one center $p\in Y$. The degeneration has two components.
The outer component is $Y'=\operatorname{Bl}_pY$, with exceptional
curve $E$. The inner component is obtained by blowing
up a plane at distinct affine points
$q_1,\ldots,q_s$. Denote this blow-up by $B$, the pullback of a
line by $H_B$ and the exceptional curves by $F_\nu$. The line
at infinity on $B$ is identified with $E$ on $Y'$.

For an integral twist $\ell\ge0$ the two divisor classes are
\[
 D_{\mathrm{out}}(\ell)=D_0-\ell E\quad\text{on }Y',\qquad
 D_{\mathrm{in}}(\ell)=\ell H_B-\sum_{\nu=1}^s m_\nu F_\nu
        \quad\text{on }B .
\]
We call the restriction of a section to the common line its
\emph{trace}. On both sides this is a binary form of degree $\ell$,
a homogeneous polynomial of degree $\ell$ in two variables.
On $Y'$ the trace records the degree-$\ell$ Taylor term at $p$.
Its kernel consists of sections vanishing to order at least $\ell+1$.

The total length $T$ of the group determines the \emph{critical
twist} $k$ and the remainder $a$ by
\begin{equation}\label{eq:critical}
 T=\sum_\nu\jetlen(m_\nu),\qquad
 \jetlen(k)\le T<\jetlen(k+1),\qquad a=T-\jetlen(k).
\end{equation}
Thus $k\ge1$ and $0\le a<k+1$.
Emptiness on $B$ in degree $k-1$ makes the trace in degree $k$
injective. If jet evaluation in degree $k$ is surjective as well,
the trace image has codimension $a$. On $Y'$ the multiplicities
$k$ and $k+1$ give the source and kernel of restriction,
respectively. The proof in Section~\ref{sec:defect} uses the
one-line case of Theorem~\ref{thm:multi}.

\begin{introresult}[Finite gluing]\label{thm:finite}
Assume $h^2(Y,D_0)=0$ and suppose
\[
 h^0(D_{\mathrm{in}}(k-1))=0,\quad h^1(D_{\mathrm{in}}(k))=0,\quad
 h^0(D_{\mathrm{out}}(\ell))=[\chi(D_0)-\jetlen(\ell)]_+
 \quad(\ell=k,k+1).
\]
Then on the blow-up of $Y$ at $s$ very general points, with new
exceptional classes $F_\nu$, one has
\[
 h^0\left(D_0-\sum_\nu m_\nu F_\nu\right)=[\chi(D_0)-T]_+ .
\]
If $a=0$ the hypothesis at $\ell=k+1$ can be omitted.
In that case $h^0(D_{\mathrm{in}}(k-1))=0$ already implies the
second inner hypothesis.
\end{introresult}

\begin{samepage}
\worked{four}{Four double points}
In the opening example $T=12$, $k=4$ and $a=2$. To check the inner hypotheses,
take four general points and a smooth conic $Q$ through them. A cubic
double at all four would meet $Q$ at least eight times, so it would
contain $Q$. The residual line cannot pass through all four. A quartic
double at the four points restricts on $Q$ to a section of degree
eight with eight prescribed zeros, giving at most one dimension.
The kernel consists of $Q$ times a conic through the four points and
has dimension two. The lower bound $15-12=3$ is therefore attained.
Restriction to the attaching line is injective by the cubic calculation.
The possible traces thus form a three-dimensional subspace of the
five-dimensional space of binary quartics. The
\exref{square}{calculation on the unit square} in Section~\ref{sec:family}
identifies the two missing coefficients.\par
\end{samepage}

\guide{Several replacements}
With two attaching lines we may raise either multiplicity,
both or neither. Raising both measures the common
kernel, which the individual dimensions need not determine.
For general gluing maps Theorem~\ref{thm:multi} gives the
central dimension as a maximum over subsets of the lines.
Semicontinuity then gives an upper bound on the general fiber.
One configuration attaining the expected dimension suffices.

\newpage
\subsection{Transport of open cones}
We now apply Theorem~\ref{thm:finite} to plane curves, varying
the multiplicities in two families of exact systems.

\guide{Plane systems}
Recall the notation of Part~I. Let $X_n$ be the blow-up of
$\PP^2$ at $n$ ordered very general points $x_1,\ldots,x_n$.
Write $H$ for the pullback of a line and $E_i$ for the exceptional
divisor over $x_i$. For degree $d$ and multiplicity vector
$\mm=(m_1,\ldots,m_n)$ put
\[
 D(d;\mm)=dH-\sum_{i=1}^n m_i E_i,\qquad K=-3H+\sum_{i=1}^n E_i .
\]
A marking tracks $H$ and the ordered $E_i$ as the points vary.
On successive blow-ups we use total transforms. Superscripts in
lists denote repetition.

\guide{Exact interpolation}
For $d\in\ZZ_{\ge0}$ and $\mm\in\ZZ^n_{\ge0}$, write $D=D(d;\mm)$.
The jet evaluation map
\[
 H^0(\PP^2,\calO(d))\longrightarrow
 \bigoplus_{i=1}^n\calO(d)_{x_i}/\mathfrak m_{x_i}^{\,m_i}\calO(d)_{x_i}
\]
has kernel $H^0(X_n,\calO(D))$. Its source has dimension
$N_d=\binom{d+2}{2}=\jetlen(d+1)$ and its $i$th target summand
has dimension $\jetlen(m_i)$. By Riemann--Roch the source
dimension minus the target dimension is $\chi(D)=1+(D^2-KD)/2$. Thus the map has maximal
rank precisely when the system is exact, that is, when
\begin{equation}\label{eq:formula}
 h^0_{X_n}(D)=[\chi(D)]_+
       =\left[N_d-\sum_{i=1}^n\jetlen(m_i)\right]_+ .
\end{equation}
Since $K-D$ has negative plane degree, $h^2(D)=0$ by Serre
duality. Equivalently, exactness means $h^1(D)=[-\chi(D)]_+$.
In projective dimensions this gives
$\dim|D|=\max\{-1,\chi(D)-1\}$, taking $\dim\varnothing=-1$.
One very general configuration works for all integral systems
and all labelings (Remark~\ref{rem:general}).

\guide{When SHGH requires a correction}
Recall the Segre--Harbourne--Gimigliano--Hirschowitz
conjecture (SHGH) as in \cite[Section~1]{I}. A smooth rational
curve $C$ of square $-1$ is called \emph{exceptional}. If
$|D|\ne\varnothing$ and $DC=-q$ with $q\ge2$, then $qC$ is fixed.
Indeed, writing a member as $bC+Z$ with $C$ absent from $Z$ gives
$-q=-b+ZC\ge-b$. Removing $qC$ preserves $h^0$ and, by
adjunction, increases $\chi$ by $\binom q2$. The residual class has
nonnegative plane degree, so the system is special. SHGH \cite{Gim,Har,HirSHGH,Seg}
predicts the converse at very general points. Every special
system should be $(-1)$-special, with $DC\le-2$ for some
exceptional $C$ \cite[Conjecture~1.1]{CMten}. Thus wherever we
prove \eqref{eq:formula}, SHGH holds without correction.

\guide{Testing all degrees}
We call the list $\mm$ \emph{exact} if \eqref{eq:formula} holds
for every integer $d\ge0$. For $T=\sum_i\jetlen(m_i)>0$ it
suffices to test the two \emph{critical degrees}
\[
 d_+=\min\{d\ge0:N_d\ge T\},\qquad d_-=d_+-1 .
\]
Test injectivity at $d_-$ and surjectivity at $d_+$, with
$N_{-1}=h^0(\PP^2,\calO(-1))=0$ if $T=1$. Multiplication by a line
missing the points propagates these ranks down and up,
respectively. For $k,a$ as in \eqref{eq:critical}, we have
$(d_-,d_+)=(k-1,k)$ if $a>0$. If $a=0$, then $d_+=k-1$ and
it suffices to check that the map in this degree is an isomorphism.
In this equality case \cite[formula~(2)]{Z36} calls the same
degree $d_-$. Both conventions give the same test.

\guide{The weight sphere}
For $\mm\ne0$ recall the scale $R=\|\mm\|_2$ and the direction
$u=\mm/R$ of Part~I. Write
\[
 \Omega_n=\{u\in\RR_{>0}^n:\|u\|_2=1\},\qquad
 e_n=\one/\sqrt n,\qquad \one=(1,\ldots,1).
\]
Here $\Omega_n$ is the \emph{weight sphere} and $e_n$ its equal
direction. Allowing zero weights gives the closure
$\overline{\Omega}_n$. We use chordal distance $\|u-u'\|_2$. Parts~IV and~V write $w$ for $u$.
Extending $D(d;\mm)$ linearly to real coefficients gives
$D(1;u)^2=0$. We call a nonzero class of square zero
\emph{isotropic} or \emph{null}.

\newpage
\guide{Exactness on cones}
A direction $u\in\Omega_n$ is \emph{exact at every integral scale}
if $Ru$ is exact for every $R>0$ with $Ru\in\ZZ^n$. The norm
$R$ need not be integral. Identify a nonempty open set
$U\subseteq\Omega_n$ with the cone of its positive multiples.
It is \emph{asymptotically exact} if each compact
$\mathcal A\subseteq U$ admits a threshold $M(\mathcal A)$
such that every integral list with $u\in\mathcal A$ and
$R\ge M(\mathcal A)$ is exact.

\begin{samepage}
\begin{introresult}[Transport of open cones]\label{thm:transport}
Let $U_r\subseteq\Omega_r$ and $U_s\subseteq\Omega_s$ be asymptotically exact cones. Then
\[
 \begin{split}
 U_r\times U_s&\longrightarrow \Omega_{r+s-1},\\
 ((w_1,\ldots,w_{r-1},\alpha),(b_1,\ldots,b_s))
    &\longmapsto (w_1,\ldots,w_{r-1},\alpha b_1,\ldots,\alpha b_s)
 \end{split}
\]
is a diffeomorphism onto an open asymptotically exact cone. A
sufficient threshold on compact sets is given in
\eqref{eq:threshold}.
\end{introresult}
\end{samepage}

The inverse recovers $\alpha$ as the block norm and divides the block
by $\alpha$. On nef inputs the map is the degree-one case of
\cite[Theorem~4.2.2]{Zth}. Proposition~\ref{prop:nef} gives nefness
after insertion. Corollary~\ref{cor:limit} recovers nefness of the
components from subquadratic growth of the matching dimension for
arbitrary gluing maps.

\guide{Why openness enters the proof}
Let $\mm_{\mathrm{in}}$ be the last $s$ entries of an integral
list of norm $R$. Its block norm $x=\|\mm_{\mathrm{in}}\|_2$
and its length $T$ play different roles. Replacing the block by $x$
preserves the sum of squares, hence the self-intersection, and
commutes with rescaling. On the weight sphere this gives the outer
weight $\alpha=x/R$. The length
$T=(x^2+\|\mm_{\mathrm{in}}\|_1)/2$ also involves the sum of
the multiplicities. Matching lengths would send $(1,2,2)$ to
$(1,3)$ since $2\jetlen(2)=\jetlen(3)$, but cannot send
$(2,4,4)$ to $(2,6)$ since $2\jetlen(4)=20\ne21=\jetlen(6)$.

Theorem~\ref{thm:finite} uses $T$ to select the integers $k,k+1$.
In the opening example $x=k=4$, and the test at $5$ measures
the kernel of restriction. Both integers differ from $x$ by
$O_s(1)$, moving the outer direction by $O_s(1/R)$. On compact
subsets of $U_r$, openness allows both changes for large $R$.
Rounding can take us off a fixed ray. Openness of $U_s$
lets the proportions within the block vary. On a compact set of
output directions $\alpha$ stays away from zero, so the block
norm $\alpha R$ tends uniformly to infinity.

\guide{Which blocks can vary}
For $2\le n\le9$ the limits in $\Omega_n$ of directions of exact
lists with $R\to\infty$ are precisely the $u$ with $D(1;u)$ nef
(Proposition~\ref{prop:small}). They have empty interior.
For $2\le n\le8$ this follows already from the polyhedral nef cone
of a del Pezzo surface, since nef null rays are extremal. For
$n=9$ we have $\sum u_i\le3$ with equality only at the equal
direction. Every other nef direction is rational by
Lemma~\ref{lem:irrational}.
At one point monomials give exactness directly.
Inserting the ten-point cone of \cite[Theorem~B]{I} adds nine
points. The \exref{nineteen}{nineteen-point example} in
Section~\ref{proof:transport} gives two explicit radii and scales. Starting from counts $10$ through $18$, Part~III obtains
open cones exact at every integral scale for all $n\ge10$
\cite[Theorem~B and Corollary~C]{III}.

\subsection{Four points and a first differential}
Theorem~\ref{thm:transport} requires open sets of directions
for both lists. Four points give a useful test of its scope.
The equal quartet has an exact inner ray, yet
Proposition~\ref{prop:small} rules out an open cone of such
inner directions. To vary the four multiplicities we use
exact degeneration, retaining every Taylor degree.

Before rounding, a quartet contributes half its total weight
at the center. For each partition into pairs choose the pair
with larger sum, either one in a tie. On the attached plane the line
joining that pair meets the line at infinity in a point of the
exceptional curve, called a \emph{first direction}.
Its weight is the chosen sum minus half the total. On each
region with the same choices this change of weights is orthogonal.

For a collision with parameter $t$, group the jet equations by
Taylor degree as in Section~\ref{sec:rows}. Dividing the degree-$j$
rows by $t^j$ gives a matrix $T(t)$ with limit $T_0$ at $t=0$.
A quartet is even or odd according to its total multiplicity.
Under the hypotheses of Lemma~\ref{lem:quartet}, a conic pencil
imposes further conditions in the first allowed degree for an even
quartet. For an odd quartet the multiplicities and the three
directions determine the limit ideal.

In the odd case we can move the four affine points with the
directions fixed and vary the map
\[
              \partial_T:\ker T_0\longrightarrow\operatorname{coker}T_0
\]
induced by $T'(0)$. Its kernel consists of the sections that lift modulo $t^2$.

In Section~\ref{sec:sextic} we compute this map for two odd
quartets. Each center contributes one independent obstruction.
For many centers the same labels must give independent functionals
on the kernel and independent vectors in the cokernel. Theorem~\ref{thm:oddtest}
makes this a finite test by linear matroid intersection.
Theorem~\ref{thm:nefquart} verifies the test for a fixed list
under individual nef hypotheses. Theorem~\ref{thm:asym} uses a
relatively open nef set to treat nearby directions uniformly.
Part~III constructs such sets on marked surfaces.

An ungrouped point is called a \emph{singleton}. Each quartet
uses three distinct first directions. In the language of proximity
each is a free first infinitely near point, proximate only to the
center \cite[Definition~2.5, p.~132]{DHKRS}.

\subsection{Relation to earlier work}
Biran's plane gluing theorem \cite[Theorem~2.A, p.~114]{Bir}
replaces $k$ in an integral ample or nef class
$(d;m_1,\ldots,m_r,k)$ on a plane blow-up at distinct points
by $m'_1,\ldots,m'_s$ if $(k;m'_1,\ldots,m'_s)$ has positive
integral entries and is nef on another such blow-up.
The resulting class is ample or nef, respectively, at very
general points. Biran deduces this from the point case of
his gluing theorem for smooth centers
\cite[Theorem~5.A and Corollary~5.B, p.~123]{Bir}.
For the passage to very general points see
\cite[Lemma~6.1.A, pp.~128--129]{Bir}. For real
$(1,1)$-classes see \cite[Theorem~5.4]{BirS}.

Like Biran, Ro\'e and Ross use deformation to the normal cone
for multipoint Seshadri constants \cite[Theorem~1.6 and Section~3]{RR}.
For curves on a surface they use a common outer weight and
allow separate inner vectors. Section~\ref{sec:family} allows
different outer weights and identifies the map on nef null classes.

\guide{Four-point degenerations}
Our gluing and collision arguments extend the four-point
degeneration of Evain \cite{Ev99} and of
Buckley and Zompatori \cite{BZ} in the framework of Ciliberto
and Miranda \cite{CM}. For four general points of multiplicity $m$,
Ciliberto and Miranda \cite[Proposition~3.1(c)]{CMmatch}
describe the limit as a point of multiplicity $2m$ with tangent
directions paired by an involution. Example~\ref{ex:quartets}
recovers the transfer for equal multiplicities in
\cite[Proposition~3.3]{Z36}. The proof of homogeneous SHGH for
$n\ge36$ in \cite[Theorem~1.1]{Z36} also requires estimates on
the outer blow-up.

\guide{Matching along the lines}
For one line, Ciliberto and Miranda
\cite[Lemma~2.4 and Propositions~3.1,~3.3]{CM} count matching sections
using the binary transversality lemma of Hirschowitz
\cite[Lemma~3.1]{Hir}. For several lines, Buckley and Zompatori
\cite[Definition~3 and Theorem~4]{BZT} prove transversality under a
quasi-symmetry hypothesis. Their interpolation theorem
\cite[Theorem~2]{BZ} uses two adjacent degrees on each plane
and two adjacent multiplicities on the outer surface. Iterating the
four-point case recovers Evain's result for $4^h$ equal
multiplicities \cite{Ev99}, as in \cite[Section~5.1]{BZ}.

For equal quartets the subset maximum in
\cite[Lemma~3.2, formula~(7)]{Z36} reduces by symmetry to its
two extreme terms. Lemma~\ref{lem:rank} treats unequal degrees
and codimensions. Its proof gives a finite set of choices on
each line. Theorem~\ref{thm:multi} retains the sections supported
on the inner planes and the effect of first cohomology on their
traces. In particular the two outer ranks used in \cite{Z36}
can sometimes be relaxed, as Example~\ref{ex:quartets} shows.

\guide{Collisions and lifting}
For infinitesimal limits see Evain \cite{Ev}, and for flat
limits of fat points with infinitely near conditions see
Galuppi \cite{Ga} and Galuppi--Oneto \cite{GO}.
Section~\ref{sec:filter} uses one filtered matrix both to
compute the flat limit and to test lifting modulo the square
of the parameter. For straight-line collisions, imposing the Taylor conditions
at all centers at once can be viewed as a simultaneous generalization
of the matching conditions for an $m$-throw
\cite[Proposition~3.1]{CMrefined}. For odd quartets we must
choose the same jets on both sides of the first differential.
We use Edmonds' linear matroid intersection theorem \cite{Ed}
and include a proof.

\guide{Applications in the series}
Our groups may have different sizes and unequal multiplicities.
The inner jet maps may fail to have maximal rank. When we use
adjoint vanishing we check nefness and bigness on the
\emph{marked} surface. See \cite[Section~2]{III}
for a single quartet, \cite[Section~3]{IV} for a ruled surface
and \cite[Section~7.2]{V} for new jet conditions on an arbitrary
linear series.
The numerical gluing criterion allows real polarizations to vary.
Part~V combines it with a completion theorem to prove strict
nefness on an open part of the full null cone
\cite[Theorem~2.1 and Proposition~2.2]{V}.

\subsection{Proof dependencies and reading paths}\label{sec:proofmap}
\begingroup
\newcommand{\mapgo}[2]{\hyperref[#1]{\textcolor{EPIblue}{#2}}}
\newcommand{\mapsec}[1]{\mapgo{#1}{\S\ref*{#1}}}
\newcommand{\mapResult}[1]{\mapgo{#1}{\textbf{\ref*{#1}}}}
\newcommand{\mapPg}[1]{\mapgo{#1}{p.~\pageref*{#1}}}
\tikzset{
  proof/.style={x=1mm,y=-1mm,font=\fontsize{9.6}{11.4}\selectfont,
    box/.style={draw=EPIblue!53,fill=EPIblue!3,line width=.48pt,
       inner xsep=0pt,inner ysep=1.5pt,outer sep=0pt,
       text width=45.6mm,minimum height=13.25mm,align=center},
    finish/.style={box,draw=EPIgreen!80!black,fill=EPIgreen!5,line width=.66pt},
    edge/.style={draw=EPIblue!88!black,line width=.55pt,line join=round},
    use/.style={edge,->,>=stealth,shorten >=.4pt}}}
\noindent Arrows show the main inputs to each argument.
Blue numbers link to statements or calculations. The examples
can be read separately.

\guide{A. Matching at a fixed twist}
The numerical assertion \mapResult{prop:nef} uses the family alone.
Counting sections also requires transversality on the lines.
\par\smallskip\noindent\makebox[\linewidth][c]{%
\begin{tikzpicture}[proof]
\node[box] (a) at (23,0) {\mapsec{sec:family}\quad Attaching planes\\
  Restrictions \mapResult{lem:binary}, \mapResult{lem:rank}};
\node[box] (b) at (74,0) {\mapResult{thm:multi}\quad Several centers\\
  Maximum over subsets};
\node[finish] (c) at (125,0) {\mapResult{thm:finite}\quad One center\\
Multiplicities $k$ and $k+1$};
\node[finish] (d) at (125,18) {\mapResult{thm:transport}\quad Open cones\\
  Uniform rounding};
\node[box] (e) at (74,18) {\mapResult{cor:limit}\quad Growth of the\\
   matching dimension};
\node[box] (f) at (23,18) {\mapResult{prop:obs}\quad Quadratic cost\\
   of a negative intersection};
\draw[use] (a)--(b);\draw[use] (b)--(c);\draw[use] (c)--(d);
\draw[use] (b)--(e);\draw[use] (f)--(e);
\end{tikzpicture}}
\par\smallskip\noindent
The proofs of \mapResult{thm:finite} and \mapResult{thm:transport}
start on \mapPg{proof:finite} and \mapPg{proof:transport}.
For the limits of a fixed grouping, see the
\exref{grouping}{septic} and the \hyperref[ex:quadratic]{quadratic excess}.

\guide{B. Exact degeneration}
In \mapsec{sec:filter} the stepwise bound \mapResult{prop:severalrows}
uses \mapResult{lem:rank}. The lifting test \mapResult{lem:lift} starts from
the actual limit matrix. See the \exref{sextic}{sextic} on \mapPg{sec:sextic}.
\par\smallskip\noindent\makebox[\linewidth][c]{%
\begin{tikzpicture}[proof]
\node[box] (a) at (23,0) {\mapsec{sec:filter}\quad Taylor rows\\
   First obstruction \mapResult{lem:lift}};
\node[box] (b) at (74,0) {\mapsec{sec:symbol}\quad Quartet ideal\\
   Allowed terms \mapResult{lem:quartet}};
\node[box] (c) at (125,0) {\mapsec{sec:odd}\quad Odd quartets\\
   Polar terms \mapResult{prop:polar}};
\node[finish] (d) at (125,18) {\mapsec{sec:matching}\quad Rank test \mapResult{thm:oddtest}\\
   Even test \mapResult{prop:evenrestr} and odd jets};
\node[finish] (e) at (74,18) {\mapResult{thm:nefquart}\quad Individual tests\\
   One list, all degrees};
\node[finish] (f) at (74,36) {\mapResult{thm:asym}\quad Open nef sets\\
   Transition estimates};
\node[box] (g) at (23,18) {Plane endpoints \mapResult{lem:plane}\\
   Bounding $h^0+h^1$};
\draw[use] (g)--(e);
\draw[use] (a)--(b);\draw[use] (b)--(c);\draw[use] (c)--(d);
\draw[use] (d)--(e);\draw[use] (d.south)--(125,36)--(f.east);
\draw[use] (e.south)--(f.north);
\end{tikzpicture}}
\par\smallskip\noindent
For even quartets alone, \mapResult{prop:evenrestr} computes
the limiting kernel. With odd centers, \mapResult{thm:oddtest}
bounds the rank gain. The arrow from \mapResult{thm:nefquart}
to \mapResult{thm:asym} records the reduction to two special systems
in \mapsec{sec:finite-nef}. The proof of \mapResult{thm:asym} uses
new estimates for those systems. Part~III starts from
\mapResult{thm:asym} for $11\le n\le18$. Part~IV uses
\mapResult{lem:ruled}, the ruled analogue of \mapResult{lem:plane}.

\guide{How the two arguments fit together}
Use \mapResult{thm:multi} when a single set of twists gives
the expected dimension. Otherwise compare this bound with
the kernel of the normalized matrix in \mapsec{sec:obstruction}.
In the cubic of Example~\mapResult{ex:cubic} this comparison
alone removes the excess. The sextic of \mapsec{sec:sextic}
needs the first differential as well.
\endgroup
\clearpage

\readinggroup{A.\enspace Matching at a fixed twist}
\section{Numerical gluing and matching sections}\label{sec:family}
We use a single family for two different arguments. To prove
nefness we specialize curves and compute their degrees on the
components of the central fiber. To bound the dimension of a
linear system we specialize sections and compare their values
where the components meet. The second argument requires no
nefness hypothesis.

\subsection{The family}
Let $Y$ be a smooth projective integral surface and $D_0$ a line
bundle on $Y$. Fix distinct points $p_i\in Y$ indexed by
$I=\{1,\ldots,b\}$. At $p_i$ we want to bring together a group
of $s_i$ points with multiplicities $m_{ij}\in\ZZ_{\ge0}$,
$1\le j\le s_i$. The centers $p_i$ are auxiliary. On a nonzero
fiber we impose just the conditions at the points of the groups.

We follow the two blow-ups in Biran's proof
\cite[Section~5.2, pp.~124--125]{Bir}. The first separates the
limiting positions of the points in each group by recording
their velocities on a new plane. The second blows up the
now disjoint sections that trace the points. We first describe
both blow-ups, then compute the restrictions of a line bundle
on the resulting family in \eqref{eq:pieces}.

\guide{The first blow-up}
Write $\PP(W)$ for the space or bundle of lines in $W$.
For a smooth center $V$ in a smooth projective variety $X$,
Biran's construction attaches the projective completion
$\PP(N_{V/X}\oplus\calO_V)$ of the normal bundle to
$\operatorname{Bl}_V X$ along $\PP(N_{V/X})$.
We use this deformation to the normal cone for the union
of the $p_i$, keeping both the strict transform of the
original fiber and all the exceptional planes.

Let $t$ be the coordinate on $\mathbb A^1$. Form
\[
 \pi_1\colon\mathcal W=
 \operatorname{Bl}_{\{(p_i,0):i\in I\}}(Y\times\mathbb A^1)
       \longrightarrow Y\times\mathbb A^1 .
\]
Over $t\ne0$ this is an isomorphism. Over $0$ the strict transform
of $Y\times\{0\}$ is $Y'=\operatorname{Bl}_{\{p_i\}}Y$.
The exceptional divisor at $(p_i,0)$ is the plane
\[
 \PP_i^2=\PP(T_{p_i}Y\oplus\CC).
\]
Here the last summand is the tangent line to the base, with basis
$\partial/\partial t$. The directions tangent to the original
fiber form the line $R_i=\PP(T_{p_i}Y)\subset\PP_i^2$.
This is also the exceptional curve $E_i$ of $Y'$ over $p_i$.
The complement of $R_i$ consists of the lines $[q:1]$
with $q\in T_{p_i}Y$, including the point $[0:1]$ for the
zero vector.

\guide{Local coordinates at the attaching line}
Choose \'etale coordinates $x,y$ on $Y$ centered at $p_i$.
In these coordinates the blow-up records the ratios
$[\xi:\eta:\tau]=[x:y:t]$ away from the center. Its equations
in the product with $\PP^2$ are
\[
        x\eta=y\xi,\qquad x\tau=t\xi,\qquad y\tau=t\eta .
\]
On $\tau\ne0$ put $u=\xi/\tau$, $v=\eta/\tau$. The map is
$(u,v,t)\mapsto(tu,tv,t)$. Here the central fiber is just
the affine part $t=0$ of $\PP_i^2$.

On $\xi\ne0$ put $r=\eta/\xi$, $\lambda=\tau/\xi$. The map is
\[
           (x,r,\lambda)\longmapsto(x,xr,x\lambda).
\]
Thus the map to the base has local equation $t=x\lambda$.
The plane is $x=0$ and the outer component $Y'$ is $\lambda=0$.
Their intersection $x=\lambda=0$ has coordinate $r$. Its
point $[1:r:0]$ on the plane represents the tangent direction
$[1:r]$ on the blow-up of $Y$. On $\eta\ne0$ the coordinates
are $y$, $r'=\xi/\eta$, $\lambda'=\tau/\eta$, with
$x=yr'$ and $t=y\lambda'$. On the overlap $r'=1/r$.
These two charts cover the entire attaching line. The equation
$t=x\lambda$ shows that both components have multiplicity one
and meet transversely. Distinct exceptional planes are disjoint,
so there are no triple intersections.

\guide{Choosing the moving points}
In the affine part of $\PP_i^2$ choose $s_i$ distinct points
$q_{ij}=(u_{ij},v_{ij})$. For a fixed $i$ distinct vectors
suffice, even if some are proportional. In the coordinates
on $Y$ prescribe the path
\[
          (x,y)=(tu_{ij},tv_{ij}).
\]
For $t\ne0$ its lift to the first chart has coordinates
$(u_{ij},v_{ij},t)$. The same formula at $t=0$ gives $q_{ij}$.
Thus two different speeds along one tangent direction give
different points on the attached plane. The choice $q_{ij}=0$
keeps one point at $p_i$ throughout.

We spell out why these paths can be taken to be algebraic
on a common smooth base. The coordinates come from an \'etale
map $\psi_i\colon U_i\to\mathbb A^2$ with $\psi_i(p_i)=0$.
For the line parametrization
$\gamma_{ij}\colon t\mapsto(tu_{ij},tv_{ij})$ form the fiber product
\[
 S_{ij}=\mathbb A^1\times_{\gamma_{ij},\,\mathbb A^2,\,\psi_i} U_i .
\]
Its projection to $\mathbb A^1$ is \'etale and it has a specified
point $(0,p_i)$. Take the fiber product of all the $S_{ij}$ over
$\mathbb A^1$ and a connected open neighborhood $S$ of the
specified tuple. This is a smooth curve, \'etale over the base.
Shrink it so that only the chosen point, again denoted by $0$,
lies over $t=0$. The pullback of $t$ is a local parameter there.
The projections give morphisms $y_{ij}\colon S\to U_i\subset Y$
realizing all the prescribed paths with this same parameter.

Base change $\mathcal W$ to $S$, writing $\mathcal W_S$ for the
result. The blow-up description persists under this flat base
change. Along the graph of $y_{ij}$ the ideal $(x,y,t)$ pulls
back to $(t)$, so the graph lifts uniquely to a section
$\Gamma_{ij}$ of $\mathcal W_S\to S$. The chart calculation
above shows that it meets $\PP_i^2$ transversely at $q_{ij}$
and misses every attaching line. The lifted sections have
distinct values at $0$. Their pairwise coincidence loci are
closed by separatedness, so after one more shrinking all the
sections are disjoint.

\guide{The second blow-up}
Set
\[
 \pi_2\colon\mathcal X=
   \operatorname{Bl}_{\coprod_{i,j}\Gamma_{ij}}\mathcal W_S
   \longrightarrow\mathcal W_S .
\]
Write $\pi\colon\mathcal X\to S$ and $\rho\colon\mathcal X\to Y$
for the induced maps. Denote by $\mathcal F_{ij}$ the exceptional
divisor over $\Gamma_{ij}$. It is a $\PP^1$-bundle over $S$.

Near $q_{ij}$ translate the first chart by setting
$U=u-u_{ij}$ and $V=v-v_{ij}$. The ideal of the section is
$(U,V)$. The two charts of its blow-up have coordinates
$(U,V/U,t)$ and $(U/V,V,t)$. In each, $t$ is still a free
coordinate. Consequently the blow-up on the fiber $t=0$ is
the ordinary blow-up of the affine plane at $q_{ij}$. On
a nonzero fiber the same charts blow up $y_{ij}$ on $Y$.
In particular, $\mathcal F_{ij}$ contributes a curve to each
fiber and no extra surface to the central fiber.

Away from the sections $\pi_2$ is an isomorphism. In particular
the charts along the double curves are unchanged. The total
space is smooth, and $\pi$ is projective since $Y$ is projective
and both blow-ups are projective. It is flat over the smooth
curve $S$. Indeed a local parameter on the base is a
nonzerodivisor in the charts above, including the chart
$t=x\lambda$, so the local rings are torsion-free over the
corresponding discrete valuation ring.

For $\sigma\in S\setminus\{0\}$ and for the central fiber we have
\[
 \mathcal X_\sigma=\operatorname{Bl}_{\{y_{ij}(\sigma)\}}Y,
 \qquad
 \mathcal X_0=Y'\cup\bigcup_{i\in I} B_i,\qquad
 B_i=\operatorname{Bl}_{\{q_{ij}\}_j}\PP_i^2 .
\]
The union is reduced with simple normal crossings. Each $B_i$
meets $Y'$ in $R_i=E_i$. We keep the notation $R_i$ since the
points blown up on $\PP_i^2$ all lie off that line. Its normal
bundles on the two components have degrees $1$ on $B_i$ and
$-1$ on $Y'$, respectively.

\guide{The line bundle and the signs of the twists}
Write $H_i$ for the pullback of a line to $B_i$.
Write $F_{ij}$ for the restriction of $\mathcal F_{ij}$ to
$B_i$ or to a nonzero fiber, specifying the surface when needed.
On the nonzero fibers we want the pullback of $D_0$ with
multiplicity $m_{ij}$ at $y_{ij}(\sigma)$. The line bundle
$\rho^*D_0-\sum_{i,j}m_{ij}\mathcal F_{ij}$ already has these
restrictions. Since each $B_i$ is supported over $0$, twisting
by any integral combination of the $B_i$ leaves all these
restrictions unchanged. For integers $k_i\ge0$ take
\[
       \mathcal L=\rho^*D_0-\sum_{i,j}m_{ij}\mathcal F_{ij}
                               -\sum_i k_iB_i .
\]
We compute the effect of the last sum one component at a time.

On $Y'$ the map $\rho$ is the blow-up morphism to $Y$.
All $\mathcal F_{ij}$ miss $Y'$, and transversality gives
$B_i|_{Y'}=E_i$. Hence subtracting $k_iB_i$ imposes multiplicity
$k_i$ at $p_i$ on the outer component.

On $B_i$ the map $\rho$ is constant with value $p_i$. Thus
$\rho^*D_0|_{B_i}$ is the constant line bundle with fiber
$D_0|_{p_i}$. Fix a local frame of $D_0$ there. Only the
exceptional divisors $\mathcal F_{ij}$ of this group meet $B_i$.
To compute the self-restriction of $B_i$, use the divisor of
the parameter $t$ near the special fiber,
\[
        \operatorname{div}(t)=Y'+\sum_{h\in I}B_h .
\]
Its associated line bundle restricts trivially to $B_i$.
Since $Y'|_{B_i}=R_i$ and all the other $B_h$ miss $B_i$, we get
\[
       \calO_{\mathcal X}(B_i)|_{B_i}
           \simeq \calO_{B_i}(-R_i)=\calO_{B_i}(-H_i).
\]
Thus the same twist that subtracts $k_i E_i$ on $Y'$ adds
$k_i H_i$ on $B_i$. On the common line both restrictions have
degree $k_i$, since $E_i^2=-1$ on $Y'$ and $H_iR_i=1$ on $B_i$.

In the additive notation of Section~\ref{sec:intro}, the four
restrictions of $\mathcal L$ are
\begin{equation}\label{eq:pieces}
 \begin{array}{ll}
 D_\varnothing=D_0-\sum_i k_iE_i &\text{on }Y',\\
 L_i(k_i)=k_iH_i-\sum_j m_{ij}F_{ij}&\text{on }B_i,\\
 \calO_{R_i}(k_i)&\text{on }R_i=E_i,\\
 D=D_0-\sum_{i,j}m_{ij}F_{ij}&\text{on }\mathcal X_\sigma,\ \sigma\ne0 .
 \end{array}
\end{equation}
The subscript $\varnothing$ indicates that no outer multiplicity
has yet been raised. Figure~\ref{fig:family} shows the points
before the second blow-up and the restriction maps after it.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,font=\small,line join=round,
  surface/.style={draw=EPIblue,fill=EPIblue!4,line width=.5pt},
  plane/.style={draw=EPIgreen,fill=EPIgreen!6,line width=.55pt},
  seam/.style={draw=EPIochre,line width=1.15pt},
  heading/.style={font=\footnotesize\itshape},
  markA/.style={circle,fill=EPIblue,inner sep=1.15pt,outer sep=0pt},
  markB/.style={rectangle,fill=EPIgreen,inner sep=1.48pt,outer sep=0pt}]
\node[heading] at (23,35.6) {Moving points on $Y$};
\node[heading] at (104,35.6) {Central fiber before blowing up the sections};
\draw[surface] (0,3)--(40,3)--(46,29)--(6,29)--cycle;
\foreach \i/\x/\y in {1/13/16,2/32/17}{
  \coordinate (p\i) at (\x,\y);
  \node[below] at (\x,9.5) {$p_{\i}$};}
\draw[->,>=stealth,draw=EPIblue,line width=.7pt]
    (46.5,15)--(60,15) node[midway,above=1pt,black] {$t\to0$};
\draw[surface] (63,3)--(137,3)--(146,21)--(72,21)--cycle;
\node at (104.5,15.2) {$Y'$};
\foreach \i/\x in {1/86,2/123}{
  \draw[plane] (\x-11,11) rectangle (\x+11,31);
  \draw[seam] (\x-11,11)--(\x+11,11);
  \node[text=EPIochre] at (\x,6.8) {$E_{\i}=R_{\i}$};
  \node at (\x,27.45) {$\PP^2_{\i}$};}
\foreach \u/\v in {4.5/.3,-5/2.1,-.7/4.2,-2.5/-3.9}{
  \draw[EPIblue!50,line width=.4pt] (p1)--({13+\u},{16+\v});
  \node[markA] at ({13+\u},{16+\v}) {};
  \node[markA] at ({86+1.24*\u},{18.3+1.24*\v}) {};}
\foreach \u/\v in {4.1/-2.6,-4.9/.7,1.5/3.8,-2.2/-3.9}{
  \draw[EPIgreen!52,line width=.4pt] (p2)--({32+\u},{17+\v});
  \node[markB] at ({32+\u},{17+\v}) {};
  \node[markB] at ({123+1.24*\u},{18.3+1.24*\v}) {};}
\foreach \i in {1,2} \draw[black,fill=white,line width=.55pt] (p\i) circle (1);
\begin{scope}[font=\footnotesize,inner sep=0pt]
  \node[EPIblue,anchor=south] at (19.35,17.5) {$tq_{11}$};
  \node[EPIblue,anchor=south] at (92.6,19.9) {$q_{11}$};
  \node[EPIgreen,anchor=south] at (38,15.65) {$tq_{21}$};
  \node[EPIgreen,anchor=south] at (129.1,16.3) {$q_{21}$};
\end{scope}
\node (l) at (23,-4) {$H^0(Y',D_\varnothing)$};
\node (m) at (73,-4) {$H^0(R_i,\calO_{R_i}(k_i))$};
\node (r) at (123,-4) {$H^0(B_i,L_i(k_i))$};
\draw[->,>=stealth,EPIblue,semithick] (l)--(m) node[midway,above,black,font=\footnotesize] {$\mathrm{res}_{E_i}$};
\draw[->,>=stealth,EPIgreen,semithick] (r)--(m) node[midway,above,black,font=\footnotesize] {$\mathrm{res}_{R_i}$};
\end{tikzpicture}
\caption{Two groups of points on $Y$ approach the centers $p_i$
(hollow circles). On the first blow-up their limits $q_{ij}$ lie
on the affine parts of the new planes. The second blow-up replaces
these planes by $B_i$ and leaves the lines $R_i=E_i$ unchanged.
The two arrows below the picture compare sections on each such line.}
\label{fig:family}
\end{figure}

\guide{What the two restriction maps read}
Fix $i$ and use the same coordinates and frame on both sides.
An outer section comes from a section $f$ of $D_0$ vanishing to
order at least $k_i$ at $p_i$. Write its local expansion as
$f(x,y)=\sum_{d\ge k_i} f_d(x,y)$, with $f_d$ homogeneous of
degree $d$. On $Y'$ the equation of $E_i$ in the $\xi$-chart
is $x=0$. After removing the prescribed exceptional factor,
the local section is
\[
       x^{-k_i}f(x,xr)= f_{k_i}(1,r)
              +\sum_{d>k_i}x^{d-k_i} f_d(1,r).
\]
Restriction to $x=0$ keeps exactly $f_{k_i}(1,r)$. Together
with the other chart this is the binary form $f_{k_i}$ on
$E_i=\PP(T_{p_i}Y)$. In particular, zero trace raises the
outer multiplicity from $k_i$ to $k_i+1$.

On $B_i$ a section is represented in the affine chart by a
polynomial $g(u,v)=\sum_{d=0}^{k_i}g_d(u,v)$ with $g_d$
homogeneous of degree $d$ and with the prescribed multiplicities
at the $q_{ij}$. Its homogeneous equation on the plane is
\[
        \sum_{d=0}^{k_i}g_d(\xi,\eta)\tau^{k_i-d}.
\]
Putting $\tau=0$ leaves $g_{k_i}(\xi,\eta)$. The trace vanishes
exactly when $g$ has degree at most $k_i-1$. Thus the two
arrows in Figure~\ref{fig:family} compare the lowest permitted
Taylor term of $f$ with the highest permitted term of $g$.

To see the identification of the two forms directly, the
local generators of $\calO_{\mathcal X}(-k_iB_i)$ on the
$\tau$- and $\xi$-charts are $t^{k_i}$ and $x^{k_i}$.
On the overlap $t^{k_i}=\lambda^{k_i}x^{k_i}$. Thus the
expression of the inner section in the second frame is
$\lambda^{k_i}g(1/\lambda,r/\lambda)$, with value
$g_{k_i}(1,r)$ at $\lambda=0$. In these frames the two traces
agree precisely when $f_{k_i}=g_{k_i}$. Since the attaching
lines are disjoint, one outer section and a section on each
$B_i$ glue on $\mathcal X_0$ if and only if this equality holds
for every $i$. In Section~\ref{sec:filter} we return to the moving
points and ask which outer sections lift to first order.

\guide{\hypertarget{ex-square}{Four double points in coordinates}}
Return to the \exref{four}{opening example}, with one center and
$k=4$. This is the case $m=2$ of the square calculation in
\cite[proof of Proposition~3.3, Step~1, pp.~7--8]{Z36}.
The polynomials $A=u(u-1)$ and $B=v(v-1)$ vanish at the four
vertices of the unit square $\{0,1\}^2$.
The quartics $A^2,AB,B^2$ have independent leading forms
$u^4,u^2v^2,v^4$. They span the inner system by the earlier
dimension count, which applies to any four points with no three
collinear by projective equivalence. Thus the outer quartic term
must have zero coefficients of $x^3y$ and $xy^3$ in these
coordinates. These are exactly the two extra conditions in the
opening question.

For instance, the local polynomial $x(x-t)y(y-t)$ vanishes to
order at least two at each of the four points on every nonzero
fiber. Substituting $(x,y)=(tu,tv)$ and removing $t^4$ gives
$AB$ on the inner chart. On the outer chart substitute $y=xr$
and $t=x\lambda$. Removing $x^4$ gives
$(1-\lambda)r(r-\lambda)$. On $Y'$ we set $\lambda=0$ and
obtain $r^2$, just as we do by evaluating the leading form
$u^2v^2$ of $AB$ at $[1:r]$. The origin is one of the four points. No additional
quadruple point is imposed there for $t\ne0$.

\guide{Varying the attaching maps}
The family comes with an identification of each $R_i$ with
$E_i$. To use a prescribed isomorphism $\varphi_i\colon R_i\to E_i$
relative to this identification, lift it to
$g_i\in\operatorname{GL}(T_{p_i}Y)$. The plane automorphism
\[
                [q:\tau]\longmapsto[g_iq:\tau]
\]
extends $\varphi_i$ and sends $q_{ij}$ to $g_iq_{ij}$
\cite[discussion before Corollary~3.2]{CM}. It lifts to an
isomorphism of the corresponding blown-up planes. Therefore
the family with these new displacement vectors and the original
identifications has the desired central fiber, via the identity
on $Y'$ and the indicated isomorphisms on the inner components.
The choices at the different centers are independent.
Rescaling a lift rescales the action on degree-$k_i$ forms by
a nonzero scalar and leaves the trace subspace unchanged.

\guide{Numerical classes}
By linearity, \eqref{eq:pieces} gives numerical classes for
$D_0\in N^1(Y)_{\RR}$ and real weights $k_i,m_{ij}\ge0$.
A class $A$ is \emph{nef} if $AC\ge0$ for every integral curve
$C$ and \emph{strictly nef} if $AC>0$ for every such curve.

We refine the nef part of Biran's gluing theorem for points
\cite[Corollary~5.B, p.~123]{Bir} by tracking the limits of
curves $C$ with $DC=0$.

\begin{samepage}
\begin{proposition}[Numerical gluing]\label{prop:nef}
If $D_\varnothing$ and every $L_i(k_i)$ are nef, then $D$ is nef
on the blow-up of $Y$ at very general points indexed by $(i,j)$.
If also $k_i^2=\sum_j m_{ij}^2$ for every $i$, then
$D^2=D_\varnothing^2$.

Under the same nefness hypotheses the following refinements hold.
\begin{enumerate}
\item If $D_\varnothing$ is strictly nef and every $m_{ij}>0$,
then $D$ is strictly nef.
\item If $L_i(k_i)$ is strictly nef for some $i$, every integral
curve orthogonal to $D$ has intersection zero with every $F_{ij}$
in that group.
\end{enumerate}
\end{proposition}
\end{samepage}
\begin{proof}
\emph{Specializing an integral curve.}
Use the expression for $\mathcal L$ as a real divisor class on
$\mathcal X$, choosing a representative of $D_0$. We first prove
nefness on the geometric generic fiber of $\pi$. An integral
curve $C$ on that fiber is defined over a finite extension of
$\CC(S)$, since only finitely many algebraic coefficients are needed
for its defining equations. Normalize $S$ in this extension and
take the discrete valuation ring at a point over $0$.
After base change to this ring, let $\mathcal Z$ be the schematic
closure of the curve. It is projective and flat over the ring.
Indeed the structure sheaf of the closure injects into the
direct image of the structure sheaf of its generic fiber, so it
has no torsion over the ring.

Write the one-cycle of the special fiber as
$\sum_\alpha d_\alpha C_\alpha$, where $d_\alpha$ is the length
at the generic point of the integral component $C_\alpha$.
For any line bundle $\mathcal A$ on $\mathcal X$ the difference
\[
 \chi(\mathcal Z_s,\mathcal A|_{\mathcal Z_s})
                   -\chi(\mathcal Z_s,\calO_{\mathcal Z_s})
\]
is constant between the generic and special points $s$ by
flatness. On a projective scheme of dimension one this difference
is the degree on its one-cycle. To see this, take a composition
series at each generic point. After removing finitely many closed
points the components are disjoint and the series extend to
filtrations with quotients $\calO_{C_\alpha}$ on this open set.
Extend the subsheaves by taking inverse images under restriction.
Up to sheaves of finite support the quotients are therefore
$\calO_{C_\alpha}$, each occurring $d_\alpha$ times. Twisting
preserves the length of sheaves of finite support, so additivity
of Euler characteristic gives the sum of the component degrees
with these multiplicities. Applying this calculation to the line bundles in a
real linear combination gives
\[
             DC=\sum_\alpha d_\alpha\,\mathcal L C_\alpha .
\]
Here $\mathcal L C_\alpha$ denotes the degree on $C_\alpha$,
computed by restricting $\mathcal L$ to a component containing it.
Each $C_\alpha$ lies on $Y'$ or on some $B_i$. If it lies on
their common line, either restriction gives degree $k_i$ and
the component is counted just once with its cycle multiplicity.
Every term is therefore nonnegative by the nef hypotheses.

\emph{Passing from the chosen family to very general points.}
The paths above need not dominate the space of configurations.
Let $U$ be the open subset of $\prod_{i,j}Y$ parametrizing ordered
tuples of distinct points. Blowing up the disjoint graphs of the
projections in $Y\times U$ gives a projective family over $U$.
It carries the pullbacks from $Y$ and the exceptional divisors
indexed by $(i,j)$. The restriction of $\pi$ over $S\setminus\{0\}$
is its pullback along $\sigma\mapsto (y_{ij}(\sigma))_{i,j}$.

Fix a relative projective embedding. For each Hilbert polynomial
of degree one the relative Hilbert scheme is projective over $U$
and has finitely many irreducible components. There are countably
many such polynomials. Exclude the images of all components that
do not dominate $U$. Each such image is a proper closed subset.
For a remaining tuple, every integral curve on its blow-up gives
a Hilbert point on a dominant component. This component is proper
over $U$, hence surjective. In particular it has a point over
the geometric generic point of our chosen family.

The resulting subscheme of the geometric generic fiber can be
reducible or nonreduced. Its effective one-cycle has the same
degrees as the original curve against all the pullbacks from $Y$
and each exceptional class. This follows from the same difference
of Euler characteristics on the universal flat family over the
irreducible Hilbert component. Specialize this one-cycle component
by component as above. Its degree against $D$ is nonnegative,
and so is that of the original curve. The excluded set of tuples
is independent of the real coefficients.

\emph{The two strictness assertions.}
For (1) the new exceptional curves have intersections $m_{ij}>0$.
Every other integral curve has positive degree against the
pullback of an ample class on $Y$. This degree is preserved in
both steps of the specialization. Since $\rho$ contracts each
$B_i$ and every $E_i$ to a point, some component of the limiting
cycle on $Y'$ must map to a curve on $Y$. It contributes strictly
positively by strict nefness of $D_\varnothing$.

For (2) start with a curve orthogonal to $D$. Every contribution
to its limiting degree is zero. Strict nefness of $L_i(k_i)$
excludes every component in $B_i$, including the double curve.
The divisor $\mathcal F_{ij}$ misses the other components of the
central fiber, so its degree on the limiting cycle is zero for
each $j$ in this group. Constancy of these degrees gives the claim.

Finally $D^2=D_0^2-\sum_{i,j}m_{ij}^2$ and
$D_\varnothing^2=D_0^2-\sum_i k_i^2$ in the respective blow-up
bases, which gives the stated equality.
\end{proof}

\guide{The map on null cones}
The intersection identity behind Proposition~\ref{prop:nef} is
\[
 D^2=D_\varnothing^2+\sum_i L_i(k_i)^2.
\]
For one center, let the inner nef null class be
$aH-\sum_j c_jF_j$ with $a>0$, and let the outer nef null class
have coefficient $k\ge0$ at that center. Scale the inner class by
$k/a$. The substitution is
\[
       k\ \longmapsto\ (kc_1/a,\ldots,kc_s/a).
\]
It preserves the outer square because $\sum c_j^2=a^2$.
This is precisely the structure map on nef null classes
\cite[Theorem~4.2.2, (4.1)--(4.3), and Remark~4.2.3]{Zth},
up to the order of the factors and the labeling of the points.
For a plane outer class of degree one, taking $b_j=c_j/a$ gives
the map in Theorem~\ref{thm:transport}. The map extends over $k=0$,
where the inner direction can no longer be recovered.

\subsection{From matching sections to binary forms}\label{sec:trace}
The numerical calculation uses only intersection numbers.
To count sections we must also compare their restrictions,
as in \cite[Lemma~2.4]{CM}. We first do this for two components
meeting along any smooth curve.

\begin{proposition}[Matching along a curve]\label{prop:union}
Suppose a proper flat family of surfaces over a smooth pointed
curve has special fiber $Y_1\cup_C Y_2$, with smooth components
meeting transversely along a smooth curve $C$. Let a relative
line bundle restrict to $L_i$ on $Y_i$, to $M$ on $C$ and to
$L_t$ on a general fiber. If $h^2(L_t)=0$ and the difference of restrictions
\[
 H^0(L_1)\oplus H^0(L_2)\longrightarrow H^0(M)
\]
has kernel dimension $[\chi(L_1)+\chi(L_2)-\chi(M)]_+$, then
$h^0(L_t)=[\chi(L_t)]_+$.
\end{proposition}
\begin{proof}
Let $L_0$ be the restriction to the special fiber and $\rho_i$
the restriction from $Y_i$ to $C$. Pushing forward from the
respective supports gives the exact sequence
\[
 0\longrightarrow L_0\longrightarrow L_1\oplus L_2
      \xrightarrow{\,\rho_1-\rho_2\,} M\longrightarrow0 .
\]
The sheaf map onto $M$ is locally surjective because a local
section on $C$ extends locally on either component. On global
sections we use only its kernel, with no surjectivity assumption.
Taking Euler characteristics and using flatness gives
$\chi(L_t)=\chi(L_1)+\chi(L_2)-\chi(M)$. By hypothesis the
central kernel thus has dimension $[\chi(L_t)]_+$. This bounds
$h^0(L_t)$ from above by semicontinuity, while
$h^0(L_t)=\chi(L_t)+h^1(L_t)$ gives the opposite bound.
\end{proof}

\begin{remark}\label{rem:outer-surface}
The original surface $Y$ in \eqref{eq:pieces} can be any smooth
projective surface. Its blow-up $Y'$ is the outer component.
Each inner component starts as a projective plane because
the normal space of a smooth point in the total threefold has
dimension three. Deforming instead along a smooth
curve gives a ruled component. Proposition~\ref{prop:union}
still applies, but its rank hypothesis requires a separate
argument. In particular the group of allowable changes of the
attaching map need not contain all automorphisms of the curve.
\end{remark}

\subsection{Transversality on one or several lines}
In \eqref{eq:pieces} each double curve is a projective line.
The restrictions from the two sides take values in the same
space of binary forms. Set $S_j=H^0(\PP^1,\calO(j))$ for
$j\ge0$ and $S_j=0$ for $j<0$. For $g\in\operatorname{GL}_2(\CC)$ the action on binary
forms is $gF=F\circ g^{-1}$. On $S_j$ the scalar matrix
$\lambda I_2$ acts by $\lambda^{-j}$, so $\operatorname{PGL}_2(\CC)$
acts on subspaces. We recall Hirschowitz's lemma
\cite[Lemma~3.1, pp.~113--114]{Hir}. See also the ordinary-point
argument of Ciliberto and Miranda \cite[Proposition~3.1]{CM} and
the simultaneous version in \cite[Lemma~3.1]{Z36}. We give an
explicit one-parameter choice and an exceptional-set bound.

\begin{samepage}
\begin{lemma}[Binary transversality]
\label{lem:binary}
For subspaces $U,V\subseteq S_j$, $j\ge0$, and a general
$g\in\operatorname{GL}_2(\CC)$,
\[
 \dim(U\cap gV)=[\dim U+\dim V-j-1]_+ .
\]
The same $g$ works for any given finite collection of pairs.
More precisely, in any fixed affine coordinate we may use the
involutions
\[
 (T_t f)(z)=(z-t)^j f\bigl(t+1/(z-t)\bigr).
\]
For one pair put $N=\dim S_j=j+1$, $u=\dim U$, $v=\dim V$. At most
$2\min\{u(N-u),v(N-v)\}$ values of $t$ fail.
\end{lemma}
\end{samepage}
\begin{proof}
First suppose $u+v=N$. Choose polynomial bases $(f_i)$ of $U$
and $(h_i)$ of $V$ with distinct degrees $d_1,\ldots,d_u$ and
$e_1,\ldots,e_v$ within the respective bases.
Write $z=t+x$. In this coordinate the two sets of columns are
\[
        f_i(t+x),\qquad x^j h_i(t+1/x).
\]
In row $s$ the first block uses Taylor coefficients of order $s$
and the second of order $j-s$, starting at $s=0$. Expand the
determinant along the first block. The largest possible degree in
$t$ is
\[
          \sum_i d_i-\binom u2+\sum_i e_i-\binom v2\le 2uv.
\]
Indeed, if the first block uses a set $A$ of $u$ row indices,
the two degree bounds are
\[
 \sum_i d_i-\sum_{s\in A}s,\qquad
 \sum_i e_i-\sum_{s\notin A}(j-s).
\]
Both are maximal for $A=\{0,\ldots,u-1\}$. Increasing the sum
of the chosen indices by one lowers each bound by one.
Also the $u$ distinct degrees $d_i$ are at most the $u$
largest available degrees $j,j-1,\ldots,j-u+1$ after sorting,
so the first bound is at most $uv$, and likewise for the second.
The unique possible contribution at the displayed top degree
has coefficient, up to sign and the nonzero leading coefficients
of the basis vectors,
\[
 \det\left(\binom{d_i}{s}\right)_{0\le s<u,\,1\le i\le u}
 \det\left(\binom{e_i}{s}\right)_{0\le s<v,\,1\le i\le v}.
\]
Both determinants are nonzero by Vandermonde, since
$\binom{X}{s}$ has degree $s$ in characteristic zero. Empty
determinants equal $1$. The first block alone gives the usual
Wronskian test. Its first $u$ rows have determinant of degree
$\sum_i d_i-\binom u2$, so the first $u$ jets are independent
away from at most $u(N-u)$ affine points.

If $u+v<N$, enlarge $U$ to dimension $N-v$. A zero intersection
for the enlargement gives a zero intersection for $U$.
If $u+v>N$, take an $(N-v)$-dimensional subspace of $U$.
When it complements $T_tV$, already $U+T_tV=S_j$, so the
intersection has dimension $u+v-N$. Either construction gives
at most $2v(N-v)$ exceptions. Since $T_t^2=1$, interchanging
$U,V$ gives the other bound for the same exceptional set.
A finite union of exceptional sets is finite.
The substitutions come from invertible matrices
$\bigl(\begin{smallmatrix} t&1-t^2\\1&-t\end{smallmatrix}\bigr)$,
and maximal rank is open in $\operatorname{GL}_2$.
\end{proof}

\guide{Why all subsets enter}
A single $g$ works for finitely many pairs, even in different
degrees. For the dual action, take annihilators and use
$\dim(A+B)=\dim A+\dim B-\dim(A\cap B)$. For maps with a common source we choose a separate
automorphism on each target line.
Compare \cite[proof of Lemma~3.2, (7)]{Z36} for equal degrees.

\begin{samepage}
\begin{lemma}[Simultaneous restrictions]\leavevmode\label{lem:rank}%
Let $V$ be a finite-dimensional vector space. For $i$ in a finite
set $I$, take a linear map $\rho_i:V\to S_{k_i}$, $k_i\ge0$, a
subspace $W_i\subseteq S_{k_i}$ of
codimension $c_i$, and $H_J=\dim\bigcap_{i\in J}\ker\rho_i$,
with $H_\varnothing=\dim V$. For a general tuple
$(g_i)_{i\in I}\in\prod_{i\in I}\operatorname{GL}_2(\CC)$,
\[
 \dim\{f\in V:\rho_i(f)\in g_iW_i\ \text{for all }i\}
 =\max_{J\subseteq I}\left(H_J-\sum_{i\notin J}c_i\right).
\]
More generally, on each line take any collection of subspaces
of codimension $c_i$, possibly finite. Suppose that for every
fixed $U\subseteq S_{k_i}$ some member of the $i$th collection
meets $U$ in dimension $[\dim U-c_i]_+$. Then the displayed
value is attained by some tuple from these collections.
For irreducible algebraic families it holds for a general tuple.
\end{lemma}
\end{samepage}
\begin{proof}
For each subset $J$ of the unprocessed indices let $V_J$
be the current solution space intersected with
$\bigcap_{j\in J}\ker\rho_j$, and put $u_J=\dim V_J$.
At the next index $i$, for each such $J$ not containing
$i$ we have $\dim\rho_i(V_J)=u_J-u_{J\cup\{i\}}$.
By Lemma~\ref{lem:binary} a single $g_i$ works for all these images,
so the new dimension is
\[
 u_J-\min(c_i,u_J-u_{J\cup\{i\}})
          =\max(u_J-c_i,u_{J\cup\{i\}}).
\]
To unroll this recurrence, let $P$ be the set of processed
indices. For $J\subseteq I\setminus P$ the value after these
steps is
\[
  u_J=\max_{A\subseteq P}
       \left(H_{J\cup A}-\sum_{i\in P\setminus A}c_i\right).
\]
For $P=\varnothing$ this is the initial value $H_J$. The two
terms of the recurrence correspond to leaving the next index
out of $A$ or including it. Taking $P=I$ gives the assertion.
Conversely, for any choices the common kernel for $A$ satisfies
all conditions in $A$ and the others remove at most
$\sum_{i\notin A}c_i$ dimensions. Thus every term is a lower
bound. Equality with the maximum is open by the rank criterion.

For the more general collections we cannot assume a single
member is transverse to all the intermediate images at once.
Start instead with a tuple of translates $g_iW_i$ attaining
the minimum just proved, and replace them one at a time.
At step $i$ let $A$ solve all the other conditions, including
the replacements already made. Choose $W'_i$ in the collection with
\[
 \dim(\rho_i(A)\cap W'_i)=[\dim\rho_i(A)-c_i]_+
                         \le\dim(\rho_i(A)\cap g_iW_i).
\]
Here $g_iW_i$ has codimension $c_i$. Adding $\dim(A\cap\ker\rho_i)$
to both sides shows that the dimension stays minimal.
In an irreducible algebraic family the rank open is dense.

In particular we may use $T_{t_i}$ of Lemma~\ref{lem:binary}
on line $i$, with $t_i$ in any set of $2v_i c_i+1$ distinct
scalars, $v_i=k_i+1-c_i$. Some tuple in this finite product
therefore attains the formula.

Restricting to the diagonal can change the answer. If
$\rho_1=\rho_2=\mathrm{id}_{S_1}$ and $W_1=W_2$ is a line, then
$\dim(g_1W_1\cap g_2W_2)$ is zero for a general pair and one on
the diagonal.
\end{proof}

\guide{Why an intermediate subset can matter}
On $\CC^7$ with coordinates $(a,b,c,d,e,f,h)$ take the maps
$(e,f)$, $(a,b,c)$ and $(a,b,c,d)$ to $S_1,S_2,S_3$ in monomial
bases. For lines $W_i$, the empty and full subsets in
Lemma~\ref{lem:rank} give $1$. The last two maps impose five
scalar conditions on four coordinates. Their common kernel
has dimension three, so $J=\{2,3\}$ gives $3-1=2$.
Indeed these two trace conditions always leave the three
coordinates $e,f,h$ free. For general choices the projection
of the third line to the first three coordinates is a line
different from the second, forcing $a=b=c=d=0$.
The first condition then leaves one parameter in $(e,f)$
and $h$ remains free.

\section{Matching sections on several inner planes}\label{sec:defect}
Once the restrictions of an outer section are fixed, there
are two things to count. On each plane we may add any section
with zero trace. On the outer component we must require each
trace to lie in the corresponding image. The first count is
a sum. Lemma~\ref{lem:rank} makes the second a maximum over
subsets.

\subsection{The dimension on the central fiber}
Fix the components and points of \eqref{eq:pieces} and integral
twists $\mathbf k=(k_i)_{i\in I}$ with $k_i\ge0$. For $J\subseteq I$
raise the outer multiplicities in $J$ by one.
Use $L_i(j)=jH_i-\sum_\nu m_{i\nu}F_{i\nu}$ also for $j=-1$. Put
\[
\begin{aligned}
 D_J&=D_\varnothing-\sum_{i\in J}E_i,& H_J&=h^0(Y',D_J),\\
 T_i&=\sum_j\jetlen(m_{ij}),& a_i&=T_i-\jetlen(k_i),\\
 \beta_i&=h^0(B_i,L_i(k_i-1)),& \gamma_i&=h^1(B_i,L_i(k_i)),\\
 c_i&=a_i+\beta_i-\gamma_i,&
 \chi&=\chi(D_0)-\sum_iT_i .
\end{aligned}
\]

Here $T_i$ is the length of the $i$th group. The difference
$a_i$ may be negative since the twists need not be critical.
The numbers $\beta_i$ and $\gamma_i$ are the kernel and cokernel
dimensions of jet evaluation in degrees $k_i-1$ and $k_i$,
respectively. They measure failures of maximal rank at the critical
twist but can be positive even at maximal rank for other twists.
We will see that $c_i$ is the codimension of the inner trace image.
The system on a general fiber has Euler characteristic $\chi$.
The index of jet evaluation on $H^0(Y,D_0)$ is
$h^0(Y,D_0)-\sum_iT_i=\chi+h^1(Y,D_0)-h^2(Y,D_0)$. For a linear
map $T:V\to W$ we write
$\operatorname{ind}T=\dim V-\dim W=\dim\ker T-\dim\operatorname{coker}T$.

Glue $R_i\subset B_i$ to $E_i\subset Y'$ by an isomorphism
$\varphi_i:R_i\to E_i$. For $\varphi=(\varphi_i)_{i\in I}$, let
$M_\varphi(\mathbf k)$ denote the dimension of the space of tuples
$(f,(f_i)_i)$ with $f\in H^0(Y',D_\varnothing)$, $f_i\in H^0(B_i,L_i(k_i))$
and $f_i|_{R_i}=\varphi_i^*(f|_{E_i})$ for all $i$. The two line bundles
on $R_i$ have degree $k_i$, so their identification is unique up
to a scalar, absorbed by rescaling $f_i$. Since the attaching
lines are disjoint, the difference sequence in the proof of
Proposition~\ref{prop:union} applies along all of them at once.
Thus the matching tuples are exactly the sections on the
glued surface.

\begin{theorem}[Simultaneous gluing]\label{thm:multi}
For a general tuple
$\varphi\in\nobreak\prod_{i\in I}\operatorname{Isom}(R_i,E_i)$,
the dimension $M_\varphi(\mathbf k)$ attains its minimum
\begin{align}
 B(\mathbf k)
 &=\sum_i\beta_i+\max_{J\subseteq I}\left(H_J-\sum_{i\notin J}c_i\right)
 \label{eq:multi}\\
 &=\max_{J\subseteq I}
 \left(H_J-\sum_{i\notin J}a_i+\sum_{i\in J}\beta_i+
                                 \sum_{i\notin J}\gamma_i\right).\notag
\end{align}
Write $h^0_{\mathrm{gen}}(D)$ for the dimension of the section space of $D$ at very general new points of $Y$. Then
\[
 \left[h^0(Y,D_0)-\sum_i T_i\right]_+
      \le h^0_{\mathrm{gen}}(D)\le B(\mathbf k).
\]
If $h^2(Y,D_0)=0$ the lower bound is $[\chi+h^1(Y,D_0)]_+$,
in particular at least $[\chi]_+$.
\end{theorem}
\begin{proof}
Let $\rho_i$ be restriction from $V=H^0(Y',D_\varnothing)$
to $E_i$. Vanishing on the disjoint $E_i$ for $i\in J$ is
divisibility by the canonical section of $\sum_{i\in J}E_i$.
Thus the common kernel is $H^0(Y',D_J)$, of dimension $H_J$.
On the inner plane we have
\[
  0\longrightarrow\calO_{B_i}(L_i(k_i-1))
  \longrightarrow\calO_{B_i}(L_i(k_i))
  \longrightarrow\calO_{R_i}(k_i)\longrightarrow0
\]
since the points $q_{ij}$ miss $R_i$. The trace kernel has dimension
$\beta_i$. Serre duality gives $h^2(L_i(k_i))=0$ by negative
plane degree of the dual class. The dimension of the image
$W_i$ and its codimension are therefore
\[
 \dim W_i=N_{k_i}-T_i+\gamma_i-\beta_i,\qquad
 k_i+1-\dim W_i=T_i-\jetlen(k_i)+\beta_i-\gamma_i=c_i .
\]
In particular $0\le c_i\le k_i+1$ even at a noncritical twist.
The two defects have opposite signs because $\gamma_i$ adds
inner sections whereas $\beta_i$ counts those with zero trace.

In coordinates on $T_{p_i}Y$ we have
$\operatorname{Isom}(R_i,E_i)\simeq\operatorname{PGL}_2(\CC)$.
Lift $\varphi_i$ to $g_i\in\operatorname{GL}_2(\CC)$. Then
$(\varphi_i^{-1})^*W_i=g_iW_i$. For an outer section $f$
the matching equations are solvable precisely when
$\rho_i(f)\in g_iW_i$ for all $i$. Once they are solvable,
two choices of inner sections differ by an arbitrary tuple
of zero-trace sections. Forgetting the inner sections thus gives
\[
 M_\varphi(\mathbf k)=\sum_i\beta_i+
   \dim\{f\in V:\rho_i(f)\in g_iW_i\text{ for all }i\}.
\]
Lemma~\ref{lem:rank} gives $M_\varphi(\mathbf k)\ge B(\mathbf k)$
with equality for a general tuple of lifts. The rank condition
is open in $\varphi$ since scalars preserve $W_i$ and lifts exist
locally by normalizing one nonzero matrix entry.

Recall from Section~\ref{sec:family} that the plane automorphism
$[q:\tau]\mapsto[g_iq:\tau]$ realizes $\varphi_i$ by replacing
the vectors $q_{ij}$ with $g_iq_{ij}$. Thus each tuple of gluing
maps used in the minimum is realized by the construction there,
with the outer component $Y'$ fixed.

At distinct ordinary points the sections are the kernel of jet
evaluation on $H^0(Y,D_0)$. Its target has dimension $\sum_i T_i$,
giving the lower bound. For the upper bound choose one tuple
attaining the minimum. By semicontinuity some smooth fiber of
this particular family has at most $B(\mathbf k)$ sections.
The corresponding ordered tuple of new points lies in the open
set on which the same bound holds. Thus the bound holds at very
general points of $Y$.
\end{proof}

\subsection{The one-center theorem and the subset test}\label{proof:finite}
We return to $h^2(Y,D_0)=0$ when using the Euler characteristic to test
exactness. For one center the two terms of the maximum correspond to
allowing the outer trace to vary and requiring it to vanish.

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
For one center recall $a=T-\jetlen(k)$. Put $x=h^0(D_{\mathrm{out}}(k))$ and
$y=h^0(D_{\mathrm{out}}(k+1))$. Theorem~\ref{thm:multi} gives
\begin{equation}\label{eq:one}
 B(k)=\max(x-a+\gamma,y+\beta).
\end{equation}
The first inner hypothesis gives $\beta=0$. When $a=0$ the
jet map in degree $k-1$ is then injective between spaces of
the same dimension $N_{k-1}=T$. Multiplying by a line avoiding
the points gives surjectivity in degree $k$, since it induces
an isomorphism on the jet targets. Thus in this case we obtain
$\gamma=0$ without a further assumption. For $a>0$ this is the
second inner hypothesis.

Put $\chi_0=\chi(D_0)-\jetlen(k)$, so $x=[\chi_0]_+$.
If $a>0$, we have $y=[\chi_0-(k+1)]_+\le[\chi_0-a]_+$
because $a<k+1$. As $y\ge0$, taking the maximum with $x-a$
gives precisely $[\chi_0-a]_+$. If $a=0$ we need only
$y\le x$, by inclusion of the section spaces. In both cases
$B(k)=[\chi(D_0)-T]_+$. The lower bound in
Theorem~\ref{thm:multi} now gives equality.
\end{proof}

Theorem~\ref{thm:finite} holds without vanishing on $Y$ upon
replacing $\chi(D_0)$ throughout by $h^0(Y,D_0)$. In fact, at
any twist put $e=[h^0(Y,D_0)-T]_+$. Even with inner defects,
the two tests $x+\gamma\le a+e$ and $y+\beta\le e$ suffice.
Together they say $B(k)\le e$ by \eqref{eq:one}, while
Theorem~\ref{thm:multi} gives $h^0_{\mathrm{gen}}(D)\ge e$.

\begin{corollary}[Raising a subset of the multiplicities]\label{cor:corners}
Assume $h^2(Y,D_0)=0$. Suppose each $k_i$ is critical
as in \eqref{eq:critical} and $\beta_i=\gamma_i=0$. Write $J$ for the set of indices at which the multiplicity
is raised from $k_i$ to $k_i+1$. Then $B(\mathbf k)=[\chi]_+$
if and only if
\begin{equation}\label{eq:corners}
      H_J\le[\chi]_++\sum_{i\notin J}a_i\quad(J\subseteq I).
\end{equation}
In particular it suffices that every $D_J$ be exact.

The following symmetry statement holds for all nonnegative
twists, without the vanishing assumption. If the labels are partitioned into blocks with $c_i$ constant per block
and $H_J$ depending only on the cardinalities in each block,
the maximum in \eqref{eq:multi} is attained at a union of blocks.
More generally if only $H_J$ has this symmetry, order the $c_i$
decreasingly within each block. It suffices to take an initial
segment in each block and never split a tie. Entries with
$c_i=0$ may be omitted from $J$.
\end{corollary}
\begin{proof}
The lower bound in Theorem~\ref{thm:multi} gives
$B(\mathbf k)\ge[\chi]_+$ under the vanishing assumption.
Now use \eqref{eq:multi} and
\[
 \chi(D_J)=\chi+\sum_{i\notin J}a_i-
                         \sum_{i\in J}(k_i+1-a_i).
\]
Indeed raising $k_i$ by one costs $k_i+1$ conditions in
Euler characteristic, while the block itself costs
$\jetlen(k_i)+a_i$. As $0\le a_i<k_i+1$, taking positive
parts gives
$[\chi(D_J)]_+\le[\chi]_++\sum_{i\notin J}a_i$.
This proves the sufficiency of exactness at every corner.

For the symmetry assertion put $V_J=\bigcap_{i\in J}\ker\rho_i$.
Since $V_A\cap V_B=V_{A\cup B}$ and $V_A+V_B\subseteq V_{A\cap B}$,
\[
 H_A+H_B\le H_{A\cup B}+H_{A\cap B}.
\]
Adding $\sum_{i\in J}c_i$ to $H_J$ preserves this inequality
(supermodularity). If $A,B$ both maximize the resulting
function with value $m$, its values at their union and
intersection sum to at least $2m$. Neither exceeds $m$, so
both maximize. Under the block symmetry, exchanging a chosen
and an unchosen label in a block preserves the value. The
union with the exchanged set would enlarge the maximizer.
Thus a maximizer of largest cardinality contains every
block it meets. This is the symmetry argument in
\cite[Lemma~3.2]{Z36} applied within each block.
For varying $c_i$ take a maximizer of largest cardinality.
Exchanging a selected index for an unselected one of larger
$c_i$ in its block would strictly increase the value. Apply
the union argument within each tie, and finally drop all
indices of codimension zero since $H_J$ can only increase.
\end{proof}

\subsection{What the maximum detects}
For $I=\{1,2\}$ the four terms in the maximum are
\[
\begin{array}{ll}
 H_\varnothing-a_1-a_2+\gamma_1+\gamma_2,
     & H_{\{1\}}-a_2+\beta_1+\gamma_2,\\
 H_{\{2\}}-a_1+\gamma_1+\beta_2,
     & H_{\{1,2\}}+\beta_1+\beta_2 .
\end{array}
\]
The gluing maps vary separately, but both restrictions act on
the same outer space. The common kernel dimension $H_{\{1,2\}}$
need not be determined by $H_{\{1\}}$ and $H_{\{2\}}$.

\worked{septic}{Twelve double points on a septic}
Apply Theorem~\ref{thm:multi} to three copies of the opening
quartet. On each plane $k_i=4$, $a_i=c_i=2$ and
$\beta_i=\gamma_i=0$. Put the three noncollinear centers at
the coordinate vertices. A monomial $x^i y^j z^l$ of degree
seven vanishes to order at least four at all three vertices
if and only if each exponent is at most three. The possible triples are the permutations of
$(3,3,1)$ and $(3,2,2)$. At each center in $J$ the corresponding
exponent is bounded by two instead. Thus
\[
\begin{array}{c|rrrr}
 |J| &0&1&2&3\\ \hline
 H_J&6&3&1&0\\
 \sum_{i\notin J} c_i&6&4&2&0\\ \hline
 H_J-\sum_{i\notin J} c_i&0&-1&-1&0
\end{array}.
\]
The maximum is zero. All six outer sections are excluded by
matching the three traces. Since $N_7=36=12\jetlen(2)$, the
jet map at twelve very general points is an isomorphism.

\begin{samepage}
\worked{grouping}{Two groupings of the same points}
Keep the three centers and work again in degree seven. This time take
nine double and nine simple points. Put three double points
on each inner plane. For the coordinate vertices as double
points, the cubic space is spanned by $xyz$ and the quartic
space has dimension six, by the exponent count above.
The first general simple point kills the cubic. Each general
simple point cuts the remaining quartic space by one as long
as it is nonzero, since a nonzero section is nonvanishing on
an open set. Thus for $1\le s_i\le5$ simple points the
quartic dimension is $6-s_i=15-(9+s_i)$, giving
$\beta_i=\gamma_i=0$ and $c_i=s_i-1$ at $k_i=4$.

With $(s_1,s_2,s_3)=(3,3,3)$ the preceding table applies
unchanged. Hence the general system is empty. Redistribute
the simple points as $(5,2,2)$. Now $(c_1,c_2,c_3)=(4,1,1)$. The empty
and full sets still give zero in \eqref{eq:multi}, but
$J=\{1\}$ gives $3-1-1=1$. No other subset gives a positive
value. Indeed the kernel at the first center has dimension
three, and the other two traces together impose at most two
conditions on it. As the full matching space has dimension one
for general identifications, its section has zero trace at the
first center. It cannot lift to a general configuration.\par
\end{samepage}

\begin{example}[A section supported on the inner plane]\label{ex:defect}
Take $D_0=D(3;1^3)$ and a fourth general point as center.
Put two double points on the inner plane. Then $\chi=1$,
$T=6$, $k=3$, $a=0$. The quadratic with both doubles is the
double joining line, so $\beta=1$. A cubic double at these points contains their joining
line. The residual conics through the two points form a
four-dimensional vector space, so $\gamma=0$. A plane cubic with a triple point at the center is a union
of three lines through it, counted with multiplicities. The
three original points determine those lines. Thus $x=1$, $y=0$, and
\eqref{eq:one} gives $B(3)=1$ despite the nonzero $\beta$.
Here the inner trace has codimension $c=1$, so a general
identification excludes the unique nonzero outer trace up
to scale. The one remaining dimension consists of the double
joining line multiplied by the equation of the attaching
line, extended by zero on the outer component.
\end{example}

\begin{remark}\label{rem:general}
A one-parameter specialization need not dominate the configuration
space. One smooth fiber meeting the required rank bound suffices.
For plane systems intersect the open sets where each evaluation
map has its largest rank. There are only countably many integral
degrees, lists and labelings. On a fixed smooth
projective surface the same argument works for a fixed $D_0$ or
a countable list of line bundles. Uniformity over an arbitrary Picard variety
would be stronger. On $C\times\PP^1$ for an elliptic curve $C$,
the pullback of $\calO_C(y)$ has one section up to scalar, with
zero divisor $\{y\}\times\PP^1$. A general point avoids this
divisor for fixed $y$, but no point avoids it for every $y$.
\end{remark}

\section{Transporting open cones by point replacement}\label{sec:transport}
After proving Theorem~\ref{thm:transport}, we ask how much of its
converse follows from the growth of the matching dimension for a
fixed grouping.

\subsection{The block norm and the critical twist}\label{proof:transport}
We bound the change in direction for both tests in Theorem~\ref{thm:finite}.

\begin{proof}[Proof of Theorem~\ref{thm:transport}]
The inverse recovers the last outer weight $\alpha$ as the norm
of the block and divides the block by $\alpha$. It is smooth on
$\Omega_{r+s-1}$, so the image of $U_r\times U_s$ is open.
Fix a compact set $\mathcal A$ in the image and let
$\mathcal A_r,\mathcal A_s$ be the projections of its inverse
image. Put $\alpha_*=\min_{\mathcal A_r}\alpha>0$. Choose $\delta>0$
so the closed chordal $\delta$-neighborhood $\mathcal A'_r$ of
$\mathcal A_r$ is compact in $U_r$.

For an integral list of norm $R$ with direction in $\mathcal A$, the last block $\mm_{\mathrm{in}}$ has norm $x=\alpha R$.
Write $S_{\mathrm{in}}=\|\mm_{\mathrm{in}}\|_1$ for the sum of
its multiplicities and $T$ for its length. Let $\tau\ge0$ solve
$\tau(\tau+1)=2T=x^2+S_{\mathrm{in}}$.
By \eqref{eq:critical} and $x\le S_{\mathrm{in}}\le\sqrt s\,x$,
\[
 k=\lfloor\tau\rfloor,\qquad
 0\le\tau-x=\frac{S_{\mathrm{in}}-x}{\tau+x+1}\le\frac{\sqrt s-1}{2}.
\]
The last bound uses $\tau\ge x$. Thus $x<k+1$ and for $\ell=k,k+1$
we have $\eta=|x-\ell|\le C_s=(\sqrt s+1)/2$.

Let $R'$ be the outer norm after replacing $x$ by $\ell$ and $z$
the chordal distance between the two outer directions.
If $\theta$ is the angle between the lists, then
$z^2=2(1-\cos\theta)$. The cosine rule gives
$\eta^2=(R-R')^2+RR'z^2$, hence $Rz\le\eta$ if $R'\ge R$.
Otherwise $0<\eta=x-\ell<1\le \ell$, so $R'>R-1$ and
$2\eta^2\le x^2-\ell^2=R^2-(R')^2\le2R(R-R')$. Hence
$R'(R^2z^2-\eta^2)=(R-R')(\eta^2-R(R-R'))\le0$.
Thus $z\le C_s/R$.

To ensure $z\le\delta$ and meet both scale thresholds, take
\begin{equation}\label{eq:threshold}
 R\ \ge\
 \max\left\{\frac{M(\mathcal A_s)}{\alpha_*},\
                  M(\mathcal A'_r)+1,\ \frac{C_s}{\delta}\right\}.
\end{equation}
Indeed $x\ge \alpha_*R$, so exactness in degrees $k-1,k$ on the
inner plane and \eqref{eq:critical} give the two inner hypotheses.
For both choices of $\ell$ we have $R'>R-1\ge M(\mathcal A'_r)$,
so both outer lists are exact. Fix any $d\ge0$. Take $Y$ to be
the plane blown up at the first $r-1$ points and $D_0$ the class
of degree $d$ with just those multiplicities. We have $h^2(Y,D_0)=0$.
Choose the points and one more point $p$ so the two outer lists
are exact simultaneously. Their Euler characteristics are
$\chi(D_0)-\jetlen(\ell)$, $\ell=k,k+1$, so Theorem~\ref{thm:finite}
gives the required dimension after replacement. The new points
may be taken off the exceptional curves. This gives a plane
configuration attaining the expected dimension, hence the same
conclusion for very general plane points.
By Remark~\ref{rem:general} one very general configuration works for
all the integral systems.
\end{proof}

\worked{nineteen}{Two closed balls at nineteen points}
Insert the equal direction $e_{10}=(1^{10})/\sqrt{10}$ into its own
last coordinate. The resulting $w\in\Omega_{19}$ has nine entries
$1/\sqrt{10}$ and ten entries $1/10$. Using \cite[Theorem~B]{I}
in addition to Theorem~\ref{thm:finite}, we obtain exactness for
every positive integral list of norm $R\ge R_0$ whose direction
is at distance at most $h$ from $w$, in either row.
\[
\begin{array}{c|cr}
 \text{ten-point radius }t & h & R_0\\ \hline
 0.000003 & 0.00000094868329 & 1\,014\,539\\
 0.000425 & 0.00013439679782 & 5\,002\,017
\end{array}
\]
Write the direction as $(u_1,\ldots,u_9,\alpha v)$ with $\|v\|_2=1$
and put $u=(u_1,\ldots,u_9,\alpha)$. Its squared distance from $w$ is
$\|u-e_{10}\|_2^2+(\alpha/\sqrt{10})\|v-e_{10}\|_2^2$. Hence $\|u-e_{10}\|_2\le h$.
Write $u=(u\cdot e_{10})e_{10}+u^\perp$. The first coefficient
is at least $1-h^2/2$ and $\|u^\perp\|_2\le h$. The projection
of the last coordinate vector onto $e_{10}^\perp$ has norm
$3/\sqrt{10}$. Taking last coordinates therefore gives
$\alpha\ge(1-h^2/2-3h)/\sqrt{10}>0.31610026$.

To bound the inner direction put $Q(y)=y^2(1-y^2/4)$ and
replace the last entry of $e_{10}$ by $(1-t^2/2)/\sqrt{10}$ to get $p$.
Both rows satisfy $10Q(h)\le Q(t)$, so
$\|p\|_2^2=1-Q(t)/10\le(1-h^2/2)^2$.
If $\|v-e_{10}\|_2>t$, then $v\cdot e_{10}<1-t^2/2$.
The scalar product of the full direction with $w$ would be
\[
  \frac{\sum_{i=1}^9 u_i + \alpha(v\cdot e_{10})}{\sqrt{10}}
              <u\cdot p\le\|p\|_2\le 1-h^2/2,
\]
contrary to the distance bound. For the outer direction the
triangle inequality gives $h+C_{10}/R\le t$ after either
rounding, by $R_0(t-h)\ge C_{10}$ and the
estimate preceding \eqref{eq:threshold}.

The first row needs no scale condition at ten points. In the second
row the inner and both outer norms are at least
$\min\{0.31610026R_0,R_0-1\}>1\,581\,138.657$.
For any such norm $S$ the sum of the ten multiplicities is at least
$S\sqrt{10}(1-t^2/2)>4\,999\,999$. Integrality gives mean
at least $500\,000$, as required.
The script \texttt{verify.py} checks both rows. Run
\texttt{python3 -I verify.py} in its directory (\texttt{anc/} in
the Hexagon source package).

\begin{corollary}\label{cor:seed}
Given asymptotically exact cones at $10,\ldots,18$ points there
is such a cone at every $n\ge10$. More generally, from a finite
set of given cones of sizes $s_i>1$, iterating only these
replacements gives cones for every sufficiently large number of points if and only
if $\gcd_i(s_i-1)=1$.
\end{corollary}
\begin{proof}
In the first assertion write $n=n_0+9j$ with $10\le n_0\le18$.
In general each replacement adds $s_i-1$ to the count. Starting
with a single point, whose jets have maximal rank in every
degree by monomial evaluation, the possible counts
are precisely $1+\sum_i u_i(s_i-1)$ with $u_i\ge0$ integral.
If the increments have gcd one they generate all residues
modulo any one increment, already by nonnegative sums in that
finite group. Adding the chosen increment fills every residue
above a fixed bound. The converse is immediate.
\end{proof}

\begin{remark}\label{rem:equal-preimage}
The inverse image of the equal direction under the insertion map on the full weight spheres has outer weights
proportional to $(1^{r-1},\sqrt s)$ and inner weights proportional
to $(1^s)$. Thus for $r,s>1$ it requires unequal outer weights.
For $b$ quartets and $e$ singletons the outer weights are
proportional to $(2^b,1^e)$ and the four inner weights are equal
on each plane.
In particular, the equal-weight null class of degree $\sqrt n$
with $n=4b+e$ comes from
\[
 \sqrt n H-2\sum_{i=1}^b E_i-\sum_{i=b+1}^{b+e} E_i,\qquad
              2H-F_1-F_2-F_3-F_4 .
\]
For $n=36$, $e=0$, the outer class is twice the anticanonical
class on the nine-point blow-up. When $n>36$ and $e\in\{0,2,3,\ldots\}$,
\cite[Proposition~2.2]{Z36} proves strict nefness of the outer
class. This identifies the numerical input of that proof. The
two finite rank tests in Example~\ref{ex:quartets} require more
information. They use only one inner direction, whereas
Theorem~\ref{thm:transport} requires open sets at both inputs.
\end{remark}

\subsection{Which inner directions can occur?}
If a limiting class has negative intersection with a curve,
subtracting a small multiple of that curve increases the
Euler characteristic to quadratic order. This gives a
necessary test both for exactness of an inner list and for
subquadratic growth of the entire matching space.

\begin{proposition}[Quadratic obstruction]\label{prop:obs}
Fix a plane blow-up, possibly at infinitely near points,
and an isotropic class $P=D(1;w)$ on it. Let $D_j$ be integral
classes with $D_j/R_j\to P$ and $R_j\to\infty$. If $P$ is not
nef, there exists $\epsilon_0>0$ such that
$h^0(D_j)-[\chi(D_j)]_+\ge\epsilon_0R_j^2$ for all large $j$.
\end{proposition}
\begin{proof}
\enlargethispage{\baselineskip}
Choose a curve $C$ with $PC=-\epsilon<0$. Take $\theta>0$ so
small that $1-\theta HC>0$ and $\theta\epsilon+\theta^2 C^2/2>0$.
For $\ell=\lfloor\theta R_j\rfloor$,
\[
 \frac{\chi(D_j-\ell C)-\chi(D_j)}{R_j^2}
     \longrightarrow \theta\epsilon+\theta^2 C^2/2 .
\]
In fact the numerator is
$-\ell D_jC+(\ell^2 C^2+\ell KC)/2$ by Riemann--Roch.
The plane degree of $(D_j-\ell C)/R_j$ tends to $1-\theta HC>0$,
so $K-D_j+\ell C$ eventually has negative plane degree and
$h^2(D_j-\ell C)=0$. Multiplication by the section of $\ell C$
gives $h^0(D_j)\ge h^0(D_j-\ell C)\ge\chi(D_j-\ell C)$.
Now $\chi(D_j)/R_j^2\to P^2/2=0$, so replacing $\chi(D_j)$
by $[\chi(D_j)]_+$ in the numerator costs only $o(R_j^2)$.
We may take $\epsilon_0$ to be half the displayed limit.
\end{proof}

\begin{lemma}\label{lem:irrational}
Work on a blow-up of the plane, allowing infinitely near centers,
with multiplicities in the total-transform basis.
If $w\ge0$ has norm one, $P=D(1;w)$ is nef and
$\sum_iw_i<3$, then $w$ is rational. In particular every
relatively open patch of nef unit vectors in the nonnegative
orthant with at least two coordinates satisfies $KP>0$.
\end{lemma}
\begin{proof}
Suppose $w_i$ is irrational. Density modulo one of the multiples
of $w_i$ gives $b\in\ZZ^n$ supported on $i$ and $e\in\ZZ$
with $0<\xi=w\cdot b-e<(3-\sum_iw_i)/2$.
For an integer $N>0$, place the $N^n+1$ vectors $dw\bmod\ZZ^n$,
$0\le d\le N^n$, in $N^n$ half-open cubes of side $1/N$.
Subtract two in the same cube. Taking $N\to\infty$ gives
$d_j>0$ and $\mm_j\in\ZZ^n$ with
$r_j=d_jw-\mm_j\to0$. The $d_j$ tend to infinity since
no fixed positive denominator clears $w_i$.
Put
\[
 A_j=(d_j+e)H-\sum_i(m_{j,i}+b_i)E_i=d_jP+B_j,\qquad
 B_j=eH-\sum_i(b_i-r_{j,i})E_i .
\]
Here $B_j$ stays bounded and $PB_j=-\xi+w\cdot r_j$.
Using $P^2=0$ we find
\[
 PA_j=-\xi+o(1),\qquad
 \frac{\chi(A_j)}{d_j}=PB_j-\frac{KP}{2}+O(1/d_j)
       \longrightarrow (3-\textstyle\sum_i w_i)/2-\xi>0 .
\]
For large $j$, $H(K-A_j)=-3-d_j-e<0$, so $h^2(A_j)=0$
and $h^0(A_j)\ge\chi(A_j)>0$. But $PA_j<0$, contradicting
nefness. A relative neighborhood of a vector with sum
less than three contains irrational vectors with the same strict
inequality. At sum three, rotate two positive entries while
keeping their squared sum fixed. Their sum decreases in one
direction if they differ and in either direction if they agree.
This produces a point of the patch with sum less than three,
again impossible.
\end{proof}

\begin{proposition}[Small inner planes]\label{prop:small}
Let $2\le s\le9$ and $u\in\Omega_s$. There are integral lists
of norm tending to infinity and direction tending to $u$, exact
in both critical degrees, if and only if $D(1;u)$ is nef on $X_s$.
The set of such directions has empty interior. Every such ray is rational
and gives exactness at every integral scale in every degree.
\end{proposition}
\begin{proof}
Recall that $d_+$ is the least degree with $N_{d_+}\ge T$ and $d_-=d_+-1$. By Section~\ref{proof:transport}, both $d_\pm/R$ tend to one.
Use Proposition~\ref{prop:obs} for necessity. The sum of the
unit weights is at most $\sqrt s$, with equality at sum three
only for nine equal weights. Lemma~\ref{lem:irrational} proves
rationality in all remaining cases and excludes interior.

Take the primitive integral generator $F=D(d;\mm)$ of a
nef ray with $KF<0$. Since $F^2=0$, Riemann--Roch gives
$\chi(F)=1-KF/2$, so $KF$ is even and $\chi(F)\ge2$.
Also $h^2(F)=0$ by plane degree. Write $|F|=Z+|M|$ with
fixed part $Z$. Since $F$ is nef and $F^2=0$, we have
$FM=FZ=0$. Two general members of $|M|$ have no common
component, so $M^2\ge0$. By the index theorem the intersection
form on $F^\perp$ is negative semidefinite with radical
$\RR F$. Hence $M$ is proportional to $F$. Primitivity makes
the factor a positive integer, and $HM\le HF$ makes it one.
Numerical and linear equivalence agree on a plane blow-up,
so $Z$ is an effective divisor linearly equivalent to zero
and must vanish.

Two general members now have intersection zero and no common
component, hence there are no base points. The image of the
resulting morphism is a curve since $F^2=0$ and $h^0(F)>1$.
In the Stein factorization $f:X_s\to C$ we have
$f_*\calO_{X_s}=\calO_C$. Thus $H^1(C,\calO_C)$ injects into
$H^1(X_s,\calO_{X_s})=0$, so $C\simeq\PP^1$. The line bundle
of $F$ is pulled back from a positive-degree line bundle on $C$.
By primitivity this degree is one, so a general member is a
smooth connected fiber. Adjunction and $KF<0$ give $KF=-2$.
The projection formula now gives $h^0(tF)=t+1=\chi(tF)$.
The preceding degree $tF-H$ is empty since $F(tF-H)=-d<0$.
Every integral list in this direction is $t\mm$ with integral
$t$, since a common divisor of the $m_i$ divides $d$ by
$d^2=\sum m_i^2$ and $F$ is primitive.

For nine equal weights choose nine distinct points on a smooth
cubic $C$ with $\calO_C(3)(-\sum p_i)$ non-torsion. Varying
one point avoids the countably many forbidden choices. The
transform $F$ of the cubic is integral of square zero, hence
nef. In the restriction sequence for $tF$ the quotient
$\calO_F(tF)$ is a nontrivial degree-zero line bundle for
every $t\ge1$, by the choice of the points. It has no sections,
so $h^0(tF)=h^0((t-1)F)=1=\chi(tF)$. Again $tF-H$ is empty.
These tests transfer to very general points by semicontinuity.
In both cases $h^0(tF)=\chi(tF)$ gives surjectivity because
$h^2(tF)=0$. Injectivity in the preceding
degree propagates down by multiplication by a line, and
surjectivity propagates up by a line missing all points.
\end{proof}

\begin{example}[Quartets of equal multiplicities]\label{ex:quartets}
Let $m,b,e$ be integers with $m>0$ and $n=4b+e$ with $b\ge1$, $e\ge0$. Group $4b$ points
of multiplicity $m$ into quartets, leaving $e$ ordinary points of multiplicity
$m$ on the outer surface. On the plane of each quartet the conic
pencil $F=2H-E_1-\cdots-E_4$ gives
\[
 h^0(mF-H)=0,\qquad h^0(mF)=m+1,\qquad h^1(mF)=0.
\]
Since $4\jetlen(m)=\jetlen(2m)+m$, the critical twist is $2m$,
the trace has codimension $m$, and $\beta=\gamma=0$.
The restrictions are the degree-$m$ products of the two
leading conics. For the four vertices of the unit square
their leading forms span $\langle x^2,y^2\rangle$, the choice in
the proof of \cite[Proposition~3.3]{Z36}. This is the equal-multiplicity
case of the calculation in Lemma~\ref{lem:quartet}.

Write $D_j=D(d;j^b,m^e)$ at $b+e$ very general points and put
$\chi=N_d-(4b+e)\jetlen(m)$. Raising the multiplicity at a subset of the
first $b$ points gives dimensions depending only on its size,
since relabeling those points preserves all generic dimensions.
Corollary~\ref{cor:corners} gives
\[
 B(2m,\ldots,2m)=
     \max\{h^0(D_{2m})-bm,\ h^0(D_{2m+1})\}.
\]
If both outer systems are exact, their dimensions are
$[\chi+bm]_+$ and $[\chi-b(m+1)]_+$, so the maximum is $[\chi]_+$.
For $e=0$ this recovers the four-point case of
\cite[Theorem~2]{BZ}. In their notation
$n_1=b$ counts groups, $n_2=4$ counts points per group and $k=2m$. For any $e\ge0$ the hypotheses in
\cite[Proposition~3.3]{Z36} give
$h^0(D_{2m})=\chi+bm$ by surjectivity and $h^0(D_{2m+1})=0$ by
injectivity. The maximum is $[\chi]_+$.

For the bound $B(2m,\ldots,2m)$ to equal $[\chi]_+$, the
following weaker conditions are necessary and sufficient.
\[
 \begin{array}{c|cc}
 & h^0(D_{2m}) & h^0(D_{2m+1})\\ \hline
 \chi\le0 & \le bm & =0\\
 \chi\ge0 & =\chi+bm & \le \chi .
 \end{array}
\]
Indeed each term of the maximum must be at most $[\chi]_+$, and
$h^0(D_{2m})\ge \chi+bm$. At $\chi=0$ both endpoint conditions in
\cite[Proposition~3.3]{Z36} are necessary for this estimate.
For $\chi<0$ the map for $D_{2m}$ may fail to be surjective.
For $\chi>0$ the map for $D_{2m+1}$ may have a nonzero kernel.
Necessity here concerns the central bound alone.

For eight simple points ($b=2$, $e=0$, $m=1$) both relaxations
occur. In degree two the double joining line gives outer
dimensions $1,0$ and $\chi=-2$. In degree three a cubic with two
double points is the joining line times a conic through both,
and the triple line survives the higher test. The dimensions
are $4,1$ and $\chi=2$. The maximum gives $0$ and $2$, respectively,
in the two critical degrees.

For nine equal multiplicities the cubic above gives
$9\jetlen(m)=\jetlen(3m)+3m$ and again both $\beta$ and $\gamma$ vanish.
\end{example}

\subsection{When is the matching dimension subquadratic?}
Let $Y$ be the plane blown up at the retained points and $Y'$
its further blow-up at the centers. All these plane points are
distinct. Take $D_0$ of degree $d$ with the retained multiplicities.

\begin{corollary}[A nef criterion for subquadratic growth]
\label{cor:limit}
Group the multiplicity vector $\mm$ into a list $\mm^{(0)}$ of
entries retained on the outer surface and $b$ nonempty blocks
$\mm^{(i)}=(m_{i1},\ldots,m_{is_i})$, $1\le i\le b$. Fix the
grouping and the marked components $Y',B_i$ of
Section~\ref{sec:family}. Let the total norm $R$ tend to
infinity with $d/R\to1$ and the normalized list tending to a
positive unit vector. Put $x_i=\|\mm^{(i)}\|_2$ and
\[
 w=\lim\frac{(\mm^{(0)},x_1,\ldots,x_b)}{R},\qquad
 v_i=\lim\frac{\mm^{(i)}}{x_i} .
\]
For each list choose arbitrary gluing maps $\varphi_i:R_i\to E_i$
and nonnegative integral twists $k_i$. Both may vary with the
list. In the notation of Theorem~\ref{thm:multi},
\[
 M_\varphi(\mathbf k)=o(R^2)\quad\Longleftrightarrow\quad
 \begin{cases}
 k_i=x_i+o(R)&\text{for all }i,\\
 D(1;w)\text{ is nef}&\text{on the outer blow-up},\\
 D(1;v_i)\text{ is nef}&\text{on each inner blow-up}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
For any tuple the target of the difference of restrictions
has dimension $\sum_i(k_i+1)$. Thus
\[
 0\le h^0(D_\varnothing)+\sum_i h^0(L_i(k_i))-M_\varphi(\mathbf k)
                          \le\sum_i(k_i+1).
\]
Only $M_\varphi$ depends on the gluing, so Theorem~\ref{thm:multi}
gives $0\le M_\varphi(\mathbf k)-B(\mathbf k)\le\sum_i(k_i+1)$.

Suppose $M_\varphi(\mathbf k)=o(R^2)$. First we must bound
the twists, since the right side above also depends on them.
Sections of $L_i(k_i)$ vanishing on $R_i$ extend by zero.
Counting the conditions in degree $k_i-1$ gives
\[
 \jetlen(k_i)-T_i\le\beta_i\le M_\varphi(\mathbf k).
\]
As $T_i=O(R^2)$, this forces $k_i=O(R)$. Thus matching costs
only $O(R)$ dimensions, and every component has $h^0=o(R^2)$.

Write $\chi_\alpha$ for the Euler characteristics on the
components. Each has $h^2=0$ by plane degree. Hence
$[\chi_\alpha]_+\le h^0_\alpha=o(R^2)$, where $h^0_\alpha$
denotes the corresponding section dimension. On the other hand
\[
 \sum_\alpha\chi_\alpha=\chi+\sum_i(k_i+1)=o(R^2)
\]
by the difference sequence and $d/R\to1$.
As the number of components is fixed, the sum of the negative
parts is also $o(R^2)$. In particular, on the $i$th inner plane
\[
  2\chi(L_i(k_i))=k_i^2-x_i^2+O(R)=o(R^2).
\]
The limit of $x_i/R$ is positive. Dividing the difference of
squares by $k_i+x_i\ge x_i$ gives $k_i=x_i+o(R)$ and
$k_i/x_i\to1$.
Proposition~\ref{prop:obs}
applied to $D_\varnothing$ at scale $R$ and to $L_i(k_i)$ at
scale $x_i$ proves nefness on the stated surfaces.

Conversely, let $P$ be any of the stated nef classes, so
$PH=1$ and $P^2=0$. For an integral class $A$ on its surface put
$j=1+\lfloor[PA]_+\rfloor$. Then $P(A-jH)<0$, so $A-jH$ has
no sections. Choose a line missing the points, also denoted by
$H$. For $0\le l<j$, restriction to this line gives
\[
 h^0(A-lH)-h^0(A-(l+1)H)
      \le h^0(\PP^1,\calO(AH-l))=[AH-l+1]_+ .
\]
Summing gives $h^0(A)\le j[AH+1]_+$.
If $A/R$ tends to a positive multiple of $P$, then $j=o(R)$
and $AH=O(R)$. Apply this estimate to $D_\varnothing$ and to
$L_i(k_i)$ on their respective components. The central sections
inject into the direct sum of these section spaces, giving
$M_\varphi(\mathbf k)=o(R^2)$ for every tuple. Taking a minimizing
tuple for each list proves the same equivalence for $B(\mathbf k)$.
\end{proof}

If the points vary, the necessity argument up to the
componentwise $o(R^2)$ bounds is unchanged. For each integral
class the dimension of the section space at very general points
is at most that for the chosen configuration. We can impose these
countably many bounds on one fixed very general blow-up
of each type. Proposition~\ref{prop:obs} then gives the
necessary nefness on those surfaces.

Critical twists satisfy $k_i=x_i+O(1)$ by the rounding bound
in Theorem~\ref{thm:transport}. Thus the directions with a
subquadratic bound are exactly the image of the product of
the nef directions. If this image contains an open set, its
inverse image contains a product of nonempty open sets. Hence
each factor must itself contain an open set of nef directions. For bounded
perturbations of multiples of fixed nef data the converse proof
gives $O(R)$. Neither growth bound determines exactness.

\guide{A grouping that loses exactness on the central fiber}\phantomsection\label{ex:quadratic}
Four equal multiplicities $m$ in degree $2m$ give $m+1$ sections by the
conic pencil. Take the two outer points and
the new center noncollinear, and put the other two points at
distinct affine points on the inner plane. Its inner direction is
$(1,1)/\sqrt2$, whose degree-one class meets the joining line
negatively. Uniformly in the gluing map $\varphi$,
\[
                   \min_{k\ge0} M_\varphi(k)=m^2/3+O(m).
\]
For $m\le k\le2m$ put $t=2m-k$. The sections supported on just
one component give
\[
 M_\varphi(k)\ge h^0(D(2m;m,m,k+1))+h^0(D(k-1;m,m))
       =\jetlen(t)+(m-t)^2\ge m^2/3.
\]
Indeed, in coordinates with the three outer points at the vertices,
the first space counts pairs of nonnegative exponents with sum
less than $t$. In the inner plane the two exponents at the
coordinate vertices are each at most $k-1-m$, with no further
constraint on their sum. This gives $(k-m)^2$ choices, also
zero at $k=m$. The lower bound follows from
\[
 \jetlen(t)+(m-t)^2=\frac{m^2}{3}
                 +\frac32(t-2m/3)^2+\frac t2 .
\]
For $k<m$ use monotonicity of the first term, and for $k>2m$
that of the second. For the upper bound choose $t$ nearest to
$2m/3$. The two spaces supported on single components form
the kernel of the common trace on matching pairs. Its rank
is at most $k+1=O(m)$ for every identification. Thus even
an exact output at every scale can have a quadratic excess
for a prescribed grouping.

\readinggroup{B.\enspace Taylor rows, lifting and four-point collisions}
\section{Exact degeneration and the first obstruction to lifting}\label{sec:filter}
A twist compares traces in one degree. Even the best choice above
leaves a quadratic excess. In \emph{exact degeneration}, one normalized
matrix tests the same outer section in all local Taylor degrees
at every center. At $t=0$ it imposes the conditions of the flat
limit. A solution need not lift. The linear term in the deformation
parameter $t$ gives the first obstruction.

\subsection{The rows at one center}\label{sec:rows}
Return to a smooth projective surface $Y$ with a line bundle $D_0$
and a point $p$. Fix a finite-dimensional subspace
$V\subseteq H^0(Y,D_0)$, local coordinates $x,y$ at $p$ and a local
frame of $D_0$. Let $V_j$ consist of the sections in $V$ vanishing
to order at least $j$ at $p$. For distinct points
$Q_i\in T_pY\simeq\mathbb A^2$ with multiplicities $m_i$, put
\[
 J:\CC[x,y]\longrightarrow
 Z=\bigoplus_i\CC[x,y]/\mathfrak m_{Q_i}^{m_i},\qquad
 Z_j=J(\CC[x,y]_{\le j}),\quad Z_{-1}=0 .
\]
Here $J$ takes a polynomial to its residue classes and $Z_j$
filters the target by polynomial degree. Recall that $S_j$ is
the space of binary forms of degree $j$. Let $B_j\subseteq S_j$
be the space of degree-$j$ parts of polynomials in $\ker J$ of
degree at most $j$. These are the \emph{allowed forms} in degree
$j$. The map $S_j\to Z_j/Z_{j-1}$ is onto, with kernel $B_j$.
A form is
in the kernel precisely when terms of lower degree can be added
to it to give a polynomial in $\ker J$. Put
\[
 h_j=\dim(V_j/V_{j+1}),\qquad c_j=\dim(Z_j/Z_{j-1}).
\]
The $V_j$ decrease to zero. Indeed a section with zero Taylor
series has zero germ by injectivity of completion and hence
vanishes on the integral surface $Y$. Since $V$ has finite
dimension the filtration reaches zero in finite degree. Likewise
the Chinese remainder theorem makes $J$ onto, and finitely many
polynomial representatives of a basis of $Z$ give $Z_j=Z$ for
large $j$. Thus $\sum h_j=\dim V$ and
$\sum c_j=\dim Z=\sum_i\jetlen(m_i)$. The quotient map above
identifies $c_j$ with the codimension of $B_j$ in $S_j$. A \emph{row of degree $j$}
means the whole block of $c_j$ scalar equations with target
$S_j/B_j$.

\guide{The flat limit}
The spaces $B_j$ determine the ideal of the flat limit. Indeed, let
$\bar x,\bar y$ denote the coordinate images in $Z$. The map
\[
 \CC[t,x,y]\longrightarrow\bigoplus_{j\ge0} Z_j t^j\subset Z[t],
 \qquad (t,x,y)\longmapsto(t,t\bar x,t\bar y)
\]
is surjective. In degree $j$ a monomial $\bar x^a\bar y^b t^j$
with $a+b\le j$ is the image of $x^ay^bt^{j-a-b}$.
Choose a basis of $Z$ adapted to the $Z_j$. A basis vector $e$
first appearing in $Z_j$ occurs with every power of $t$ at
least $j$ and with none below $j$. Thus the vectors $t^je$
form a free $\CC[t]$-basis of the image algebra. After inverting
$t$ we recover $Z[t,t^{-1}]$ with the coordinates scaled by $t$,
so the moving fibers are the fat points at $tQ_i$.

In degree $j$ the multiples of $t$ \emph{in this algebra} are
$Z_{j-1}t^j$. Thus the special fiber is $\bigoplus_j Z_j/Z_{j-1}$,
and its quotient map in degree $j$ is exactly
$S_j\to Z_j/Z_{j-1}$. This proves that the limit ideal is
$\bigoplus_j B_j$. This homogeneous ideal of highest-degree
parts is also called the \emph{symbol} of the collision in
Part~IV. The following normalization expresses evaluation in
the free basis just constructed.

\guide{The normalized matrix}
Let the points approach $p$ along $tQ_i$. In the chosen local
frame write the Taylor expansion of $f\in V$ as $f=\sum_{s\ge0} f_s$, with $f_s\in S_s$ the Taylor
term of degree $s$. Evaluation on $tQ_i$ becomes
$\sum_s t^sJ(f_s)$ after rescaling the coordinates by $t$,
an invertible change of the target for $t\ne0$.

Split the filtration of $Z$ and let $\pi_j:Z\to Z_j/Z_{j-1}$
be the resulting projection. We define the normalized matrix
$T(t)$ on $V$ with target $\bigoplus_{j\ge0} Z_j/Z_{j-1}$
by its rows
\[
  (T(t)f)_j=t^{-j}\pi_j\Bigl(\sum_{s\ge0}t^sJ(f_s)\Bigr)
             =\sum_{s\ge j}t^{s-j}\pi_j J(f_s).
\]
Indeed $\pi_j$ annihilates $Z_{j-1}$, so there are no negative
powers. The row reads off the coordinates of evaluation in the
basis vectors $t^je$ above. Its constant term is the class of
$J(f_j)$ and depends only on $f_j\bmod B_j$. Thus $T(t)$ is
defined over $\CC[[t]]$ with $T_0=T(0)$. We have $f\in\ker T_0$ precisely when
$f_j\in B_j$ for every $j$. The coefficient of $t$ in this
same row is $\pi_jJ(f_{j+1})$.

Over $\CC((t))$ the row scaling is invertible. Any minor
nonzero at zero therefore gives a rank lower bound for actual
jet evaluation on the generic fiber. In local coordinates on
$Y$ one may use the pointed \'etale construction of
Section~\ref{sec:family}. Equivalently a formal arc with such
a minor meets the open rank locus, which is consequently
nonempty on the configuration space.

The same filtered rank argument appears in
\cite[Lemma~2.1]{Z36}. Here we split the target filtration.
In that notation the $j$th coefficient maps into $Z_j$, and
its class modulo $Z_{j-1}$ vanishes precisely when $f_j\in B_j$.
The splitting retains a matrix whose first derivative we will
also use.

\begin{proposition}[All-degree collision bound]\label{prop:filter}
The kernel dimension of jet evaluation on $V$ at very general
new points is at most $\sum_j[h_j-c_j]_+$ and the cokernel
dimension is at most $\sum_j[c_j-h_j]_+$. Each bound exceeds
the corresponding dimension by the same amount. In particular, if
$h_j\le c_j$ for every $j$ or $h_j\ge c_j$ for every $j$, the
new evaluation has maximal rank.
\end{proposition}
\begin{proof}

Put $K_j=\ker T(0)\cap V_j$ and let $U_j$ be the image
of $V_j$ in $S_j$ under $f\mapsto f_j$. The kernel of this
map on $V_j$ is $V_{j+1}$, so $\dim U_j=h_j$. On $K_j$
the same map has kernel $K_{j+1}$ and image contained in
$U_j\cap B_j$. Equality with the intersection is unnecessary,
since a possible leading form may still fail a higher row.

Replacing every $Q_i$ by $gQ_i$ replaces $B_j$ by $gB_j$
and leaves $U_j$ and $c_j$ unchanged. By
Lemma~\ref{lem:binary} a single general $g\in\operatorname{GL}(T_pY)$
gives intersection dimension $[h_j-c_j]_+$ in all relevant
degrees at once. Summing bounds $\dim\ker T(0)$, hence the
kernel dimension for very general points by openness of the
rank condition. Both the original and normalized maps have
index $\sum_j(h_j-c_j)$. Subtracting this index from the
kernel bound gives the cokernel bound. Since
$[h_j-c_j]_+=h_j-\min(h_j,c_j)$, the two errors are both
the actual rank minus $\sum_j\min(h_j,c_j)$. Under either
sign hypothesis the kernel bound equals $[\dim V-\dim Z]_+$.
\end{proof}

\begin{example}[A cubic for which every single twist loses rank]\label{ex:cubic}
Consider cubics double at one fixed point and passing through
a second. Take these points and the collision center as the
three coordinate vertices. In the chart at the center the
exponents of the first two coordinates are bounded by one and
two, respectively. Thus $(h_j)=(1,2,2,1,0,\ldots)$.
For two further double points we have
$\dim Z_j=1,3,5,6,\ldots$ by Example~\ref{ex:defect}, so
$c_j=h_j$. Proposition~\ref{prop:filter} gives an empty system.
Yet no single twist in \eqref{eq:one} gives a zero bound.
For $k\ge3$ the double joining line, multiplied by forms of
degree $k-3$, gives $\beta>0$. For $k=0,1,2$, respectively,
$x=\sum_{j\ge k}h_j$ is $6,5,3$ and $a=6-\jetlen(k)$
is also $6,5,3$. But $\gamma=6-\dim Z_k$ is $5,3,1$,
so $x-a+\gamma>0$.
\end{example}

\subsection{Counting rows at several centers}\label{sec:paths}
At a single center we read the rows by increasing degree.
At several centers we can read the next degree at one center,
or at a set of centers together. The simultaneous step uses
exactly the common kernels of Lemma~\ref{lem:rank}. The order
in which we count rows is independent of the speeds of the
collisions.

For distinct centers $p_1,\ldots,p_b$ and $\alpha\in\ZZ_{\ge0}^b$ put
\[
 V(\alpha)=\{f\in V:\operatorname{ord}_{p_i} f\ge\alpha_i\text{ for all }i\},
 \qquad v(\alpha)=\dim V(\alpha).
\]
At $p_i$ let $Q_{i\nu}$ be the displacement vectors of its
group, $B_{i,j}\subseteq S_j$ the allowed forms in degree $j$,
and $c_{i,j}$ their codimension. Thus $B_i$ denotes the inner
surface and $B_{i,j}$ its space of traces in degree $j$.
Start at $\alpha=0$. In a step choose a nonempty set $A$ of
centers and replace $\alpha$ by
$\alpha'=\alpha+\one_A$, where $\one_A$ is its indicator vector.
Stop when $v(\alpha)=0$ and all remaining $c_{i,j}$ are zero.

\begin{proposition}[Simultaneous collision in all degrees]\leavevmode\label{prop:severalrows}%
For a step as above put
\[
 r(\alpha,A)=\min_{J\subseteq A}
 \left(v(\alpha)-v(\alpha+\one_J)
                 +\sum_{i\in A\setminus J}c_{i,\alpha_i}\right).
\]
The rank at very general new points is at least $\sum r(\alpha,A)$
along any such path. Thus the kernel and cokernel dimensions are
bounded respectively by
\[
 \sum_{\mathrm{steps}}\big(v(\alpha)-v(\alpha')-r(\alpha,A)\big),\qquad
 \sum_{\mathrm{steps}}\left(\sum_{i\in A}c_{i,\alpha_i}-r(\alpha,A)\right).
\]
Both bounds exceed the respective dimensions by the actual rank
minus $\sum r(\alpha,A)$. Thus the same paths minimize both.
For the complete series of Theorem~\ref{thm:multi}, the least
kernel bound over paths is at most $B(\mathbf k)$ for every
tuple of twists $\mathbf k$.
\end{proposition}
\begin{proof}
Write $R_{\mathrm{prev}}$ for all earlier rows of the
normalized limit matrix, and $R_A$ for the rows of the next
step. All the terms tested earlier at $p_i$ have degree
less than $\alpha_i$, so $V(\alpha)\subseteq\ker R_{\mathrm{prev}}$.
The rank gain is
\[
 \dim\ker R_{\mathrm{prev}}-
 \dim(\ker R_{\mathrm{prev}}\cap\ker R_A)
     =\rk(R_A|_{\ker R_{\mathrm{prev}}})
     \ge \rk(R_A|_{V(\alpha)}).
\]
On $V(\alpha)$, before passing to the allowed-form quotients,
the Taylor maps for $i\in J\subseteq A$ have common kernel
$V(\alpha+\one_J)$. Lemma~\ref{lem:rank} gives
\[
 \dim\ker(R_A|_{V(\alpha)})=
 \max_{J\subseteq A}\left(v(\alpha+\one_J)-
                        \sum_{i\in A\setminus J}c_{i,\alpha_i}\right)
\]
for general changes of coordinates on the inner planes.
Subtracting this from $v(\alpha)$ gives exactly $r(\alpha,A)$.
The spaces $V(\alpha)$ are fixed independently of all these
changes. Thus each step gives a nonempty open condition on
the same irreducible product of linear groups, and their finite
intersection is nonempty. One change per center suffices.

Sum the rank gains and pass to very general points as before.
The drops $v(\alpha)-v(\alpha')$ telescope to $\dim V$,
while the processed $c_{i,\alpha_i}$ sum to the dimension
of the target by the stopping rule. Subtracting the rank
bound gives both assertions on dimension.

For the last assertion take any path to $\mathbf k$, then
advance all centers together once, then continue to the
stopping condition. At a step before $\mathbf k$ the full
Taylor map on $V(\alpha)$ has rank $v(\alpha)-v(\alpha')$,
since its kernel is $V(\alpha')$. Passing to the quotients
by the allowed forms lowers this rank by at most
$\sum_{i\in A}(\alpha_i+1-c_{i,\alpha_i})$. This bounds the
contribution of the step to the kernel estimate.
By homogenization $B_{i,j}$ is the image of
$H^0(B_i,L_i(j))$ on $R_i$, with restriction kernel
$H^0(B_i,L_i(j-1))$. Thus
\[
 \sum_{0\le j<k_i}(j+1-c_{i,j})=\sum_{0\le j<k_i}\dim B_{i,j}
              =h^0(B_i,L_i(k_i-1))=\beta_i
\]
by telescoping from $h^0(B_i,L_i(-1))=0$. The steps before
$\mathbf k$ therefore contribute at most $\sum_i\beta_i$.
At $\mathbf k$ the trace description gives $c_{i,k_i}=c_i$.
Here $v(\mathbf k+\one_J)=H_J$, so substitution in the
definition of $r(\mathbf k,I)$ gives the contribution
\[
 \max_{J\subseteq I}\left(H_J-\sum_{i\notin J}c_i\right)-H_I ,
\]
and the remaining drops telescope to $H_I$.
Since subsequent rank gains are nonnegative, the contribution
of all later steps is at most $H_I$. Adding the earlier
$\sum_i\beta_i$ gives the bound \eqref{eq:multi}.
\end{proof}

With one center this recovers Proposition~\ref{prop:filter}
and its cokernel counterpart $\sum_j[c_j-h_j]_+$.
When the centers are general, within a step the argument of
Corollary~\ref{cor:corners} also reduces the minimum to initial
segments in decreasing $c_{i,\alpha_i}$ among indices with
the same $\alpha_i$. As with the pole filtration in
\cite[Proposition~7.1]{I},
the two bounds come from the same rank calculation.
Example~\ref{ex:cubic} shows that the improvement over every
fixed twist can be strict.

\subsection{Which sections lift to first order?}\label{sec:obstruction}
For general choices of inner coordinates we obtained a lower bound on $\rk T_0$ by counting rows.
To go further we return to the matrix itself. The next test
uses the actual kernel and cokernel of $T_0$, even when the
path bound is strict.

The preceding row normalization works simultaneously at
several centers. We can take a one-parameter family of local
scales $t_i=\xi_i t^{a_i}$ with $\xi_i\ne0$ and integers $a_i\ge1$.
Dividing a row of degree $j$ at $p_i$ by $t_i^j$ gives
a sum with factors $\xi_i^{s-j}t^{a_i(s-j)}$ for $s\ge j$.
Thus every center contributes the same degree-$j$ test at
$t=0$, independently of speed. A term linear in $t$ requires
$a_i(s-j)=1$, hence $a_i=1$ and $s=j+1$. It is multiplied
by $\xi_i$. Conditions at singletons may be left fixed.

Write $T(t)=T_0+tT_1+\cdots$, $\cK=\ker T_0$ and
$\cC=\operatorname{coker}T_0$. For $f\in\cK$ a lift
$f+tf'$ modulo $t^2$ exists precisely when $T_0 f'=-T_1 f$
is solvable. Thus the \emph{first obstruction} is the class
of $T_1f$ in $\cC$. We call the resulting map
$\partial_T:\cK\to\cC$ the \emph{first differential}.

\begin{lemma}\label{lem:lift}
Over $\CC((t))$ the kernel of $T(t)$ has dimension at most
$\dim\cK-\rk\partial_T$. For one group moving as $tQ_i$ and
$f\in\cK$, take any polynomial $f_{j+1}+P_j+\cdots+P_0\in\ker J$
with $P_s\in S_s$. The row of degree $j$ of $T_1f$ is
$-P_j\bmod B_j$.
\end{lemma}
\begin{proof}
Choose splittings of source and target with $\cK$ last in the
source and a complement representing $\cC$ last in the target.
In these splittings write
\[
 T(t)=\begin{pmatrix}A(t)&B(t)\\ C(t)&D(t)\end{pmatrix},
 \quad A(0)\ \text{invertible},\qquad B(0)=C(0)=D(0)=0.
\]
The induced map on kernel and cokernel is $D'(0)=\partial_T$.
Since $A(t)$ is invertible over $\CC[[t]]$, elimination leaves
\[
 D(t)-C(t)A(t)^{-1}B(t)=t\partial_T+O(t^2).
\]
Both off-diagonal blocks are divisible by $t$, so elimination
does not affect the linear coefficient. After division by $t$
over $\CC((t))$ any nonzero minor of $\partial_T$ remains
nonzero. Adding the rank of $A(t)$ proves the bound.

To compute the map, fix $f\in\cK$. The polynomial in the
statement exists because $f_{j+1}\in B_{j+1}$. Its evaluation
gives $J(f_{j+1})=-J(P_j)\bmod Z_{j-1}$, in particular
$J(f_{j+1})\in Z_j$. On $Z_j$ every splitting gives the
canonical quotient to $Z_j/Z_{j-1}$. By the normalized row
formula, the coefficient of $t$ is therefore $-P_j\bmod B_j$.
The difference of two such polynomials has degree at most $j$
and belongs to $\ker J$, so changes $P_j$ only by a member
of $B_j$. Finally we pass from these rows to their joint
class modulo $\im T_0$.

For a regular change of bases $U(t)T(t)V(t)$ the two extra
terms in the derivative are $U'_0T_0V_0$ and $U_0T_0V'_0$.
The first vanishes on the identified kernel and the second
vanishes in the identified cokernel.
\end{proof}

In particular, if $k=\dim\cK$ and $z=\dim\cC$, it suffices
to exhibit a minor of $\partial_T$ of size $\min(k,z)$.
Indeed the generic rank is at least
$\rk T_0+\rk\partial_T$, and the two matrices $T_0,T(t)$
have the same source and target dimensions.

\begin{example}\label{ex:first-conics}
Take conics with a double point at the origin, and three simple
points tending to $(1,0)$ with velocities $(0,0),(1,1),(0,2)$.
Using $x^2,xy,y^2$, subtract the first evaluation from the
others and divide those differences by $t$. The matrix is
\[
 \begin{pmatrix}
 1&0&0\\
 2+t&1+t&t\\
 0&2&4t
 \end{pmatrix}.
\]
Here $\cK=\langle y^2\rangle$. The functional $(4,-2,1)$
annihilates the first two columns at zero, so it identifies
the one-dimensional cokernel with $\CC$. The derivative of
the last column is $(0,1,4)^{\mathsf t}$. Its pairing with
this functional is $2$, so the first obstruction is an
isomorphism. Correspondingly the determinant is $2t+4t^2$.
\end{example}

\begin{remark}\label{rem:higher-jets}
For $\ell\ge1$ let $\mathcal K_\ell$ consist of constant terms of solutions of
$T(t)v(t)=0\bmod t^\ell$. Thus $\mathcal K_1=\cK$ and
$\mathcal K_2=\ker\partial_T$. If the nonzero Smith factors over
$\CC[[t]]$ have orders $\nu_j$, then
\[
 \dim\mathcal K_\ell=\dim\ker_{\CC((t))}T(t)
                              +\#\{j:\nu_j\ge\ell\}.
\]
The invertible operations in Smith normal form preserve
solutions modulo $t^\ell$ and act on constant terms by their
invertible reductions. A diagonal equation $t^{\nu_j}x_j=0$
modulo $t^\ell$ for $\nu_j<\ell$ requires divisibility by
$t^{\ell-\nu_j}$, so the constant term vanishes. An order
at least $\ell$ leaves the constant term free. The unconstrained
columns contribute precisely the generic kernel dimension.

For a plane system of degree $d$ use affine coordinates, the
standard frame of $\calO_{\PP^2}(d)$ and a fixed splitting.
If $t_i=\xi_i t^{a_i}$, the entries after normalization have
degree at most $Ad$ in $t$, where $A=\max_i a_i$. For a
$u\times v$ matrix of generic rank $q>0$, the sum of the
$\nu_j$ is the minimum order of its nonzero $q$-minors, by
Smith normal form. It is at most $Adq$. Thus
$\ell=1+Ad\min(u,v)$ suffices for $\dim\mathcal K_\ell$ to
equal the generic kernel dimension, also when $q=0$. For
$t_i=\xi_i t$ this gives $1+d\min(u,v)$.
\end{remark}

\guide{What a single twist loses}
Absorb any conditions at fixed points into $V$. Fix the coordinates
and the gluing maps $\varphi_i$ of Section~\ref{sec:defect}, with linear lifts $g_i$. Write $A_{i,j}=g_iB_{i,j}$
for the allowed forms in the collision with displacements $t_i g_iQ_{i\nu}$.
Write $f_{i,j}$ for the local Taylor terms. The kernel $\cK$ on
the special fiber of exact degeneration and the two spaces for
a fixed twist are
\[
\begin{aligned}
 \cK&=\{f\in V:f_{i,j}\in A_{i,j}\text{ for all }i,j\},\\
 U&=\{f\in V(\mathbf k):f_{i,k_i}\in A_{i,k_i}\text{ for all }i\},
 \qquad A_{<}=\bigoplus_i\bigoplus_{j<k_i} A_{i,j}.
\end{aligned}
\]
For every nonnegative twist vector $\mathbf k$, matching sections
with outer section in $V(\mathbf k)$ have dimension
$M_\varphi(V;\mathbf k)=\dim U+\dim A_{<}$. Indeed $A_{i,k_i}$
is the inner trace image. Filtering the kernel of that trace by
degree gives precisely the pieces $A_{i,j}$ with $j<k_i$.
Consider the two maps
\[
 L_{<}:\cK\longrightarrow A_{<},\qquad
 L_{>}:U\longrightarrow\bigoplus_i\bigoplus_{j>k_i} S_j/A_{i,j}
\]
that record the lower coefficients and test the higher ones,
respectively. Only finitely many quotients are nonzero.
For $f\in\cK$, killing its lower terms puts it in $V(\mathbf k)$,
and it already passes the rows at $\mathbf k$. Conversely
$f\in U$ already has zero lower terms and passes those same
rows, so the remaining tests for membership in $\cK$ are
exactly $L_{>}(f)=0$. Thus both kernels equal $U\cap\cK$ and
\[
 \dim\cK=\dim(U\cap\cK)+\rk L_{<},\qquad
 \dim U=\dim(U\cap\cK)+\rk L_{>}.
\]
Substitution gives the exact difference
\begin{equation}\label{eq:twist-loss}
 M_\varphi(V;\mathbf k)-\dim\cK
   =\dim\operatorname{coker}L_{<}+\rk L_{>}.
\end{equation}
For the cubic of Example~\ref{ex:cubic} a general choice gives
$\cK=0$. At $k=2$ there are no allowed lower coefficients.
The degree-two condition removes both dimensions of the image
of $V_2$ in $S_2$, leaving $U=V_3$ of dimension one. The
degree-three row kills this last dimension. At $k=3$ we
instead have $U=0$ and $\dim A_{<}=1$, generated by the
leading form of the double joining line. Thus the same loss
of one comes from different terms of \eqref{eq:twist-loss}.

By the Smith calculation, $\mathcal K_2=\ker\partial_T$ gives
$\rk\partial_T=\#\{j:\nu_j=1\}$. The kernel on this moving
fiber therefore has dimension
\[
 M_\varphi(V;\mathbf k)-\dim\operatorname{coker}L_{<}
   -\rk L_{>}-\rk\partial_T-\#\{j:\nu_j\ge2\}.
\]
In particular the first three deductions alone give an upper
bound at very general new points. The same $\cK$ and $\partial_T$
serve for all twists. For fixed $V$ and multiplicities, the open set
on which the jet map has maximum rank works for every such
comparison, since its kernel dimension is at most that along
any of the test families.

\section{A sextic with two independent lifting obstructions}\label{sec:sextic}
\worked{sextic}{Two quartets and four simple points}
Prescribe multiplicities $(3,2,2,2)$ and $(2,2,2,1)$ in two groups
and add four simple points. There are $28$ sextic coefficients
and $15+10+4=29$ conditions. To prove emptiness it suffices
to exhibit one family in which the moving evaluation is
injective. Write $T_0$ for the normalized limit matrix of
Section~\ref{sec:rows}, including the four fixed evaluations.
Recall from Section~\ref{sec:obstruction} that the first differential
maps $\cK=\ker T_0$ to $\cC=\operatorname{coker}T_0$.

\subsection{The repeated coefficients}
Work in coordinates $[x:y:z]$. Fix the four simple points
at $(\pm1:\pm1:1)$ with independent signs. At $(1:0:0)$ and
$(0:1:0)$ multiply the following positions by the same parameter $t$.
\[
\begin{array}{c|c|c}
 \text{chart and coordinates}&\text{positions before scaling}&
 \text{multiplicities}\\ \hline
 x=1,\ (y,z)&(0,0),\,(-1,1),\,(0,2),\,(1,1)&3,2,2,2\\
 y=1,\ (x,z)&(0,0),\,(-2,0),\,(-1,-1),\,(-1,1)&2,2,2,1
\end{array}
\]
The two inner evaluation maps on polynomials of degrees at most
four and three, respectively, are square of sizes $15$ and $10$.
In the first system a quartic meets each of the three lines
from the triple point with multiplicity at least $3+2>4$,
so all three lines divide it. The residual line would have to
contain the three noncollinear double points. In the second
system a cubic similarly contains the three sides of the triangle
of double points, since $2+2>3$. Their product misses the simple
point. Thus both maps are injective and hence isomorphisms.
At each lower degree the map is still injective, so every
coefficient through the indicated degree gives a separate scalar equation.
Thus the normalized rows at the first center read off the
Taylor coefficients of degrees at most four, and those at
the second center read off the coefficients of degrees at most
three. On $x^i y^j z^{6-i-j}$ these are the tests $i\ge2$
and $j\ge3$. Figure~\ref{fig:sextic} displays both at once.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8mm,y=6.5mm,font=\small,
  tally/.style={anchor=east,inner sep=0pt},
  desc/.style={anchor=west,inner sep=0pt},
  key/.style={font=\footnotesize\itshape,inner sep=0pt}]
  \foreach \j in {0,...,6}{
    \pgfmathtruncatemacro{\last}{6-\j}
    \foreach \i in {0,...,\last}{
      \ifnum\i<2
        \ifnum\j<3
          \def\bg{white}\def\fg{black!78}\def\marktext{\circ}
        \else
          \def\bg{EPIgreen!9}\def\fg{EPIgreen}\def\marktext{2}
        \fi
      \else
        \ifnum\j<3
          \def\bg{EPIblue!9}\def\fg{EPIblue}\def\marktext{1}
        \else
          \def\bg{EPIochre!12}\def\fg{EPIochre}
          \ifnum\i=3 \def\marktext{\ast_3}
          \else\ifnum\j=4 \def\marktext{\ast_2}
          \else \def\marktext{\ast_1}\fi\fi
        \fi
      \fi
      \filldraw[fill=\bg,draw=black!32,line width=.3pt]
        (\i-.5,\j-.5) rectangle (\i+.5,\j+.5);
      \node[text=\fg] at (\i,\j) {$\marktext$};
    }
    \node[font=\footnotesize] at (-.94,\j) {$\j$};
    \node[font=\footnotesize] at (\j,-.95) {$\j$};
  }
  \node at (-.94,6.82) {$j$};
  \node at (6.97,-.95) {$i$};
  \draw[EPIochre,line width=.85pt]
    (1.5,2.5)--(3.5,2.5)--(3.5,3.5)--(2.5,3.5)--(2.5,4.5)--(1.5,4.5)--cycle;
  \begin{scope}[shift={(7.7,6.05)}]
    \node[key,anchor=west] at (0,0) {Center};
    \node[key] at (4.9,0) {Exponents};
    \node[key,anchor=east] at (8.0,0) {Count};
    \draw[black!40] (0,-.43)--(8,-.43) (0,-4.56)--(8,-4.56);
    \foreach \row/\col/\symboltext/\what/\itest/\jtest/\num in {
       1/EPIblue/1/First only/{\ge2}/{<3}/12,
       2/EPIgreen/2/Second only/{<2}/{\ge3}/7,
       3/EPIochre/{\ast}/Both/{\ge2}/{\ge3}/3,
       4/black/{\circ}/Neither/{<2}/{<3}/6}{
      \node[\col] at (.22,-\row) {$\symboltext$};
      \node[desc,\col] at (.72,-\row) {\what};
      \node at (4.9,-\row) {$i\itest,\ j\jtest$};
      \node[tally] at (7.76,-\row) {$\num$};}
    \node[key,anchor=west] at (0,-5.16) {Repeated coefficients in row order};
    \foreach \n/\x/\term in {1/1.2/x^2y^3z,2/4.07/x^2y^4,3/6.85/x^3y^3}
      \node[text=EPIochre] at (\x,-6.14) {$\ast_{\n}\ \term$};
  \end{scope}
\end{tikzpicture}
\caption{The $28$ monomials $x^iy^jz^{6-i-j}$ before imposing
the four simple points. The two blocks read $15$ and $10$
coefficients, with three in common. The stars index the three
row differences at $t=0$ and the circles mark the six free coefficients.}
\label{fig:sextic}
\end{figure}

The two blocks together have rank $15+10-3=22$.
The six remaining monomials, dehomogenized at $z=1$, are
$1,x,y,xy,y^2,xy^2$. On the four simple points the last two
agree with $1,x$, respectively. The four sign characters
$1,x,y,xy$ are independent there, so these evaluations add
four to the rank. Rehomogenizing the two relations gives
\[
 \cK=\{(az+bx)(y^2-z^2)z^3:a,b\in\CC\}.
\]
The full matrix has $29$ scalar rows and rank $26$, so exactly three
independent row relations remain. In the order
$x^2y^3z,x^2y^4,x^3y^3$, subtract the second copy of each
repeated row from the first. These three functionals on the
target are independent since the pairs of rows are disjoint.
They kill $\im T_0$ and hence identify $\cC$ with $\CC^3$.
Thus $(\dim\cK,\dim\cC)=(2,3)$, with difference $-1$ as
required by the original index.

\subsection{The two columns of the differential}
\hypertarget{ex-lifts}{\strut}For the first block we need only the degree-five term
$b(y^2-z^2)z^3$ at $x=1$. For the second we need the
degree-four term $(az+bx)z^3$ at $y=1$. Indeed only the last
row of either block can see a nonzero next Taylor term on
$\cK$. We compute the two contributions before taking their
difference.

In the first chart put $A=y^2+z^2-2z$, $B=y(z-1)$.
Both vanish at the four positions. The polynomial
$z(-A^2+2B^2)+yAB$ vanishes at least twice at all four,
and the factors $z,y$ raise this to three at the origin.
Its degree-five part is $(y^2-z^2)z^3$ and its degree-four
part is $-y^4-3y^2z^2+4z^4$.
In the second chart put
\[
 U=x^2+z^2+2x,\qquad V=(x+1)z,\qquad W=z(x-z)(x+z+2).
\]
Here $U,V$ vanish at the four positions and $W$ is the product
of the three sides, hence vanishes twice at each of the first
three points. At the fourth point $W$ need not vanish, but
$z-1=x+1=0$.
Thus the polynomials
\[
           V^2-(z-1)W,\qquad \tfrac12\bigl(UV-(x+1)W\bigr)
\]
have the required multiplicities. Their leading parts are $z^4,xz^3$
and their cubic parts are $z^3+x^2z,z^3+xz^2$,
respectively. Lemma~\ref{lem:lift} takes the negatives of the
next homogeneous terms. In the first chart only monomials
with $x$-exponent $i=2$ belong to the last row degree. The coefficients
of $y^3z,y^4$ in $b(y^4+3y^2z^2-4z^4)$ are $0,b$.
In the second chart only the $y$-exponent $j=3$ contributes. The coefficients
of $x^2z,x^3$ in $-a(z^3+x^2z)-b(z^3+xz^2)$ are $-a,0$.
Inserting zeros in the other positions gives $(0,b,0)$ and
$(-a,0,0)$ in the order fixed above. Their difference is
\[
              \partial_T(a,b)=(a,b,0).
\]
Each center contributes rank one, and together they detect every
nonzero vector in the kernel. Lemma~\ref{lem:lift} therefore gives
injectivity on the moving fiber. A nonzero minor carries this
conclusion to very general points, so a single specialization
suffices even with these particular auxiliary directions.

The general problem is already visible here. A center must
detect a functional on the kernel, and its image must survive
in the cokernel together with the images from the other
centers. Sections~\ref{sec:symbol}--\ref{sec:matching} develop
a way of making these choices simultaneously. We
\exref{return}{return to the sextic} using only dimensions of
modified systems.

\section{Three directions at each four-point collision}\label{sec:symbol}
In the sextic the limit at each center is just an order of
vanishing. The inner jet map is already an isomorphism in a
suitable degree. For other quartets, equations can remain in
many higher degrees. We first identify all those equations with
vanishing conditions in three directions and a possible pencil condition.
We then describe the two modifications needed to measure how
much of the kernel and cokernel one center can reach.

\guide{The marked surface and the real transform}

Partition the $n=4p+r$ points into $p\ge1$ ordered quartets and
$r\ge0$ singletons. Recall that a first direction over a point
is a point on the exceptional curve of its blow-up. In the quartet construction
$Y$ denotes the following marked plane blow-up. First blow up
$p+r$ very general distinct points, the $p$ collision centers
and $r$ singletons. Over each center blow up three distinct
very general first directions. Write $H$ for the pullback of
a line and $L_i,U_j,F_{ia}$ for the total exceptional classes
of the centers, singletons and first directions, respectively.
The strict transform $\strictE_i$ of the exceptional curve
over center $i$ and the canonical class are given by \[
 \strictE_i=L_i-\sum_{a=1}^3 F_{ia},\qquad \strictE_i^2=-4,\qquad
 K=-3H+\sum_i L_i+\sum_j U_j+\sum_{i,a}F_{ia}.
\] The three indices $a$ at center $i$ label the three partitions of
its quartet into pairs. In Sections~\ref{sec:symbol}--\ref{sec:asym},
a quartet and its center are called \emph{even} or \emph{odd}
according to the sum of the four integral multiplicities.

For $u\in\overline\Omega_n$ with all four weights positive in each quartet, define
$\ell_i^*$ as half the sum in quartet $i$. For a partition $a$ define
$k_{ia}^*$ as the larger pair sum minus $\ell_i^*$. Denote the
singleton weights by $u_j^{\mathrm{sing}}$. Put \[
 \begin{aligned}
 \repl=\repl(u)&=H-\sum_i \ell_i^*L_i-\sum_j u_j^{\mathrm{sing}}U_j-\sum_{i,a}k_{ia}^*F_{ia},\\
 e_i&=\repl \strictE_i=\ell_i^*-\sum_a k_{ia}^*,\qquad
 e_{\Sigma}=\sum_i e_i,\qquad \kappa=K\repl.
 \end{aligned}
\] A \emph{chamber} fixes a choice of the larger pair in each
partition, allowing ties on its boundary. The four coefficients
of one block are half the total and the absolute values of the
three half-differences of pair sums. Their matrix on a chamber
has mutually orthogonal rows of length one, each entry being
$\pm1/2$ (a Hadamard matrix divided by two). Thus $\repl^2=0$. The transformation is continuous across ties and
is orthogonal on each closed chamber.

For a nonnegative integral list $\mm$ positive on each quartet take $R=\|\mm\|_2$ and
$u=\mm/R$, and put $\chi=N_d-\sum_\nu\jetlen(m_\nu)$.
The superscript $*$ on the center and directional weights
indicates the real transform of this \emph{unit} vector. Thus
$R(\ell_i^*,k_{i1}^*,k_{i2}^*,k_{i3}^*)$ is the unrounded block
at the original scale. We next specify its integral replacement.

\subsection{The limit ideal at one center}

Suppress the quartet index and write $m_1,\ldots,m_4$ for the
four multiplicities and $e$ for the corresponding $e_i$.
For each partition $a$ let $\{i_a,j_a\}$ be a pair of maximum
weight in that partition, choosing either pair in a tie. Put
\[
 \ell=\left\lceil \frac{\sum_{j=1}^4 m_j}{2}\right\rceil,\qquad
 k_a=m_{i_a}+m_{j_a}-\ell,\qquad
 h=\ell-\sum_a k_a .
\]
Thus $\ell=\lceil R\ell^*\rceil$ and $k_a=\lfloor Rk_a^*\rfloor$.
For an even sum there is no rounding, so $h=Re$. For an odd
sum we have $R\ell^*=\ell-\tfrac12$ and $Rk_a^*=k_a+\tfrac12$
at every direction. No pair sums tie in this case, and $h=Re+2$.

\emph{Throughout Sections~\ref{sec:symbol}--\ref{sec:asym} we require
$h\ge2$ at even quartets and $h\ge4$ at odd quartets
whenever we use the following description of the limit ideal.}
These bounds hold uniformly for large $R$ on compact sets where
all $e_i>0$. Write $b=\lfloor h/2\rfloor$. In the ruled-surface
application in Part~IV this row degree $h$ is called $H_0$,
since $h$ there is the index of the Hirzebruch surface.

Call the three chosen pairs the \emph{active edges}. Any two
share a vertex, since disjoint edges belong to the same partition.
Thus they form a star or a triangle. An edge remains labeled even
when $k_a=0$. Choose four affine points with no three collinear.
Write $\widehat{\Lambda}_a=0$ for the joining line of edge $a$
and $\Lambda_a$ for its degree-one part. The direction of the edge
is the zero of $\Lambda_a$ on the line at infinity. The three
directions are distinct because the edges meet pairwise. Set
\[
 G_j=\prod_a \Lambda_a^{[k_a-j]_+},\qquad G=G_0,\qquad \Phi=\prod_a \Lambda_a .
\]
As in Section~\ref{sec:filter}, $B_s\subseteq S_s$ consists of
the degree-$s$ parts of polynomials of degree at most $s$
satisfying the four multiplicity conditions. Let $W\subseteq S_2$
be the space of degree-two parts of the conics through the four
simple points. The four points impose independent conditions on conics,
since a union of two lines can contain any three and miss
the fourth. Taking top parts is injective because no line
contains all four. Thus $W$ is a pencil (a two-dimensional space of forms), called the
\emph{leading pencil}.

\begin{lemma}[The limit ideal of a quartet]\label{lem:quartet}
One has $B_s=0$ for $s<\ell$. In degree $\ell+j$ with $j\ge1$,
\begin{equation}\label{q:2}
B_{\ell+j}=G_j S_{\ell+j-\deg G_j}.
\end{equation} For an even quartet, $h=2b$ and
$B_\ell=G\,\Sym^b W$, where the symmetric power denotes the
multiplication image. For an odd sum, $B_\ell=G S_h$. More precisely the
residual multiplicities after removing the factors
$\widehat{\Lambda}_a^{k_a}$ in degree $\ell$ are as follows.
\[
\begin{array}{c|c|c}
  & h &\text{residual multiplicities}\\ \hline
 \text{even} &2b &(b,b,b,b)\\
 \text{odd star} &2b+1 &(b+1,b,b,b)\\
 \text{odd triangle} &2b &(b,b,b,b-1).
\end{array}
\] In the star case the common vertex is listed first. In the
triangle case the remaining vertex is last.

\end{lemma}
\begin{proof}
The conics through the four points have no fixed component,
as is seen from the products of joining lines for two different
pair partitions. Given a nonzero polynomial of degree at most
$s$, homogenize it to degree $s$ and intersect with a general
conic of the pencil. There is no common component for a general
choice. Thus $2s\ge\sum_jm_j$, or $s\ge\ell$.

\guide{Forced lines}
In degree $\ell+j$ consider the joining line for edge $a$.
If its power in the curve is $r$, the residual curve of degree
$\ell+j-r$ does not contain the line. Intersecting with it
gives
\[
 \ell+j-r\ge[m_{i_a}-r]_++[m_{j_a}-r]_+
             \ge m_{i_a}+m_{j_a}-2r.
\]
Thus $r\ge[k_a-j]_+$. The three lines are distinct, so their
required powers divide the polynomial simultaneously.
Taking top parts gives divisibility by $G_j$.

\guide{The first nonzero degree}
At $j=0$ remove these powers. Let $r_v$ denote $m_v$ minus
the sum of the removed powers incident to vertex $v$.
The residual degree is $h$. In the active pair of partition
$a$, the sum of the $r_v$ equals
\[
  \ell+k_a-2k_a-\sum_{a'\ne a}k_{a'}=h
\]
because each other active edge meets this pair once.
The sum of all four $r_v$ is $2h$ or $2h-1$ according to
parity. Thus each opposite pair sums to $h$ or $h-1$.
For even total all six pair sums are $h$, forcing all
$r_v=h/2$. For an odd star the three leaves have equal
residual multiplicity $(h-1)/2$ and the central vertex has
$(h+1)/2$. For an odd triangle its three vertices have
multiplicity $h/2$ and the fourth has $h/2-1$. This gives
the table and shows that all these numbers are nonnegative.

For an even quartet the residual system has degree $2b$
and multiplicity $b$ at each point. On a smooth conic of
the pencil the restriction has degree $4b$ and $4b$
prescribed zeros, so it contributes at most one dimension.
The kernel consists of the conic times the analogous system
for $b-1$. Starting with the constants gives at most $b+1$
dimensions. Products of the two pencil generators attain
this bound already in their top parts, since the ratio of
the two leading quadrics is nonconstant.

\guide{Exhausting the length}
Below $\ell$ the codimensions of $B_s$ in $S_s$ sum to
$\jetlen(\ell)$. In degree $\ell+j$ divisibility by $G_j$
costs $\deg G_j$ coefficients, as $\deg G_j\le\ell+j$.
Summed over $j\ge0$ this contributes
$\sum_a\sum_{j\ge0}[k_a-j]_+=\sum_a\jetlen(k_a)$.
For even total the leading pencil costs another
$(2b+1)-(b+1)=b$ conditions.
These lower bounds already account for the entire length, since
\begin{equation}\label{q:3}
\jetlen(\ell)+\sum_a\jetlen(k_a)+
 \begin{cases} b&\text{even},\\0&\text{odd}\end{cases}
             =\sum_{j=1}^4\jetlen(m_j).
\end{equation}
Indeed, twice a jet length is the sum of a square and a
linear term. In the even case orthogonality preserves the
sum of squares and the linear terms differ by
$2\ell-(\ell+\sum_a k_a)=h=2b$. In the odd case orthogonality
uses $(\ell-\tfrac12,(k_a+\tfrac12)_a)$, so
\[
 \sum_v m_v^2-\ell^2-\sum_a k_a^2=1-h,\qquad
 \sum_v m_v-\ell-\sum_a k_a=h-1.
\]
The differences cancel. By the flat limit calculation in
Section~\ref{sec:rows}, the sum of the actual codimensions is
exactly the right side of \eqref{q:3}. Any strict containment
in one of the proposed spaces of forms would increase this sum.
Thus equality holds in every degree, including the first
degree in the odd case.
\end{proof}

\worked{orders}{Reading the residual multiplicities}
In Figure~\ref{fig:edges} the larger pair sums are $9$ and
$8$, respectively. Each exceeds the corresponding $\ell$
by one. Dividing by the three lines reduces the degree by
three in either case. The residual lists are $(3,2,2,2)$
and $(2,2,2,1)$, precisely the two input lists in the
\exref{sextic}{sextic}. If we start with these residual
lists themselves, all three $k_a$ are zero. Thus the sextic
calculation needed only the rows below $\ell=5$ and $\ell=4$,
respectively.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 pt/.style={circle,inner sep=2.25pt,fill=EPIblue},
 edge/.style={line width=.95pt,EPIochre}]
\coordinate (a) at (0,0);
\coordinate (b) at (-1.85,-.62);
\coordinate (c) at (0,1.15);
\coordinate (d) at (1.85,-.62);
\foreach \v in {b,c,d}{\draw[edge] (a)--(\v);}
\foreach \v in {a,b,c,d} \node[pt] at (\v) {};
\node[below=3pt] at (a) {$6\to3$};
\node[left=2pt] at (b) {$3\to2$};
\node[above=2pt] at (c) {$3\to2$};
\node[right=2pt] at (d) {$3\to2$};
\node at (0,-1.35) {\textit{Star}\quad $\ell=8\to h=5$};
\draw[black!22] (3.49,-1.56)--(3.49,1.62);
\begin{scope}[shift={(7,0)}]
\coordinate (a) at (-1.77,-.62);
\coordinate (b) at (-.43,1.15);
\coordinate (c) at (1.05,-.62);
\coordinate (d) at (1.77,.98);
\draw[edge] (a)--(b)--(c)--cycle;
\foreach \v in {a,b,c} \node[pt] at (\v) {};
\node[left=2pt] at (a) {$4\to2$};
\node[above=2pt] at (b) {$4\to2$};
\node[right=2pt] at (c) {$4\to2$};
\node[draw=EPIblue,fill=white,circle,line width=.8pt,inner sep=2pt] at (d) {};
\node[right=2pt] at (d) {$1\to1$};
\node at (0,-1.35) {\textit{Triangle}\quad $\ell=7\to h=4$};
\end{scope}
\end{tikzpicture}
\caption{The three active edges of each quartet have $k_a=1$.
Dividing by their lines lowers the degree by three and each
multiplicity by the valency of its vertex. The hollow vertex lies
on none of these lines.}
\label{fig:edges}
\end{figure}

\guidehead{What can vary with the three directions fixed?}
For an odd total, Lemma~\ref{lem:quartet} leaves no choice of
allowed terms once the active directions are fixed. For an
even total we must still vary the pencil to impose the extra
$b$ conditions in degree $\ell$. The next lemma supplies that
freedom without moving the marked points on the exceptional curve.

\begin{lemma}[Prescribing the leading pencil]\label{lem:prescribe}
Fix an ordered triple of distinct edge directions and an even
quartet. The realizable leading pencils contain a nonempty open
subset of the Grassmannian $\operatorname{Gr}(2,S_2)$.
\end{lemma}
\begin{proof}
For general $W$ the line $\PP(W)$ meets the conic of squares in
$\PP(S_2)$ at two distinct points. Use their square roots as
coordinates, so $W=\langle x^2,y^2\rangle$. The three directions
$[x_a:y_a]$ must give distinct, finite, nonzero parameters
$\lambda_a=-x_a^2/y_a^2$ for the quadrics $x^2+\lambda y^2$.
These conditions are open. They are attainable for any fixed
triple, since one can choose coordinates giving the three slopes
$1,2,3$. Distinct directions alone could give a repeated parameter.

Consider the affine pencil generated by $x^2+Ay+c_x$ and
$y^2+x+c_y$. In the homogenized member with parameter $\lambda$
the symmetric matrix is
\[
 \begin{pmatrix}
 1&0&\lambda/2\\
 0&\lambda&A/2\\
 \lambda/2&A/2&c_x+\lambda c_y
 \end{pmatrix}.
\]
Four times its determinant is
$4\lambda c_x+4\lambda^2 c_y-\lambda^3-A^2$.
Equating this to $-\prod_a(\lambda-\lambda_a)$ determines
$c_x,c_y$ and gives $A^2=-\lambda_1\lambda_2\lambda_3\ne0$.
Choose either square root. There is no base
point at infinity and hence no common component. If two members
had a common tangent at a base point, a member of the pencil
would be singular there. Its determinant root would be multiple.
Indeed at a symmetric matrix $M$ of rank two, with kernel
spanned by a vector $v$, the adjugate is a nonzero multiple
of $vv^{\mathsf t}$. The derivative of $\det(M+\epsilon N)$
at zero is then proportional to $v^{\mathsf t}Nv$, which
vanishes at a base point. At rank one the adjugate is zero.
Both cases contradict the simple roots. Thus the two generating
conics meet transversely in four points by B\'ezout. No three
are collinear, since their line would be a common component.

The three singular members are exactly the products of the
lines from the three pair partitions. At $\lambda_a$ their
two directions are the two roots of $x^2+\lambda_a y^2$,
one of which is the prescribed direction. Relabeling the
four points induces all permutations of the partitions.
Once the partitions are in order, a double transposition
preserves the two edges of one partition separately and
exchanges the edges of each of the other two. Thus the
Klein four group makes every even number of exchanges.
Reflection $x\mapsto-x$ preserves $W$ and exchanges the two
directions in each of the three partitions. Combining these
operations selects the prescribed edge at every partition.
\end{proof}

\subsection{The common limit matrix and its modifications}

Restore the center index $i$ on $\ell_i,k_{ia},h_i,b_i$.
Let $\Iev,\Iodd$ be the index sets of the even and odd quartets.
For a set $J$ of centers put $\strictE_J=\sum_{i\in J}\strictE_i$.
For a singleton $j$ put $m_j^{\mathrm{sing}}=R u_j^{\mathrm{sing}}$.
On $Y$ the integral replacement of the original system is
\[
 A=dH-\sum_i\ell_i L_i-\sum_j m_j^{\mathrm{sing}}U_j-\sum_{i,a}k_{ia}F_{ia}.
\]
In the notation of Lemma~\ref{lem:quartet} write $G_{i,j}$ for
$G_j$ at center $i$, $G_i=G_{i,0}$, and $W_i,\Phi_i$ for its
leading pencil and product of the three linear forms.

Apply the normalization of Section~\ref{sec:filter} at all $p$
centers, keeping the singleton rows fixed. We now use $\epsilon$
for the collision parameter and reserve $t$ for a local coordinate.
The normalized matrix $T(\epsilon)$ has the same rank as the original
jet matrix over $\CC((\epsilon))$. By Lemma~\ref{lem:quartet},
$\ker T_0$ for $T_0=T(0)$ consists of the sections in $H^0(A)$
satisfying the extra even conditions
\begin{equation}\label{q:4}
f_{i,\ell_i}/G_i\in\Sym^{b_i}W_i
                        \quad(i\in \Iev),
\end{equation}
where $f_{i,s}$ is the degree-$s$ Taylor term. To see the
identification with $H^0(A)$, first impose vanishing below
$\ell_i$. In a blow-up chart $(x,y)=(\xi,\xi t)$ the transformed
section is
\[
  \xi^{-\ell_i} f_i(\xi,\xi t)=
       \sum_{j\ge0}\xi^j f_{i,\ell_i+j}(1,t).
\]
Here $f_i$ is the local expression of the outer section.
At a first direction $t=t_a$ membership in
$(\xi,t-t_a)^{k_{ia}}$ requires the $j$th coefficient to
vanish to order $[k_{ia}-j]_+$ at $t_a$. The other chart
gives the same rule at infinity. Together these are precisely
the factors $G_{i,j}$ in Lemma~\ref{lem:quartet}.
Restricting to the strict exceptional curve sets $\xi=0$
and removes the prescribed zeros at the three directions.
The result is $f_{i,\ell_i}/G_i$, of degree $h_i$. Only at
an even center is there a further condition on this restriction.

In Riemann--Roch we use the orthogonal total-transform basis,
so blowing up the center and the directions subtracts
$\jetlen(\ell_i)+\sum_a\jetlen(k_{ia})$ from the Euler
characteristic. The target of $T_0$ still has the full
original jet length. Hence by \eqref{q:3},
\[
 \chi(A)=\chi+\sum_{i\in \Iev} b_i,\qquad
 \dim\ker T_0-\dim\operatorname{coker}T_0=\chi .
\]
Recall $\cK=\ker T_0$ and $\cC=\operatorname{coker}T_0$.
Write $k=\dim\cK$ and $z=\dim\cC$, so $k-z=\chi$. In the
quartet rank test the unsubscripted $k$ denotes this dimension.
The $k_{ia}$ are the multiplicities at the first directions, and
$h_i=A\strictE_i$ is the degree of the restriction to $\strictE_i$.

\subsection{Restriction on the kernel and insertion in the cokernel}\label{sec:modify}
In the sextic the relevant terms pass from degrees five and
four to degrees four and three, respectively. In general the
transfer we will use goes from $\ell_i$ to $\ell_i-1$. To
measure its possible rank we change one side at a time.
Requiring zero restriction cuts down $\cK$. Allowing extra
terms in the previous row cuts down $\cC$.
For $X\subseteq\Iodd$ require zero restriction to $\strictE_i$
for $i\in X$. This raises $\ell_i$ by one and lowers each
$k_{ia}$ by one. Let $k_X$ be the resulting kernel dimension.
The divisor becomes $A-\strictE_X$ with $\strictE_X=\sum_{i\in X}\strictE_i$, and \eqref{q:4}
stays unchanged, since the exceptional curves of distinct
centers are disjoint. If $k_{ia}=0$ this operation makes
the coefficient in the multiplicity list $-1$, so $F_{ia}$
occurs with a plus sign in the divisor. The intersection
with $F_{ia}$ is then $-1$. The restriction line has no
sections, and removing this fixed component leaves the
section space unchanged.

Conversely, for $X'\subseteq \Iodd$, relax the row $\ell_i-1$ at each $i\in X'$ by
quotienting out the inserted space \begin{equation}\label{q:5}
G_i\Phi_i S_{h_i-4}\subseteq S_{\ell_i-1}.
\end{equation}
This changes $\ell_i$ to $\ell_i-1$ and $k_{ia}$ to
$k_{ia}+1$. Indeed in the newly allowed degree $\ell_i-1$
the required product is $\prod_a\Lambda_{ia}^{k_{ia}+1}
=G_i\Phi_i$, leaving degree $h_i-4$. In each old degree
$\ell_i+j$ the required exponent is
$[k_{ia}+1-(j+1)]_+=[k_{ia}-j]_+$. Since the center is
odd there is no pencil condition to change. The resulting
divisor is $A+\strictE_{X'}$ with \eqref{q:4}.
The removed target subspace has dimension $h_i-3$ at each
center, so the index increases by $\sum_{i\in X'}(h_i-3)$.
For one such center the increase
in Euler characteristic is $A\strictE_i+(\strictE_i^2-K\strictE_i)/2=h_i-3$,
since $\strictE_i^2=-4$ and $K\strictE_i=2$. Let $z_{X'}$ be the cokernel
dimension of this relaxed matrix. In particular $k_\varnothing=k$ and $z_\varnothing=z$.
For the analogous calculation on a ruled surface, Part~IV
uses $k_P$ and $c_Q$ for the dimensions denoted here by
$k_X$ and $z_{X'}$.

At each odd center define the restriction and insertion maps
\[
 P_i:\mathcal K\longrightarrow S_{h_i},\quad f\longmapsto f_{i,\ell_i}/G_i,\qquad
 Q_i:S_{h_i-4}\longrightarrow\mathcal C .
\]
Here $Q_i$ multiplies by $G_i\Phi_i$, inserts the product in
degree $\ell_i-1$ and passes to the cokernel. Let $Z^{\rm tot}$
denote the full target of $T_0$ and $Z_{X'}^{\rm ins}$ the direct sum
of the subspaces \eqref{q:5} in that target. The relaxed
cokernel is
\[
 Z^{\rm tot}/(\im T_0+Z_{X'}^{\rm ins})
              =\cC\Big/\sum_{i\in X'}\im Q_i .
\]
The inserted subspaces lie in distinct rows before passage to
$\cC$, but their images there can overlap or vanish.
On the kernel side the map with components $P_i$ for $i\in X$
has kernel of dimension $k_X$. Its dual has image
$\sum_{i\in X}\im P_i^*$. This gives
\begin{equation}\label{q:6}
\dim\sum_{i\in X}\im P_i^*=k-k_X,\qquad
 \dim\sum_{i\in X'}\im Q_i=z-z_{X'} .
\end{equation}

\subsection{The even conditions on all modified systems}
We need one choice of the even pencils that attains the
required dimensions for every $X,X'$. This is another
application of simultaneous restrictions.

\begin{proposition}[The even restrictions]\label{prop:evenrestr}
For $A'=A,A-\strictE_X,A+\strictE_{X'}$ the kernel dimension after imposing
\eqref{q:4} for general realizable pencils is
\begin{equation}\label{q:7}
\max_{J\subseteq \Iev}
       \left(h^0(A'-\strictE_J)-\sum_{i\in \Iev\setminus J} b_i\right).
\end{equation}
The same choices of the leading pencils work for all these tests.
\end{proposition}
\begin{proof}
Fix the three assigned directions. For any pencil $W\subset S_2$
the multiplication image $\Sym^b W$ has dimension $b+1$.
Indeed a relation among products of two generators would give
a polynomial relation over $\CC$ on their nonconstant ratio.
Its codimension in $S_{2b}$ is therefore $b$. Start with
$W_0=\langle x^2,y^2\rangle$. By Lemma~\ref{lem:binary}, a general
$g$ makes $\Sym^b(gW_0)=g(\Sym^b W_0)$ transverse to every member
of any fixed finite list of trace spaces. This proves nonemptiness
of the open set of pencils giving the required ranks. Since the
Grassmannian is irreducible, this set meets the open set of
realizable pencils from
Lemma~\ref{lem:prescribe}. The change of coordinates here tests a
pencil in the Grassmannian. The marked directions stay fixed.

Apply Lemma~\ref{lem:rank} to $H^0(A')$ with the full
restriction to each even $\strictE_i$ and allowed space
$\Sym^{b_i}W_i$. Its codimension is $b_i$ for each of the
three types of $A'$, since modifications at odd centers do
not change the even restriction lines. The common kernel of
restriction for $i\in J$ is $H^0(A'-\strictE_J)$ by the
divisor sequence, giving \eqref{q:7}. For each $A'$ the
minimum is attained on a nonempty open of the product of
the pencil Grassmannians. There are only finitely many
$X,X'$. Intersect these opens with the product of the
realizable opens from Lemma~\ref{lem:prescribe}. The product
is irreducible, so one tuple realizes all the minima.
\end{proof}

\begin{remark}\label{rem:mixed}
A group satisfying the inner hypotheses of
Theorem~\ref{thm:finite} at twist $k_0$ has no allowed forms
below $k_0$, a trace of codimension $a$ at $k_0$, and no
conditions above it. Indeed evaluation is surjective in degree
$k_0$ and hence in all higher degrees. Include this group in \eqref{q:7} by assigning multiplicity $k_0$
to its center, using the exceptional curve over that center
and subtracting $a$ when the index is outside $J$.
The same rank argument applies. In the first-order calculation
below use the local scale $\epsilon^2$ for this group.

Fix a unit direction in which the four weights of a quartet
are not all equal. Then at least one $k_a^*$ is positive.
The rows strictly above $\ell$ impose $\sum_a\binom{k_a}{2}$
conditions. Along integral lists tending to that direction,
this count grows quadratically in $R$.
\end{remark}

\section{The first differential for odd quartets}\label{sec:odd}
At an odd center the three marked directions already determine
the limit ideal. Moving the affine points with those directions
fixed therefore preserves $T_0$, once we identify its rows with
$S_s/B_s$. We use this freedom to vary the first differential
$\partial_T:\cK\to\cC$. The choices at the even centers stay fixed.

We use two parameters in a prescribed order. First differentiate
in the collision parameter $\epsilon$ at fixed generic auxiliary
parameter $\delta$. Then expand the resulting map at $\delta=0$.
The \emph{polar part} is the sum of the strictly negative Laurent
powers of $\delta$. We write $O(1)$ for terms regular at zero,
including for maps in fixed bases. Our aim is to obtain rank-one
terms whose input and output can be tested at the same auxiliary
point of the exceptional curve.

The two charts below give the same type of expansion. We
state it first so that the rank argument in
Section~\ref{sec:matching} can be read independently of the
coordinate calculations. Recall from Section~\ref{sec:modify} that $P_i$
restricts a kernel section to $\strictE_i$ and $Q_i$ inserts a
form into the preceding row and projects to the cokernel.
For each auxiliary direction distinct from the three marked
directions, we construct a one-parameter family of affine
configurations with the following expansion.

\newpage
\begin{proposition}[Polar expansion]\label{prop:polar}
At each odd center with $h_i\ge4$ the contribution
$\mathcal D_i:\cK\to\cC$ to the first differential has the form
\begin{equation}\label{q:10}
\mathcal D_i(\delta_i)=\sum_{j=0}^{b_i-2}
        \delta_i^{1-b_i+j}\,v_{ij}(\delta_i)\otimes a_{ij}(\delta_i)+O(1),
\end{equation} where $a_{ij}(\delta_i)\in\cK^*$ and $v_{ij}(\delta_i)\in\cC$
are regular at zero. We identify $v\otimes a$ with $f\mapsto a(f)v$.
Up to nonzero scalars, $a_{ij}(0)$ takes the coefficient of order
$j$ in the expansion of $P_i f$ at the auxiliary direction, and
$v_{ij}(0)$ is $Q_i$ applied to the $j$th derivative of $L^{h_i-4}$
as the zero of the linear form $L$ moves through that direction. In the star chart the output monomials are
$x^{h_i-4-j}y^j$, in the triangle chart $x^jy^{h_i-4-j}$. Both
descriptions start at $j=0$. Thus the two lists use a single
auxiliary direction, which can vary with the three marked
directions fixed.
\end{proposition}

\guide{How to compute the polar terms}
Suppress the center index. For $f\in\cK$ the coefficient of
$\epsilon$ in the row of degree $s$ is given by
Lemma~\ref{lem:lift}. Take a polynomial in the intersection of
the four fat-point ideals, of degree at most $s+1$, with top
part $f_{s+1}$. The negative of its degree-$s$ term modulo $B_s$
is the desired row. The formula is independent of the lift and
of the splitting, even when the latter varies with $\delta$.
Indeed we do this calculation first over the coefficient field
$\CC((\delta))$, with $\epsilon$ as the collision parameter.
The spaces $B_s$ at an odd center are fixed by
Lemma~\ref{lem:quartet}, so the rows $S_s/B_s$ and the quotient
by $\im T_0$ are defined over $\CC$ throughout. In particular,
testing for a pole after projection does not require a choice
of a varying basis of the cokernel.

Only row $\ell-1$ will have a pole. In the next two calculations
we give the polar part of the \emph{lift} in this degree, before
the minus sign. Set $t=y/x$ and suppress homogenizing powers of
$x$. In particular $F=f_\ell/G$ has degree at most $h$ in $t$.
A prime denotes differentiation in $t$.

\subsection{The star chart with fixed radial directions}\label{star}
We want the leading conics to acquire one common zero,
so that the expression of a prescribed form in the pencil
can develop poles there. At the limiting configuration the
three outer points will be collinear on $x=1$. The leading
quadratics $xy$ and $x^2+\delta y^2$ then acquire the
common factor $x$. The radial positions below realize this
choice while keeping the three slopes fixed.

Place the common vertex at the origin. Choose coordinates in
which the auxiliary direction is $x=0$ and the three marked
directions have distinct nonzero finite slopes $q_a$. Write
the other three vertices as $\varrho_a(1,q_a)$.
Let $s_j$ be the elementary symmetric functions of the $q_a$ and
$\Phi(1,t)=\prod_a(t-q_a)$. Put \[
 \varrho_a=1-\delta s_3/q_a,\quad C=1+\delta t^2,\quad
 \mathcal L_t=-t+\delta s_3,\quad
 \mathcal L_C=-1+\delta s_2+(\delta^2s_3-\delta s_1)t .
\] The subscripts of $\mathcal L$ record the leading quadratic.
For instance, $t$ and $C$ stand for $xy$ and $x^2+\delta y^2$.
For slopes $1,2,3$ the radial factors are
$1-6\delta,1-3\delta,1-2\delta$. Thus the three points
approach the line $x=1$ along their prescribed rays.
The conic with parts $(t,\mathcal L_t)$ passes through the four
points since at the $a$th outer point its value divided
by $\varrho_a$ is $\varrho_a q_a+\mathcal L_t(q_a)=0$.
For the other conic, the identity
$C\mathcal L_t-t\mathcal L_C=-\delta\Phi$ at $t=q_a\ne0$
then gives $\varrho_a C(q_a)+\mathcal L_C(q_a)=0$.
Both conics vanish at the origin. The determinant of the
three noncentral points is
\[
 \det(\varrho_a,\varrho_a q_a,1)_{a=1}^3
    =-\delta s_3\det(1/q_a,q_a,1)_{a=1}^3\ne0
\]
for general $\delta\ne0$. Indeed the second column differs from $(q_a)_a$
by a constant, and the remaining determinant is a Vandermonde
determinant up to nonzero factors.

\guide{Separating the two groups of products}
Here $h=2b+1$. Seek $F=P(t,C)+tQ(t,C)$ with $P,Q$ homogeneous
of degree $b$ in two variables. Put $t'=1/(\delta t)$.
The pair $(t',C(t'))$ equals $(t,C(t))/(\delta t^2)$.
By homogeneity
\[
   (\delta t^2)^b F(t')=P(t,C)+t'Q(t,C).
\]
Subtracting $F(t)$ eliminates $P$ and gives \[
 Q(t,C)=\frac{\delta t}{1-\delta t^2}
        \left((\delta t^2)^bF(1/(\delta t))-F(t)\right).
\] If $F=0$, this gives $Q(t,C)=0$ identically. The ratio
$t/C$ is nonconstant, so $Q=0$ as a polynomial, and then
$P=0$ as well. The source has dimension $2(b+1)$, equal
to $\dim S_{2b+1}$, proving existence and uniqueness.

Evaluate $P,Q$ on the two affine conics and take $G(xP+yQ)$
in the original coordinates $x,y$. The active edges pass through
the origin, so their affine equations are already homogeneous.
The products of $b$ conics supply multiplicity $b$ at each
point, and $x,y$ supply one more at the common vertex.
This is a lift by the star row of Lemma~\ref{lem:quartet}.

\guide{The term one degree lower}
The next homogeneous part of a product is the sum obtained
by replacing one leading quadratic by its linear part.
Thus we differentiate $P,Q$ in their two arguments in the
direction $(\mathcal L_t,\mathcal L_C)$. Write \[
 (\mathcal L_t,\mathcal L_C)=\alpha\,(t,C)+\beta(1,2\delta t),\qquad
 \alpha=\frac{\mathcal L_C-2\delta t\mathcal L_t}{1-\delta t^2},\qquad
 \beta=-\frac{\delta\Phi}{1-\delta t^2}.
\] The first vector is radial, so Euler's formula gives
$b\alpha F$. The second vector is the derivative of $(t,C(t))$.
In the total derivative of $P(t,C)+tQ(t,C)$ the factor $t$
outside $Q$ also contributes $Q$, whereas this factor is held
fixed in replacing conic terms. Thus the next part divided by
$G$ is $b\alpha F+\beta(F'-Q)$.

Both $\alpha$ and $\beta$ are regular at $\delta=0$ in
$\CC(t)[[\delta]]$. In $-\beta Q$ the term involving $-F(t)$
is also regular. For $F_k=[t^k]F$, the reciprocal term
contributes, after restoring $G$,
\[
 G\Phi\,\frac{\delta^{b+2-k}t^{2b+1-k}}{(1-\delta t^2)^2}F_k .
\]
Putting $k=2b+1-j$ shows that the polar part of the lift is that of \begin{equation}\label{q:8}
G\Phi\sum_{j=0}^{b-2}
             \delta^{1-b+j}F_{h-j}\frac{t^j}{(1-\delta t^2)^2}.
\end{equation}
Indeed a negative power requires $b+2-k<0$, or $j\le b-2$.
For this $j$ replace the denominator factor by
$\sum_{r=0}^{b-2-j}(r+1)\delta^r t^{2r}$. All omitted terms
are regular after multiplication by $\delta^{1-b+j}$.
The retained powers of $t$ have degree at most
$j+2(b-2-j)=2b-4-j\le h-4$. After homogenizing to degree
$h-4$ and multiplying by $G\Phi$ they therefore lie in
\eqref{q:5}.

\subsection{The triangle chart with a moving fourth point}\label{triangle}
Here the three edges already form a triangle. We keep its
vertices fixed and move the remaining point to infinity.
The condition of passing through this point then forces the
two leading quadratics to vanish in its limiting direction.
This gives the common factor $y$ in the coordinates below.

Fix the triangle of active edges with one vertex at the origin
and put the fourth point at $(\varrho,0)$, with $\varrho$ tending
to infinity. Take $y=0$ as the auxiliary direction and choose
the axes so that no edge of the triangle is parallel to either.
To obtain a triangle with the three given directions, take two
of the lines through the origin and a third line of the remaining
direction missing the origin. The two further intersections
give the other vertices. Normalize the equations of the edge
directions to $t-q_a$.

For a binary quadratic $H_2$, let $C_{H_2}=H_2+\mathcal L_{H_2}$ be the
unique affine conic with that top part through the triangle.
Indeed, vanishing at the origin eliminates the constant term.
The two other vertices are linearly independent, so their
conditions determine the two linear coefficients uniquely
and linearly in $H_2$. In the chart $x=1$ put \[
 \begin{gathered}
 \lambda_1=-\mathcal L_t(0),\qquad \lambda_2=-\mathcal L_{t^2}(0),\qquad
 \eta=(\varrho+\mathcal L_1(0))^{-1},\\
 \xi=t+\lambda_1\eta,\qquad \delta=\lambda_2\eta+\lambda_1^2\eta^2 .
 \end{gathered}
\] Here the subscripts $1,t,t^2$ stand for $x^2,xy,y^2$. We
continue to write $q_a$ for the three slopes. One has
$\lambda_2\ne0$, since otherwise $\mathcal L_{t^2}(0)=0$
and the affine conic for $y^2$ has equation $y^2+cy=0$ for
some scalar $c$. Two of the vertices would have the same
$y$-coordinate. Thus $d\delta/d\eta$ at zero is $\lambda_2\ne0$,
and $\eta$ is a regular power series in $\delta$ with zero
constant term. The leading pencil through all four points has basis \[
 U=\xi,\qquad V=\xi^2+\delta=t^2+\lambda_2\eta+2\lambda_1\eta U .
\] Indeed, evaluating $C_{H_2}$ at $(\varrho,0)$ and dividing by
$\varrho$ gives the linear condition
$\varrho H_2(0)+\mathcal L_{H_2}(0)=0$. Its values on
$1,t,t^2$ are $\eta^{-1},-\lambda_1,-\lambda_2$. The kernel
is therefore spanned by $t+\lambda_1\eta$ and
$t^2+\lambda_2\eta$. Adding $2\lambda_1\eta U$ to the second
generator gives $V$.

\guide{Products through the triangle}
Here $h=2b$. Write $F=P(U,V)+Q(U,V)$, with $P$ homogeneous
of degree $b$, $Q$ of degree $b-1$. The term $Q$ has a
suppressed factor $x^2$ on homogenization. Set
$\widetilde F(\xi)=F(\xi-\lambda_1\eta)$. Under
$\xi\mapsto\delta/\xi$ the pair $(U,V)$ is multiplied by
$\delta/\xi^2$. Consequently
\[
 (\xi^2/\delta)^b\widetilde F(\delta/\xi)=
        P(U,V)+(\xi^2/\delta)Q(U,V),
\]
and subtraction gives
\[
 Q(U,V)=\frac{\delta}{\xi^2-\delta}
           \left((\xi^2/\delta)^b\widetilde F(\delta/\xi)-\widetilde F(\xi)\right).
\] As in the star chart, $U/V$ is nonconstant, so $F=0$
forces $P=Q=0$. Now the two dimensions add to
$(b+1)+b=2b+1=\dim S_{2b}$. A lift is \[
 \left(\prod_a\widehat{\Lambda}_a^{k_a}\right)
     \big(P(C_U,C_V)+C_1Q(C_U,C_V)\big).
\] In the second term $C_1$ passes through the triangle and the other
$b-1$ conics pass through all four points. Thus the lift has precisely
the required lower bounds on its multiplicities. The affine edge factors
contribute an additional bounded term in degree $\ell-1$, since they are
fixed and the top part of the second factor is $F$.

Write $(\mathcal L_U,\mathcal L_V)=\alpha\,(U,V)+\beta(1,2\xi)$ with
$\alpha=(2\xi\mathcal L_U-\mathcal L_V)/(\xi^2-\delta)$.
Replacing one leading quadratic at a time as in the star chart
gives the next term of the second factor,
\[
 \alpha\bigl(bP+(b-1)Q\bigr)+\beta F'+\mathcal L_1Q
                  = b\alpha F+\beta F'+(\mathcal L_1-\alpha)Q .
\]
Here $d\xi/dt=1$, and the last contribution on the left comes
from replacing the leading $x^2$ of $C_1$ by its linear part.
We calculate the numerator of $\mathcal L_1-\alpha$ without
specializing the shift. Since
\[
 \mathcal L_U=\mathcal L_t+\lambda_1\eta\mathcal L_1,\qquad
 \mathcal L_V=\mathcal L_{t^2}+\lambda_2\eta\mathcal L_1+2\lambda_1\eta\mathcal L_U ,
\]
the numerator is
\[
 (\xi^2-\delta)\mathcal L_1-2\xi\mathcal L_U+\mathcal L_V
 =t^2\mathcal L_1-2t\mathcal L_t+\mathcal L_{t^2}=c_0\Phi(1,t),\qquad
 c_0=\frac{\lambda_2}{q_1q_2q_3}\ne0 .
\]
To see the last equality, evaluate the middle polynomial at a
slope $t_0$. This gives the linear part at $(1,t_0)$ of the
triangle conic with leading term $(y-t_0x)^2$. At each edge
slope the conic consists of two parallel lines, so the value is
zero. The polynomial has degree at most three and constant term
$-\lambda_2$.

\guide{Extracting the poles}
Both $\alpha$ and $\beta$ are regular in $\delta$ over
$\CC(t)$, since the determinant $\xi^2-\delta$ specializes to
$t^2\ne0$ in this field. Only the reciprocal term in
$(\mathcal L_1-\alpha)Q$ can have poles. Its contribution for
$\widetilde F_j=[\xi^j]\widetilde F$, with the fixed factors
restored, is
\[
 c_0G\Phi\,\frac{\delta}{(\xi^2-\delta)^2}
       (\xi^2/\delta)^b(\delta/\xi)^j\widetilde F_j.
\]
Factoring $\xi^4$ from the denominator leaves the power
$\delta^{1-b+j}$ in front, so the polar part in degree
$\ell-1$ is that of \begin{equation}\label{q:9}
c_0 G\Phi\sum_{j=0}^{b-2}
             \delta^{1-b+j}\widetilde F_j
                       \frac{\xi^{2b-4-j}}{(1-\delta/\xi^2)^2},
             \qquad \widetilde F_j=[\xi^j]\widetilde F .
\end{equation}
In the $j$th summand retain the terms
$(r+1)\delta^r\xi^{2b-4-j-2r}$ for $0\le r\le b-2-j$.
The remaining terms, even with the prefactor, have no
negative powers of $\delta$. The retained exponents of
$\xi$ range from $j$ to $2b-4-j$. Since $\xi=t+\lambda_1\eta$,
these give polynomials in $t$ of degree at most $h-4$
with regular coefficients, as required for \eqref{q:5}. The linear forms
$\widetilde F_j$ are regular in $\delta$ and specialize to
$[t^j]F$. The calculation in the rational function field thus gives
the polar part in the actual finite-dimensional row space.
Both the shift in $\xi$ and that in $\widetilde F_j$ must be kept
throughout the polar expansion. Their specializations suffice
only for the lowest exterior coefficient in
Section~\ref{sec:matching}.

In \texttt{anc/}, run \texttt{python3 -I verify.py -{}-extended}
with SymPy to check the polar terms against direct interpolation
for $b=2,3,4$. The examples use star slopes $(1,2,3)$ and
triangle slopes $(1,3/2,2)$.

\subsection{Why the other rows contribute no poles}\label{all-other-rows}

For $s<\ell-1$ the input $f_{s+1}$ vanishes, so we may
take the zero polynomial lift in Lemma~\ref{lem:lift}.
Now let $s=\ell+j-1$ with $j\ge1$ and put
$\widehat G_j=\prod_a\widehat{\Lambda}_a^{[k_a-j]_+}$.
By the forced-line argument every lift of $f_{\ell+j}$ is
divisible by $\widehat G_j$. Write $P_q+P_{q-1}+\cdots$
for the quotient in descending homogeneous degrees,
with $q=\ell+j-\deg G_j$. Its top part $P_q=f_{\ell+j}/G_j$
is fixed. On any edge with $k_a\ge j$ the residual multiplicities
$r_u,r_v$ at its endpoints are nonnegative. They are
at least the corresponding residual multiplicities at $j=0$. Each
other active edge meets this one at one endpoint. Thus
\[
 r_u+r_v=\ell+k_a-\deg G_j-(k_a-j)=q .
\]
Parametrize the edge by $p+\lambda\mathbf v$ with fixed direction vector $\mathbf v$
and bounded base point $p$. With endpoint parameters
$\lambda_u,\lambda_v$, the restriction of the quotient is exactly
$P_q(\mathbf v)(\lambda-\lambda_u)^{r_u}(\lambda-\lambda_v)^{r_v}$. Comparing the coefficients
of $\lambda^{q-1}$ gives
\[
 P_{q-1}(\mathbf v)=-P_q(\mathbf v)(r_u \lambda_u+r_v \lambda_v)-dP_q(\mathbf v)[p].
\]
Indeed the next coefficient on the left is
$P_{q-1}(\mathbf v)+dP_q(\mathbf v)[p]$. If $P_q(\mathbf v)=0$
the restricted polynomial has degree at most $q-1$ and at
least $q$ zeros counted with multiplicity, so is identically
zero and the same formula holds. All the affine coordinates
on these edges stay bounded. In the triangle chart the
escaping point belongs to no active edge.

To see exactly what these evaluations control, write
$\Psi_j=G_{j-1}/G_j=\prod_{k_a\ge j}\Lambda_a$.
The evaluation map on $S_{q-1}$ at the indicated directions
has kernel $\Psi_j S_{q-1-\deg\Psi_j}$, by distinctness of
the linear factors. Thus the class of $P_{q-1}$ modulo that
kernel is regular, since the induced injection is between
fixed vector spaces. This includes the empty product, when
the quotient is zero. On restoring $\widehat G_j$, the
degree-$s$ term is
\[
  G_jP_{q-1}+(\widehat G_j)_{\deg G_j-1}P_q ,
\]
where a negative subscript denotes zero. The second term is
regular. In the first, multiples of $\Psi_j$ disappear
modulo $B_s=G_{j-1}S_{s-\deg G_{j-1}}$, also for $j=1$
because the center is odd. This proves regularity of the
row without requiring a regular polynomial lift.

\begin{proof}[Proof of Proposition~\ref{prop:polar}]
Use \eqref{q:8} and \eqref{q:9}, truncating the regular series multiplying each
functional after its last possible polar contribution. In the
star case $x=0$ is the moving direction, and the coefficients
of $t^{h-j}$ evaluate successive jets there. In the triangle
case $y=0$ is the moving direction and the coefficients of
$t^j$ do so. The corresponding degree-$(h-4)$ monomials
are the derivatives at zero of $(x+\lambda y)^{h-4}$ or
$(y+\lambda x)^{h-4}$, up to nonzero factors. The other rows are
bounded by the preceding calculation. The sign from
Lemma~\ref{lem:lift} is absorbed into the output factors.

To compare different auxiliary directions, express all forms
back in the fixed tangent coordinates at the center. The
three marked lines are fixed, so changing their equations
only rescales $G$ and $\Phi$. Thus $P_i$ and $Q_i$ are fixed
up to nonzero scalars. A change of local parameter or frame
acts on each initial list of jets by an invertible triangular
matrix. In particular the spans of these lists do not depend
on the chart used to compute them.
\end{proof}

\section{Simultaneous first-order matching}\label{sec:matching}
At each odd center $i$, Proposition~\ref{prop:polar} supplies
$b_i-1$ possible terms. Recall from Section~\ref{sec:modify}
that $k_X$ is the kernel dimension after restriction at $X$ and
$z_{X'}$ the cokernel dimension after insertion at $X'$, with
$k_\varnothing=k$ and $z_\varnothing=z$. Rank $\min(k,z)$
requires that many independent functionals on $\cK$ and independent
vectors in $\cC$, with matching labels. A separate count on either side
could select different centers. We first state the selection
principle and the resulting geometric test. A proof of the
selection principle is included at the end of the section.

\subsection{Choosing the same labels on both sides}
\begin{lemma}[Linear matroid intersection {\cite{Ed}}]\label{lem:ed}
Index two families of vectors by the same finite set $P$.
For $T\subseteq P$ let $r_i(T)$ be the dimension of the span of
the vectors in family $i$ with labels in $T$. The largest cardinality of a subset
independent in both families is
\[
 \min_{T\subseteq P}\big(r_1(T)+r_2(P\setminus T)\big).
\]
\end{lemma}

Index the $b_i-1$ available terms at an odd center $i$ by
$(i,j)$ with $0\le j\le b_i-2$. How many of these labels can be
selected independently
on both sides? By \eqref{q:6}, the functionals from centers
in $X$ span at most $k-k_X$ dimensions. The vectors from
centers in a disjoint set $X'$ span at most $z-z_{X'}$.
For the remaining centers we can count all their terms.
This gives an upper bound for every selection.

We show that the smallest of these upper bounds is attained.
First use general vectors in $\im P_i^*$ and $\im Q_i$.
Then realize the selected copies by consecutive jets at
one direction per center. This gives a lower bound for the
rank of the differential. It need not account for the
regular terms in \eqref{q:10}.

\begin{theorem}[Rank test for odd quartets]\label{thm:oddtest}
Assume $h_i\ge2$ at even centers and $h_i\ge4$ at odd centers.
Fix the degree and take general realizable pencils at the
even centers as in Proposition~\ref{prop:evenrestr}. Put
\[
  a=\min_{\substack{X,X'\subseteq\Iodd\\X\cap X'=\varnothing}}
    \left(k-k_X+z-z_{X'}+
                 \sum_{i\in\Iodd\setminus(X\cup X')}(b_i-1)\right).
\]
With the three marked directions at each center fixed, the odd
configurations and collision speeds can be chosen so that
$\rk\partial_T\ge a$. Thus the original jet matrix at very
general points has kernel dimension at most $k-a$ and
cokernel dimension at most $z-a$.

In particular, suppose that for every pair of disjoint
subsets $X,X'\subseteq\Iodd$ one has
\begin{equation}\label{q:11}
k_X+z_{X'}\ \le\ \max(k,z)+
                   \sum_{i\in \Iodd\setminus(X\cup X')}(b_i-1).
\end{equation}
Then the original jet matrix has maximal rank at very general
points. One can check \eqref{q:11} using \eqref{q:7} and the indices of
the modified matrices. Explicitly $z_{X'}$ is the value of
\eqref{q:7} for $A'=A+\strictE_{X'}$ minus
$\chi+\sum_{i\in X'}(h_i-3)$. The assertion includes $\Iodd=\varnothing$, when
the test just requires $\min(k,z)=0$.
\end{theorem}

The first assertion bounds the rank gain even if the
inequality for maximal rank fails. Part~IV uses this
quantitative argument with additional conditions along
the marked directions.

\subsection{Realizing the selected labels by jets}\label{sec:wedges}
In the next two lemmas all vector spaces are finite-dimensional.
The first lemma finds a direction satisfying both rank requirements.
The second detects a nonzero minor of a Laurent family.

\begin{lemma}[Initial jets in a quotient]\label{lem:quotient}
Let $P:M\to S_j$ and $Q:S_\ell\to N$ be fixed linear maps,
$A\subseteq M^*$ and $B\subseteq N$ fixed subspaces. For an integer $a\ge0$ and a general
direction $p$, consider the first $a$ jet functionals of $P$ at
$p$ and the images by $Q$ of the derivatives of $L_p^\ell$ of orders
$0,\ldots,a-1$ with respect to a local parameter at $p$, where $L_p$ vanishes at $p$. In fixed
quotients $M^*/A$ and $N/B$ their respective ranks are
\[
 \min\{a,\dim P(A^\perp)\},\qquad
 \min\{a,\dim Q^*(B^\perp)\}.
\]
The same direction works for both sides and for finitely many
fixed quotients.
\end{lemma}
\begin{proof}
Restriction identifies $M^*/A$ with $(A^\perp)^*$, so the
first rank is that of jet evaluation on $P(A^\perp)$.
For the input let $r=\dim P(A^\perp)$. If $r>0$, the first
$r$ jets at a general point are independent by
Lemma~\ref{lem:binary}. Taking an initial segment or adjoining
further jets gives $\min(a,r)$, also valid for $r=0$.
For the output take $L_p=y-px$ in an affine chart. If
$\lambda\in B^\perp$ and $\xi=Q^*\lambda$, then
\[
 \lambda\big(Q(L_p^\ell)\big)=
      \sum_{s=0}^\ell(-p)^s\binom{\ell}{s}\xi(x^sy^{\ell-s}).
\]
The coefficients recover all values of $\xi$ on a basis.
Differentiating this equality in $p$ pairs the successive
output vectors with $\lambda$. Thus the dual map on $B^\perp=(N/B)^*$ first sends $\lambda$
to this polynomial and then takes its first $a$ jets.
The polynomial space so obtained has dimension $\dim Q^*(B^\perp)$.
The same Wronskian test gives the second rank. The finitely
many nonempty open sets of directions intersect. Changing a local frame or parameter acts
on each initial list by an invertible triangular matrix.
\end{proof}

\begin{lemma}[Leading terms in an exterior power]\label{lem:exterior}
Fix vector spaces $M,N$. Consider a Laurent family of maps
$M\to N$ given by a sum of terms
$\delta^{-w_j}v_j(\delta)\otimes f_j(\delta)$ with regular
factors in $N$ and $M^*$, $w_1>\cdots>w_s>\omega$, and a remainder of order
at least $-\omega$. In exterior degree $p\le s$ only the
first $p$ tensors can attain order $-\sum_{j=1}^p w_j$.
The coefficient is the tensor of the two limiting exterior
products, giving rank at least $p$ if the first $p$ vectors
and the first $p$ functionals are separately independent at zero.
Regular output projections are allowed if independence holds
after projection at zero.

Consider $\sum_i t_i\mathcal D_i(\delta_i)$ with independent
$t_i,\delta_i$, where family $i$ has weights $w_{i1}>\cdots>w_{is_i}$
as above. For $0\le p_i\le s_i$ put $p=\sum_i p_i$. In exterior
degree $p$, taking the coefficient of $\prod_i t_i^{p_i}$ selects
exactly $p_i$ factors from each family. Since each family is
regular in the other parameters, the monomial
$\prod_i\delta_i^{-\sum_{j=1}^{p_i}w_{ij}}$ requires the first
$p_i$ tensors at every $i$. Its coefficient is nonzero under
the same independence hypotheses on the two combined lists.
\end{lemma}
\begin{proof}
Apply the exterior power to $p$ input vectors and expand the
wedge of their images. Two uses of the same rank-one term
give proportional output vectors, even before taking constant
terms. For $p>0$ the largest possible sum of weights therefore
uses the first $p$ summands once each. Using the remainder
even once gives a strictly smaller sum since $\omega<w_p$.
At order $-\sum_{j=1}^p w_j$ only the constant terms of the
regular factors can contribute. Summing over permutations
gives the determinant of the evaluations of the $f_j(0)$ on
the inputs. Thus the coefficient is
\[
 (v_1(0)\wedge\cdots\wedge v_p(0))\otimes
 (f_1(0)\wedge\cdots\wedge f_p(0)).
\]
A regular output projection simply applies its constant term
to the vectors in this formula. The case $p=0$ is the identity
in exterior degree zero.

With several families, first fix the powers of the $t_i$.
The order in $\delta_i$ is then bounded below by the negative
of the sum of its first $p_i$ weights. A higher order here
cannot be offset by another family, which is regular in
$\delta_i$. To attain all the lower bounds at once therefore
requires the indicated terms at every center. Ordering the
combined list of labels in the same way in both wedges gives
the same determinant calculation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:oddtest}]
\emph{Selecting the numbers of jets.}
For each odd center $i$ take $\rho_i=b_i-1$ labeled
copies $(i,j)$, $0\le j\le b_i-2$.
For each copy choose a general vector in $\im P_i^*\subseteq\mathcal K^*$
and independently one in $\im Q_i\subseteq\mathcal C$.
For a set $T$ of copies the two matroid ranks are \[
 \min_{X\subseteq \Iodd}
      \{k-k_X+\#\{\text{copies in }T\text{ outside }X\}\}
\] and the analogous expression with $z-z_X$. To see the
first formula, write $\mathcal V_i=\im P_i^*$ and
$\mathcal V_X=\sum_{i\in X}\mathcal V_i$. Let $r_X(T)$ count
the dimension spanned by $\mathcal V_X$ and the vectors with
labels in $T$. Initially $r_X(\varnothing)=k-k_X$ by \eqref{q:6}.
Adjoining a copy $c$ of label $i$ gives
\[
 r_X(T\cup\{c\})=
        \min\{r_X(T)+1,\ r_{X\cup\{i\}}(T)\}.
\]
Indeed if the current span contains $\mathcal V_i$ there is
no gain. Otherwise its intersection with $\mathcal V_i$ is a
proper subspace, avoided by a general vector. Only finitely
many such spans occur at each choice. Induction gives
\[
 r_X(T)=\min_{Y\supseteq X}\left(\dim\mathcal V_Y+
                 \#\{\text{copies in }T\text{ outside }Y\}\right).
\]
The alternatives in the recurrence are paying one for the
new copy or including its label in $Y$. Take $X=\varnothing$
for the asserted rank. The calculation on the output side
uses $\mathcal V_i=\im Q_i$.

By Lemma~\ref{lem:ed} the largest size of a common independent
set is the minimum over $T$ of the first rank on $T$ plus the
second on its complement. All three minima, over $T,X,X'$,
are finite and may be taken in any order. With $X,X'$ fixed,
each copy outside $X\cup X'$ contributes one whichever side
receives it. Put copies from $X\setminus X'$ in $T$ and
those from $X'\setminus X$ in its complement. Copies of
labels in $X\cap X'$ contribute zero on either side. This gives
\[
 \min_{X,X'\subseteq \Iodd}
  \left(k-k_X+z-z_{X'}+\sum_{i\notin X\cup X'}\rho_i\right),
\] where the sum is over odd indices. Deleting $X\cap X'$
from $X'$ preserves the union, and quotienting by fewer
insertions can only increase $z_{X'}$. Thus a minimizing
pair can be taken disjoint and the minimum is $a$.
Let $a_i$ count the selected copies of label $i$. Independence
of the selected vectors inside each $\mathcal V_X$ gives,
on the two sides of \eqref{q:6},
\begin{equation}\label{q:12}
\sum_i a_i=a,\quad 0\le a_i\le \rho_i,\quad
 \sum_{i\in X}a_i\le k-k_X,\quad
 \sum_{i\in X}a_i\le z-z_X\quad (X\subseteq \Iodd).
\end{equation}

\emph{Realizing the selected numbers of jets at the centers.}
Only the numbers $a_i$ will be retained from this selection.
We must now realize the same ranks with the first $a_i$ terms
of \eqref{q:10} at a single auxiliary direction per center.
Write $\mathcal V_i$ for $\im P_i^*$ on the input side and
$\im Q_i$ on the output side. At a given step let $U$ be the
span of the previously chosen vectors together with any sum
of spaces $\mathcal V_j$ for remaining labels $j\ne i$.
By Lemma~\ref{lem:quotient} in the
quotient by $U$ and Proposition~\ref{prop:polar}, adjoining the
$a_i$ new vectors to $U$ gives dimension
\[
                 \min\{\dim U+a_i,\ \dim(U+\mathcal V_i)\}.
\]
Here $\dim P_i(U^\perp)$ or $\dim Q_i^*(U^\perp)$ equals the
projected dimension of $\mathcal V_i$, by duality. We impose
this condition for every subset of the remaining labels on
each side. There are only finitely many such quotients, so
one direction works for all of them, and can be taken off
the three marked directions.

This is the preceding recurrence with a whole group of $a_i$
copies chosen in a single step. Keeping the auxiliary sums
in $U$ is what allows the induction to proceed to the next
center. At the end the rank on either side is
\[
   \min_X\left(\dim\sum_{i\in X}\mathcal V_i+\sum_{i\notin X}a_i\right).
\]
By \eqref{q:12} every term is at least $a$ and the empty
set gives equality. Thus the two combined lists of limiting
jets are simultaneously independent.

\emph{A nonzero minor of the differential.}
Use local collision scales $t_i\epsilon$ at odd centers, with
independent nonzero scalars $t_i$, and scale $\epsilon^2$ at even
centers. By Section~\ref{sec:filter} the first differential is
$\sum_{i\in \Iodd}t_i\mathcal D_i$. In its $a$th exterior power, take the
coefficient of $\prod_i t_i^{a_i}$. With $T_0$ fixed, we vary
each center in its own parameter $\delta_i$ as in \eqref{q:10}.
The lowest possible exponent of $\delta_i$ is \[
                    \sum_{j=0}^{a_i-1}(1-b_i+j).
\] Lemma~\ref{lem:exterior} with $\omega=0$ gives a nonzero
coefficient at these exponents by independence on both sides.
The independent speeds separate the different distributions
of $a$ terms among the centers, and the pole orders separate
the choices within each center. Thus some $a\times a$ minor
is nonzero. The bound is automatic when $a=0$.

For clarity, the auxiliary degeneration has only been used to
detect a nonzero minor. On charts of constant rank all choices
of lifts and projections can be made by solving linear systems,
so the minors are rational in the original configuration and
speed parameters. In the triangle chart $\delta$ is a local
parameter at $\eta=0$ since $\lambda_2\ne0$. A nonzero
Laurent coefficient therefore detects a minor that is not
identically zero in the original parameters. We can specialize
them away from the poles and the excluded configurations.
Lemma~\ref{lem:lift} then gives the two dimension bounds over
$\CC((\epsilon))$, and openness of rank gives them at very
general points.

\emph{The full-rank case.}
Taking $(X,X')=(\Iodd,\varnothing)$ and
$(\varnothing,\Iodd)$ gives $a\le\min(k,z)$. Since
$k+z-\max(k,z)=\min(k,z)$, condition \eqref{q:11} says
that every term in the minimum is at least $\min(k,z)$.
One of the two dimension bounds is then zero.
\end{proof}

\worked{return}{The sextic by the rank test}
Return to the multiplicities $(3,2,2,2)$ and $(2,2,2,1)$ with four
simple points in Section~\ref{sec:sextic}. Keep the centers at
the first two coordinate vertices. This time take general
simple points and general first directions. By
Lemma~\ref{lem:quartet}, $(\ell_i,h_i)=(5,5),(4,4)$, with
zero directional multiplicities and $b_1=b_2=2$. Each center supplies
at most one polar term. Write $Z$ for the third coordinate to
distinguish it from the dimension $z$.
The six circles in Figure~\ref{fig:sextic} correspond to
$i\le1$, $j\le2$. The four general points reduce the
dimension from six to two. Raising either center leaves
at most four monomials before imposing the simple points, hence
no sections after imposing them. At each step a general point
avoids the base loci of the finitely many nonzero systems, so
these conditions are independent until the system is empty.

Why retain the three directions when their multiplicities are zero?
They constrain the new terms when we lower the centers.
In fact lowering both center multiplicities leaves the kernel unchanged.
The only new terms have $i=2$ or $j=3$. Each corresponding
binary form must vanish in three directions distinct from
the joining line $Z=0$. The coefficient of $y^3$ is a cubic
in $x,Z$ divisible by $Z$ since $i\le2$. Its four distinct
zeros force it to vanish. Now the coefficient of $x^2$ is a
quartic in $y,Z$ divisible by $Z^2$, so the three further zeros
force it to vanish as well. The same holds when lowering just
one center, since the unmodified kernel is contained in either
relaxed kernel and both are contained in the kernel for the
joint relaxation. Thus all four kernel dimensions on this
side equal two. The two insertions increase the index by
$h_1-3=2$ and $h_2-3=1$. Subtracting these increments from
the original cokernel dimension three, in the order
$\varnothing,\{1\},\{2\},\{1,2\}$, gives
\[
 (k_X)=(2,0,0,0),\qquad (z_{X'})=(3,1,2,0).
\]
In particular $k=2$ and $z=3$, as required by $k-z=-1$.
Taking one term at each center satisfies \eqref{q:12}.
Equivalently, in \eqref{q:11} a nonempty $X$ gives
$k_X=0$, and for $X=\varnothing$ the four left sides are
$5,3,4,2$ against right sides $5,4,4,3$.
Theorem~\ref{thm:oddtest} recovers the injectivity proved
by \exref{lifts}{explicit lifts} in Section~\ref{sec:sextic}.

\subsection{Proof of the selection principle}
\begin{proof}[Proof of Lemma~\ref{lem:ed}]
A common independent set has at most $r_1(T)$ elements in
$T$ and at most $r_2(P\setminus T)$ in its complement.
For the reverse inequality fix a common independent set $A$ of
largest size. In a directed graph on $P$, draw $a\to x$ for
$a\in A$, $x\notin A$ if $A-a+x$ is independent in the first
system, and $x\to a$ for the same exchange in the second. Here
$A-a+x=(A\setminus\{a\})\cup\{x\}$. Sources mean the
$x\notin A$ that can be added to $A$ in the first system, and
sinks those addable in the second.

When a vector $x$ is in the span of $A$ in either system,
the coefficient of $a$ in its unique expression is nonzero
exactly when exchanging $a$ for $x$ preserves independence
in that system. This follows by projecting modulo the span
of $A\setminus\{a\}$.

Suppose a shortest source-to-sink path is
$x_0,a_1,x_1,\ldots,a_\ell,x_\ell$. For $\ell=0$ we
can add $x_0$ outright. Otherwise in the first system $x_0$
is outside the span of $A$ and each $x_j$ for $j>0$ is
in the span, since another source would give a shorter path.
The coefficient of $a_j$ in $x_j$ is nonzero. That of $a_i$
for $i<j$ is zero, since $a_i\to x_j$ would be a shortcut.
Modulo the span of the retained elements of $A$ this gives
a triangular matrix with nonzero diagonal. We can therefore
replace $a_1,\ldots,a_\ell$ by $x_1,\ldots,x_\ell$ and add
$x_0$. In the second system read the path backwards. Now
$x_\ell$ is outside the span, and $x_{j-1}$ has nonzero
coefficient at $a_j$ and zero coefficients at $a_i$ for
$i>j$. This gives the same enlarged independent set, a
contradiction.

Let $Z$ consist of the vertices reachable from the sources,
including the sources themselves. For $x\notin A\cup Z$
the first-system expansion of $x$ in $A$ exists since $x$
is not a source. Its support misses $Z$, since an arrow from
a reachable element would make $x$ reachable. Similarly
$x\in Z\setminus A$ is not a sink and all its second-system
coefficients are supported in $A\cap Z$. Thus for
$T=P\setminus Z$,
\[
 r_1(T)+r_2(P\setminus T)=|A\setminus Z|+|A\cap Z|=|A|.
\]
\end{proof}

\section{Finite nef tests for four-point collisions}\label{sec:finite-nef}
For each modified list, two nef classes bound the interval of
degrees in which both $h^0$ and $h^1$ can be positive. An upper
bound for $h^0+h^1$ on this interval will let us apply
Theorem~\ref{thm:oddtest} without computing every dimension in \eqref{q:7}.

\subsection{The classes to test}
Recall the integral replacement $A$ of Section~\ref{sec:symbol}.
At center $i$ its multiplicities are $\ell_i$ and $k_{ia}$,
with $h_i=\ell_i-\sum_a k_{ia}$ and $b_i=\lfloor h_i/2\rfloor$.
For the original vector $\mm$ put $R=\|\mm\|_2$ and set
\[
 k_{i,\Sigma}=\sum_a k_{ia},\quad U=\sum_j m_j^{\mathrm{sing}},\quad
 b_{\mathrm e}=\sum_{i\in \Iev} b_i,\quad t_0=\sum_i(\ell_i+k_{i,\Sigma})+U .
\] At an even center with all three directional multiplicities zero
one may omit all three further blow-ups. In this case $\strictE_i$ denotes the
original exceptional curve and \eqref{q:7} still holds with its restriction of degree
$\ell_i$. Keep all three directions at
each odd center. Let $p_0$ count the retained blow-ups, including
the $p+r$ ordinary points. In the retained basis write
$E_\nu^{\mathrm{tot}}$ for the total exceptional classes and
$\one$ for the vector of $p_0$ ones.
\newpage
\begin{theorem}[Individual nef tests]\label{thm:nefquart}
Assume $h_i\ge2$ at even centers and $h_i\ge4$ at odd centers.
Take the multiplicity vectors of the following divisors.
\begin{equation}\label{q:20}
A-\strictE_J-\strictE_X,\qquad A-\strictE_J+\strictE_{X'},\qquad
                  J\subseteq \Iev,\quad X,X'\subseteq \Iodd .
\end{equation} Replace any directional coefficient $-1$ by zero. This preserves the section space
and Euler characteristic, since the corresponding exceptional curve is fixed and
$\jetlen(-1)=\jetlen(0)$. For each resulting vector $a$ require both classes
\[
  \|a\|_2 H-\sum a_\nu E_\nu^{\mathrm{tot}},\qquad
  \|a+\one\|_2 H-\sum (a_\nu+1)E_\nu^{\mathrm{tot}}
\] to be nef on the indicated surface.
Assume also \begin{equation}\label{q:21}
2\sum_i k_{i,\Sigma}+U+p_0+4|\Iodd|\ \le\ R=\|\mm\|_2.
\end{equation} Then $\mm$ gives exact interpolation in every degree.
\end{theorem}

\guide{Zero multiplicities and retained points}
Take an even quartet $(2,2,2,2)$ and do not raise its center.
Its replacement has multiplicity $4$ at the center and zero multiplicity in all three directions. Omitting the three points gives the local lists $(4)$ and
$(5)$ for the two nef tests. Keeping them gives $(4,0,0,0)$ and
$(5,1,1,1)$. In the latter case $p_0$ also counts three more
blow-ups. Thus omitting a point of multiplicity zero can change the second
nef test even though the original section space is unchanged.

\subsection{Bounding the sum of the two defects}\label{sec:bounds}
Recall that, for $h^2=0$, speciality means that $h^0$ and $h^1$
are both positive. The quantity we bound is
$2h^0-\chi=h^0+h^1$.
For the next lemma consider an arbitrary sequence of $N$ point
blow-ups of the plane, allowing infinitely near points. For a
nonnegative multiplicity vector $a$ of length $N$ put
$\mathcal N(a)=\|a\|_2H-\sum_\nu a_\nu E_\nu^{\mathrm{tot}}$.
We use the total exceptional classes of all $N$ blow-ups and
take $\one$ of length $N$. In Theorem~\ref{thm:nefquart} we
will apply the lemma with $N=p_0$.

\begin{lemma}[Plane endpoints]\label{lem:plane}
Let $a\in\ZZ_{\ge0}^N$, $R_0=\|a\|_2>0$, $R_1=\|a+\one\|_2$,
$t=\sum a_i$ and $D_d=D(d;a)=dH-\sum a_iE_i^{\mathrm{tot}}$.
If $\mathcal N(a)$ and $\mathcal N(a+\one)$ are nef, then in
every special degree $d\ge0$,
\[
 2h^0(D_d)-\chi(D_d)
  \le \tfrac12\max(t-R_0,t+N-R_1)\le(t+N-R_0)/2 .
\]
\end{lemma}
\begin{proof}
For $d\ge0$, $H(K-D_d)=-3-d<0$ gives $h^2(D_d)=0$.
Put $d_0=\lceil R_0\rceil-1$, $d_1=\lfloor R_1\rfloor-2$. In particular
$d_1+3>R_1$ even when $R_1$ is integral.
Since $D_d\mathcal N(a)=R_0(d-R_0)$, nefness gives
$h^0(D_d)=0$ for $d\le d_0$. For $d\ge d_1$ we have
\[
 D_d-K=\mathcal N(a+\one)+(d+3-R_1)H .
\]
Both summands are nef and $d+3-R_1>0$. Its square is
$(d+3)^2-R_1^2>0$, so it is big. Thus $h^1(D_d)=0$ by
Kawamata--Viehweg vanishing \cite{Kaw,Vie}.
A special degree lies strictly between
these endpoints. If they are reversed or consecutive there is
nothing to prove.

Take a line at infinity missing the ordinary centers and
dehomogenize. To handle infinitely near points, express the
fixed divisor $\sum_i a_iE_i^{\mathrm{tot}}$ in prime
exceptional curves. Its coefficients prescribe lower bounds
on the orders of the pullback of a polynomial along those
curves. These conditions define one ideal $I$ in the affine
coordinate ring, since multiplication by a polynomial never
lowers such an order. This description uses no proximity
inequality. The sections in degree $d$ are exactly the elements
of $I$ of degree at most $d$.

Let $h_d=h^0(D_d)$, $h_{-1}=0$ and $b_d=h_d-h_{d-1}$.
Taking the homogeneous part of degree $d$ has kernel the
space for $d-1$, so its image in $S_d$ has dimension $b_d$.
If $b_d>0$, choose an echelon basis with distinct leading
monomials. Let $J$ be the set of their $x$-exponents.
Multiplication by $y$ and $x$ produces leading exponents
$J$ and $J+1$ in degree $d+1$. The union has at least
$|J|+1$ elements, so $b_{d+1}\ge b_d+1$.

For $F_d=2h_d-\chi(D_d)$ we have $F_d-F_{d-1}=2b_d-d-1$.
Thus $F_d$ decreases as long as $h_d=0$, and from the first
positive increment $b_d$ onwards its successive differences
increase. On the latter interval a discretely convex sequence
attains its maximum at an endpoint. The last zero of $h_d$,
if it lies in the interval, has $F_d\le F_{d_0}$. Thus it
suffices to bound the two original endpoints. Using
$R_1^2=R_0^2+2t+N$ gives
\[
 \begin{aligned}
 2F_{d_0}&=R_0^2+t-(d_0+1)(d_0+2)\le t-R_0,\\
 2F_{d_1}&=(d_1+1)(d_1+2)-R_0^2-t\le t+N-R_1 .
 \end{aligned}
\]
Here $d_0+1\ge R_0$ and $d_1+2\le R_1$. The argument
only needs these endpoints when a special degree exists.
\end{proof}

\subsection{Proof of the individual criterion}
\begin{proof}[Proof of Theorem~\ref{thm:nefquart}]
All vectors in \eqref{q:20} have positive norm because even the
lowered center multiplicity is positive. We take the norm and add $\one$ after replacing negative
multiplicities by zero. Every retained zero entry contributes one to
the shifted vector. For any special term
Lemma~\ref{lem:plane} gives
\begin{equation}\label{q:22}
2h^0-\chi\le(t+p_0-R_a)/2.
\end{equation}
Here $t$ is the sum of the entries of $a$ and $R_a=\|a\|_2$.

\emph{Reduction to two special systems.}
The following reduction and identity~\eqref{q:23} use only
\eqref{q:7} and the indices of the modified systems. We will
use them again without the nef tests of this theorem.
Fix disjoint $X,X'\subseteq\Iodd$, put $Z=\Iodd\setminus(X\cup X')$
and choose maximizing sets $J_-,J_+$ in \eqref{q:7} for
$A-\strictE_X$ and $A+\strictE_{X'}$, respectively.
Denote the corresponding divisors by
$D_-=A-\strictE_{J_-}-\strictE_X$ and
$D_+=A-\strictE_{J_+}+\strictE_{X'}$. Write $\widehat D_\pm$
for the divisors obtained from $D_\pm$ by replacing each
multiplicity $-1$ by zero. Let $t_\pm$ and $R_\pm$ be the sums
and norms of these modified multiplicity vectors. Set
$B(J)=\sum_{i\in J} b_i$ for $J\subseteq\Iev$. Then
\[
 \begin{aligned}
 k_X&=h^0(\widehat D_-)-b_{\mathrm e}+B(J_-),\\
 z_{X'}&=h^0(\widehat D_+)-b_{\mathrm e}+B(J_+)
                  -\chi-\sum_{i\in X'}(h_i-3).
 \end{aligned}
\]
In the second line we subtract the index of the relaxed
matrix from its kernel dimension. To compute the corresponding
Euler characteristics, restricting to $\strictE_i\simeq\PP^1$
costs $h_i+1$ when we subtract $\strictE_i$, including when
the three extra blow-ups at an even center are omitted.
Adding $\strictE_i$ at an odd center gains
$\chi(\calO_{\strictE_i}(h_i-4))=h_i-3$. Since distinct
centers are disjoint, these changes add. Starting from
$\chi(A)=\chi+b_{\mathrm e}$ we obtain
\[
 \begin{aligned}
 \chi(\widehat D_-)&=\chi+b_{\mathrm e}-2B(J_-)-|J_-|
                            -\sum_{i\in X}(h_i+1),\\
 \chi(\widehat D_+)&=\chi+b_{\mathrm e}-2B(J_+)-|J_+|
                            +\sum_{i\in X'}(h_i-3).
 \end{aligned}
\]

If $k_X=0$ or $z_{X'}=0$, then \eqref{q:11} follows from
$k_X\le k$ and $z_{X'}\le z$. Assume both positive.
If $\widehat D_-$ is nonspecial, $k_X>0$ forces $h^0(\widehat D_-)>0$,
hence $h^0(\widehat D_-)=\chi(\widehat D_-)$. Substitution gives
\[
 k_X=\chi-\sum_{i\in X}(h_i+1)-\sum_{j\in J_-}(b_j+1)\le\chi.
\]
Thus $k_X+z_{X'}\le\chi+z=k$. Suppose $\widehat D_+$ is nonspecial.
If $h^0(\widehat D_+)>0$, its contribution
to the maximum in \eqref{q:7} is
\[
 \chi+\sum_{i\in X'}(h_i-3)-\sum_{j\in J_+}(b_j+1),
\]
at most the relaxed index, contradicting $z_{X'}>0$. Hence
$h^0(\widehat D_+)=0$. The maximum is then zero, since the term
$J=\Iev$ in \eqref{q:7} is nonnegative. Hence
$z_{X'}=-\chi-\sum_{i\in X'}(h_i-3)\le-\chi$, and
$k_X+z_{X'}\le k-\chi=z$.

\emph{Adding the two bounds.}
It remains to treat the case where both maximizing systems
are special. Put $\Delta_\pm=2h^0(\widehat D_\pm)-\chi(\widehat D_\pm)$.
In the two kernel counts above substitute
$2h^0(\widehat D_\pm)=\chi(\widehat D_\pm)+\Delta_\pm$. The terms
$2B(J_\pm)$ cancel separately. The two copies of $\chi$
cancel against twice the index subtraction in the formula
for $z_{X'}$. This gives
\begin{equation}\label{q:23}
2(k_X+z_{X'})=-2b_{\mathrm e}-\sum_{i\in X}(h_i+1)-\sum_{i\in X'}(h_i-3)
                   +\Delta_-+\Delta_+-|J_-|-|J_+| .
\end{equation}
Raising adds one at the center and can only decrease the
directional entries, even after replacing $-1$ by zero.
Lowering at an odd center subtracts one at the center and
adds one in each of the three directions. Thus
\[
 t_-\le t_0+|J_-|+|X|,\qquad
 t_+\le t_0+|J_+|+2|X'|.
\]
We need a lower bound for the \emph{sum} of the two norms,
since lowering one center need not increase its norm.
Let $w_R$ be the unrounded transformed vector of
Section~\ref{sec:symbol}, omitting any discarded zero entries,
and $a_\pm$ the two vectors used here. Orthogonality gives
$\|w_R\|_2=R$. We claim that
\[
   w_R\cdot(a_-+a_+-2w_R)\ge0,
              \qquad\text{hence}\qquad R_-+R_+\ge2R .
\]
Check this one block at a time. At an even
center no rounding is needed. Raising increases the scalar product
with the unrounded block by at least
$\ell_i-\sum_a k_{ia}=h_i$. At each odd center the unrounded block is
$(\ell_i-\tfrac12,(k_{ia}+\tfrac12)_{a=1}^3)$. Its product with the rounding
displacement $(\tfrac12,-\tfrac12,-\tfrac12,-\tfrac12)$ is
$(h_i-2)/2\ge0$. Raising adds at least $h_i-2$ to this product, since
replacing a multiplicity $-1$ by zero can only increase it.
At a center of $X'$ the minus vector is just the rounded
block since $X\cap X'=\varnothing$. The plus vector differs
from the real block by $(-\tfrac12,\tfrac12,\tfrac12,\tfrac12)$.
Thus the two displacements cancel exactly. Singletons do
not change. This proves the claim by Cauchy--Schwarz.

It follows from \eqref{q:22} that
\[
 \Delta_-+\Delta_+\le t_0+p_0-R+
                (|J_-|+|J_+|+|X|)/2+|X'|.
\]
In \eqref{q:23} substitute this and
$t_0=2b_{\mathrm e}+\sum_{i\in\Iodd}h_i+2\sum_i k_{i,\Sigma}+U$.
The two sums over $X,X'$ leave only the $h_i$ for $i\in Z$.
We get
\[
 \begin{aligned}
 2(k_X+z_{X'})&\le
 \sum_{i\in Z}h_i+2\sum k_{i,\Sigma}+U+p_0-R
                -|X|/2+4|X'|-(|J_-|+|J_+|)/2\\
 &\le 2\sum_{i\in Z}(b_i-1).
 \end{aligned}
\] For the last step use $h_i\le2(b_i-1)+3$ at odd centers,
$3|Z|+4|X'|\le4|\Iodd|$ and \eqref{q:21}. This bounds
$k_X+z_{X'}$ by the sum over $Z$ alone. In particular
\eqref{q:11} holds, so Theorem~\ref{thm:oddtest} proves
exactness in the given degree. The nef hypotheses and
\eqref{q:21} are independent of the degree, as required.
\end{proof}

\begin{corollary}[Even quartets]\label{cor:even}
For a partition into even quartets and singletons, put
$b_i=(\ell_i-\sum_a k_{ia})/2$ and assume each $b_i>0$.
The two nef tests at each $A-\strictE_J$ and the inequality
\[
             2\sum_i k_{i,\Sigma}+U+p_0\le R
\]
give exact interpolation in every degree. Under the same positivity assumption on the $b_i$, even
without the numerical inequality or the nef tests, one has
\[
 h^0(D(d;\mm))\le\max_{J\subseteq \Iev}
   \left(h^0(A-\strictE_J)-\sum_{i\in \Iev\setminus J} b_i\right).
\]
\end{corollary}
\begin{proof}
With $\Iodd=\varnothing$ the only lists in \eqref{q:20}
come from $A-\strictE_J$ and the last term on the left of
\eqref{q:21} vanishes. This gives the first assertion.
For the second, the general kernel has dimension at most
that of the special kernel, by semicontinuity. With no odd
centers, \eqref{q:7} in Proposition~\ref{prop:evenrestr}
computes the latter directly. Neither nefness nor
\eqref{q:21} enters this bound.
\end{proof}

\newpage
\subsection{The endpoint estimate for a ruling}\label{sec:rule}
Part~IV needs the same estimate with fixed fiber degree and
variable fiber coefficient. We give it here to make explicit
the one change in the argument. Restriction to a fiber gives
monotone first differences, while the Euler characteristic is
now linear in the varying coefficient. As in Part~IV, $X$ and $Y$ denote coefficients in the
ruled surface basis. Here $N$ counts point blow-ups.

\begin{lemma}[Ruled endpoints]\label{lem:ruled}
On a marked blow-up of the Hirzebruch surface $\FF_h$ ($h\ge0$),
let $S$ be a section with $S^2=-h$ and let $F$ be a fiber, using pullbacks.
Thus $SF=1$, $F^2=0$ and
$K=-2S-(h+2)F+\sum_i E_i^{\mathrm{tot}}$. Set
$D_Y=XS+YF-\sum_{i=1}^N m_i E_i^{\mathrm{tot}}$ with $X>0$ integral,
$Y$ integral and $m_i\ge0$ integral. Here $Y$ is the coefficient
of the fiber. We also allow real subscripts for numerical classes.
Write $A=\sum m_i^2$,
$T=\sum m_i$ and
\[
 Y_-=\frac{hX}{2}+\frac A{2X},\qquad
 Y_+=\frac{hX}{2}+\frac{A+2T+N}{2(X+2)}-2 .
\]
If both $D_{Y_-}$ and $D_{Y_+}-K$ are nef, then in every special
degree $Y$ one has
\[
 2h^0(D_Y)-\chi(D_Y)
 \le\max\left\{\frac T2-\frac A{2X},
              \frac{T+N}2-\frac{A+2T+N}{2(X+2)}\right\}
 \le\frac{T+N}2-\frac A{2(X+2)} .
\]
\end{lemma}
\begin{proof}
The two real numbers $Y_-$ and $Y_+$ are the zeros of the
two affine functions
\[
 \begin{aligned}
 D_Y^2&=2X(Y-hX/2)-A,\\
 (D_Y-K)^2&=2(X+2)(Y+2-hX/2)-(A+2T+N).
 \end{aligned}
\]
Indeed, subtracting $K$ replaces $(X,Y,m_i)$ by
$(X+2,Y+h+2,m_i+1)$. In both functions the slope is positive.
We will use the last integer strictly below $Y_-$ to force
emptiness and the first integer strictly above $Y_+$ to force
vanishing of $H^1$.
The class $K-D_Y$ pairs negatively with $F$, hence $h^2(D_Y)=0$.
Riemann--Roch gives
$\chi(D_Y)=(X+1)(Y+1-hX/2)-(A+T)/2$.
Since $D_Y-D_{Y_-}=(Y-Y_-)F$, intersection with $D_{Y_-}$
gives $X(Y-Y_-)$, which is negative through
$Y_0=\lceil Y_-\rceil-1$. Thus $h^0(D_Y)=0$ there.
For $Y\ge Y_1=\lfloor Y_+\rfloor+1$ we have
\[
 D_Y-K=(D_{Y_+}-K)+(Y-Y_+)F,\qquad
 (D_Y-K)^2=2(X+2)(Y-Y_+)>0 .
\]
Both terms are nef. Thus $D_Y-K$ is big as well, and adjoint
vanishing gives $h^1(D_Y)=0$. A special system must therefore
satisfy $Y_0<Y<Y_1$.

Choose two distinct fibers $F_0,F_1$ missing the points. The
difference $h^0(D_Y)-h^0(D_{Y-1})$ is the dimension of the
restriction image on $F_0$. Multiplication by the section of $F_1$
embeds this image into the next one, since the section is a unit
on $F_0$. Hence the increments of $h^0(D_Y)$ are
nondecreasing. The Euler characteristic has constant
increment $X+1$, so $2h^0(D_Y)-\chi(D_Y)$ is discretely
convex. The maximum on $[Y_0,Y_1]$ is attained at one of
its endpoints. Using the linear formula for $\chi$ also
at real subscripts, the two values satisfy
\[
 \begin{aligned}
 -\chi(D_{Y_0})&\le-\chi(D_{Y_- -1})=T/2-A/(2X),\\
  \chi(D_{Y_1})&\le \chi(D_{Y_+ +1})
       =(T+N)/2-(A+2T+N)/(2(X+2)).
 \end{aligned}
\]
Here $Y_0\ge Y_--1$ and $Y_1\le Y_++1$, including integral
endpoints. Both values are at most $(T+N)/2-A/(2(X+2))$.
\end{proof}

\newpage
\section{From an open nef set to exact interpolation}
\label{sec:asym}
We return to the marked plane blow-up $Y$ of Section~\ref{sec:symbol}.
Keep all three first directions at each of the $p$ centers and
the $r$ singletons. For the original direction $u$ write
$\repl(u)=D(1;w)$ on $Y$. In the total-transform basis the
entries of $w$ are the center weights $\ell_i^*$, singleton
weights $u_j^{\mathrm{sing}}$ and directional weights $k_{ia}^*$.
Recall $e_i=\repl\strictE_i$, $e_\Sigma=\sum_i e_i$ and
$\kappa=K\repl$. We will verify \eqref{q:11} uniformly near
$u$. When $e_\Sigma>\kappa+2$ we first give an explicit threshold by
Theorem~\ref{thm:nefquart}. For the general proof we return
directly to Theorem~\ref{thm:oddtest}. Relative openness controls
the bounded changes of the multiplicities. Between emptiness and
vanishing of $H^1$ we estimate $h^0$ by varying the degree
or one multiplicity. We then apply the two-system reduction from
Section~\ref{sec:finite-nef} to both parities at once.

\begin{theorem}[An open set of nef classes]\label{thm:asym}
Let $u\in\overline\Omega_n$ be positive on the quartets.
Suppose $\repl=\repl(u)$ lies in a relatively open set of nef
classes in the degree-one slice
$\{D(1;w):w\in\overline\Omega_n\}$ on $Y$. Assume $e_i>0$
for every $i$ and $\kappa>0$. Take $v=1$ or any positive
coefficient $u_j^{\mathrm{sing}}$ or $k_{ia}^*$, and put
$\mu=\min(v,\kappa)$. Suppose that
\begin{equation}\label{q:1}
 e_\Sigma>\kappa+2\mu \qquad\text{or}\qquad
 \max_i e_i>\kappa+\mu .
\end{equation}
For every compact set $Q$ of such incoming directions there is
$M(Q)$ such that \eqref{eq:formula} holds in every degree $d\ge0$
for all nonnegative integral lists $\mm$ with $\mm/R\in Q$ and
$R\ge M(Q)$. The choice of $v$ may vary locally.
In particular, for a single quartet of either type and either parity, one
needs only $e_1>\min(2\kappa,\kappa+v)$.
\end{theorem}

\begin{remark}\label{rem:move}
The condition $\kappa>0$ follows from the relative openness by
Lemma~\ref{lem:irrational}. Use the following order of choices.
First, one may prove nefness on a special configuration with
distinct centers and three distinct directions at each center. Here relative
openness refers to the unit sphere intersected with the
nonnegative orthant, in the coordinates of the weight vector.
Second, pass to a very general configuration. The parameter space
is irreducible. For each integral class in the marked basis the
effective locus is closed by semicontinuity of $h^0$. Excluding
the proper loci leaves only classes effective also at the
chosen special configuration. Intersecting with them transfers all
the real nef inequalities at once, since it is the integral
classes that form the countable list.

Third, when a point must move, work on the open sets of
constant rank for the finitely many systems in that integral
test. Choose a very general tuple there, then fix the other
points. The open sets restrict to neighborhoods of the chosen
point on its parameter space, either the plane for a singleton
or the exceptional curve for a first direction. The rank
calculation is made on this neighborhood. Nefness is used
at the chosen tuple, so no open set of configurations with
all the nef inequalities is needed. The positive coefficient
chosen for $v$ is bounded away from zero on a sufficiently
small compact neighborhood of the incoming direction.
A finite cover makes these estimates uniform.
\end{remark}

\guide{A direct bound using the degree}
With $\repl=D(1;w)$ put
\[
 U^*=\sum_j u_j^{\mathrm{sing}},\qquad
 B=U^*+2\sum_{i,a} k_{ia}^* .
\]
Since $e_\Sigma-\kappa=3-B$, the inequality
$e_\Sigma>\kappa+2$ is equivalent to $B<1$ and implies the first
test in \eqref{q:1} for $v=1$. Here Theorem~\ref{thm:nefquart} already gives
a threshold. Take a compact set of incoming directions whose
transforms lie in the relatively open nef set of
Theorem~\ref{thm:asym}. Assume $e_i\ge\epsilon>0$ and
$1-B\ge\beta>0$. By continuity and compactness there is a
common $0<\rho\le1$ such that $D(1;w')$ is nef on $Y$ for every
nonnegative unit vector $w'$ with $\|w'-w\|_2\le\rho$ for some
corresponding $w$. It suffices to have
\[
          R>\max\{2/\epsilon,\ (n+4p)/\beta,\ 2\sqrt n/\rho\}.
\]
Indeed $h_i=Re_i$ or $Re_i+2$ according to parity. Retain all
directions, so $p_0=n$. Since $k_{ia}=\lfloor Rk_{ia}^*\rfloor$,
the left side of \eqref{q:21} is at most $RB+n+4p<R$.

In either nef test let $\mathbf a$ be the multiplicity vector after replacing
$-1$ by zero and making the indicated shift. In a raised quartet
the errors in the center and in each direction are at most
$3/2$ before adding $\one$. Afterwards they are at most
$5/2$ and $1$, respectively.
Indeed the unmodified errors are zero at an even center
and $(1/2,-1/2,-1/2,-1/2)$ at an odd one. Raising adds
$(1,-1,-1,-1)$, except that the negative entries in the
multiplicity list are reset to zero. Adding $\one$ afterwards
restores each decreased direction, with error at most one
also in the reset case. Thus the squared error on a raised
block is at most $\max\{4(3/2)^2,(5/2)^2+3\}=37/4$.
Lowering an odd block reverses its rounding displacement.
With or without the shift by $\one$, its center error is
at most $1/2$ and its directional errors are at most $3/2$.
The bound $3/2$ per entry also holds without modification.
A singleton changes by at most one. Hence
$\|\mathbf a-Rw\|_2^2\le37p/4+r<3n$.
In particular $\mathbf a\ne0$. If $\|\mathbf a/\|\mathbf a\|_2-w\|_2\ge\rho$, then
$w\cdot\mathbf a/\|\mathbf a\|_2\le1-\rho^2/2$. The squared distance from $Rw$
to the ray of $\mathbf a$ is therefore at least
$R^2(1-(1-\rho^2/2)^2)\ge3R^2\rho^2/4>3n$, a contradiction.
Both nef tests follow. This argument uses no lower bound on
$\kappa$. The proof below allows a smaller $v$ by moving a point.

\subsection{The transition interval}
\label{sec:transition}

Recall from Section~\ref{sec:intro} that $d_+$ is the least
degree with $N_{d_+}\ge\sum_\nu\jetlen(m_\nu)$ for the original
list and $d_-=d_+-1$. It suffices to test these two degrees. Injectivity propagates down by multiplication
by a nonzero line and surjectivity up by multiplication by a line
avoiding the points. The critical twist for the full list is
$R+O(1)$ by the rounding calculation in
Section~\ref{proof:transport}, with $s=n$ there. Each of the
two degrees differs from that twist by at most two, including
when the upper test is square. For each divisor $C$ in
\eqref{q:7} all rounding and exceptional shifts are bounded.
Writing $C=R\repl+B_C$, we have
$\repl C=\repl B_C$ since $\repl^2=0$. Thus
$C^2=2R\repl C+B_C^2$ and $KC=R\kappa+KB_C$.
Riemann--Roch gives \begin{equation}\label{q:13}
C=R\repl+O(1),\quad s=\repl C=O(1),\quad
 \chi(C)=R(s-\kappa/2)+O(1).
\end{equation} All errors here and below are uniform on the chosen compact set of
directions. All shifts affect each quartet by at most one copy of its
$\strictE_i$.

If $s<0$, nefness gives $h^0(C)=0$. For any fixed $\eta>0$, if
$s\ge\kappa+\eta$, then $(C-K)^2=2R(s-\kappa)+O(1)>0$. Write $C-K=D(d';a')$. The multiplicities $a'$ are nonnegative
even where $k_{ia}=0$, since each coefficient of $C$ in
the multiplicity list is at least $-1$ and passing to $C-K$
adds one. Write $\repl=D(1;w)$. As $a'=Rw+O(1)$, the reverse
triangle inequality gives $\|a'\|_2=R+O(1)$, and hence
$\|a'/\|a'\|_2-w\|_2=O(1/R)$. By compactness the normalized
vector belongs to the given relatively open set, including
at boundary directions with zero entries. Since $d'=R+O(1)>0$
and $(d')^2-\|a'\|_2^2>0$ for large $R$, we obtain
\[
 C-K=\|a'\|_2\,D(1;a'/\|a'\|_2)+(d'-\|a'\|_2)H .
\]
Thus $C-K$ is a positive combination of a nef isotropic class
and $H$. It is nef and big, so Kawamata--Viehweg vanishing gives
$h^0(C)=\chi(C)$.

The same endpoints hold for any of the bounded shifts below.
Indeed the only coefficient allowed to decrease further belongs
to the chosen moving point and is bounded below by a positive
multiple of $R$ before that shift.

To interpolate between these two ranges, use the class $V=H$ if
$v=1$, or the total exceptional class for the chosen singleton or
first direction if $v$ is its coefficient. In every case $\repl V=v$. For
bounded integers $t$ put $g(t)=h^0(C+tV)$. Then \begin{equation}\label{q:14}
g(t+1)+g(t-1)\ \ge\ 2g(t)-1 .
\end{equation} For $V=H$ the first differences are dimensions of restriction
images on a line missing all points. They are nondecreasing by
multiplication by a second line, since its restriction is nonzero.

For a singleton or a first direction, blow up the chosen
point last. This is possible since none of the other points
is infinitely near it. Fix the preceding surface, the line
bundle on it and all other data. Write $A_m$ for the
space of sections of the fixed bundle vanishing to order at least $m$ at this
moving point, and $r_m=\dim A_m-\dim A_{m+1}$. At a general position of the moving point,
\[
                           r_{m+1}\le r_m+1 .
\]
Work on a neighborhood of constant jet rank as in
Remark~\ref{rem:move}. There $A_{m+1}$ is a subbundle of
the trivial bundle with fiber $A_0$, the fixed space of
sections before this last blow-up. Thus \emph{each} section
in $A_{m+1}$ at the chosen point extends locally to a family
$f_\lambda$ vanishing to order at least $m+1$ at the moving
point $p(\lambda)$. Choose a motion with tangent
$v_0=p'(0)\ne0$. For a singleton we may restrict to a smooth
curve through the point. For a first direction use the
exceptional curve itself.

In fixed local coordinates and a fixed frame, write the
expansion at $p(\lambda)$ as
\[
 f_\lambda(p(\lambda)+z)=
                F_{m+1,\lambda}(z)+\text{terms of degree at least }m+2 .
\]
Here $z$ is a pair of local variables and the $F_{m+1,\lambda}$
are homogeneous. Differentiate at fixed $z$. All terms through
degree $m$ on the right vanish, while the left side contributes
$\dot f_0(p(0)+z)+D_{v_0} f_0(p(0)+z)$. Hence $\dot f_0\in A_m$
and its degree-$m$ term is $-D_{v_0}F_{m+1,0}$.

The leading forms of $A_j$ have dimension $r_j$ since their
kernel is $A_{j+1}$. We have just mapped the degree-$(m+1)$
space of leading forms into the degree-$m$ one by $D_{v_0}$.
In coordinates with $v_0=(1,0)$ the kernel on all binary forms
of degree $m+1$ is spanned by $y^{m+1}$, giving $r_{m+1}\le r_m+1$.
If $m$ is the multiplicity in $C+tV$, then
\[
   g(t+1)-g(t)=r_{m-1},\qquad g(t)-g(t-1)=r_m .
\]
Using the inequality one index lower gives \eqref{q:14}.
The chosen coefficient is uniformly positive, so the
multiplicities in these bounded shifts are positive for
large $R$.

The corrected function $g(t)+t^2/2$ is discretely convex. For
$0\le s\le\kappa+\eta$ take integers $t_-<0\le t_+$ with \[
 -v-\eta\le s+t_-v<-\eta,\qquad
 \kappa+\eta\le s+t_+v<\kappa+\eta+v .
\]
Take the last integer strictly below $(-\eta-s)/v$ and the
first integer at least $(\kappa+\eta-s)/v$, respectively.
These shifts are uniformly bounded since $v$ is bounded
away from zero. Write $x_\pm=s+t_\pm v$. At the lower
endpoint $g(t_-)=0$ and $x_-+v+\eta\ge0$. At the upper
endpoint
\[
  g(t_+)/R=x_+-\kappa/2+O(1/R)
             \le(x_++v+\eta)/2+O(1/R)
\]
by the upper bound on $x_+$. The same affine majorant
$(s+tv+v+\eta)/2+O(1/R)$ thus works at both endpoints
for $(g(t)+t^2/2)/R$. A discretely convex function lies
below the chord joining its endpoint values, by monotonicity
of its first differences. Evaluating at zero gives
$g(0)/R\le(s+v+\eta)/2+O(1/R)$ on the transition interval.
Outside it we have the separate endpoint formulas. Taking
first $R\to\infty$ for fixed $\eta$ and then $\eta\downarrow0$
gives the uniform bound
\begin{equation}\label{q:15}
\frac{h^0(C)}R\ \le\
    \max\{0,\ s-\kappa/2,\ (s+v)/2\}+o(1).
\end{equation}
We will also use the separate equalities $h^0(C)=0$ for $s<0$
and $h^1(C)=0$ for $s\ge\kappa+\eta$. The error in the bound
alone would not exclude a bounded positive dimension.

This estimate is useful when a point of small positive multiplicity can move.
For a bound independent of that choice we use the moving part
of the linear system instead.

\subsection{A moving-part estimate}
\begin{lemma}\label{lem:moving}
Fix a compact set of the stated directions with $\kappa>0$.
For any effective $C$ as in \eqref{q:13},
\begin{equation}\label{q:18}
h^0(C)/R\le\max(s,\kappa/2)+o(1).
\end{equation} \end{lemma}
\begin{proof}
Fix the bounds implicit in \eqref{q:13}. On any sequence violating
the estimate by a fixed positive amount as $R\to\infty$, we have
$h^0(C)\to\infty$. Remove
the fixed part and call the moving divisor $M$, of plane degree
$d_M$. Here $h^0(C)=h^0(M)$, and pushing the effective
divisors down to the plane gives $h^0(M)\le N_{d_M}$, so
$d_M\to\infty$. Since the fixed part has nonnegative plane
degree, $d_M\le R+O(1)$. Two general members of $|M|$ have
no common component, so $M^2\ge0$. By nefness
$0\le\repl M\le s$. Write $M=D(d_M;\mm')$ and
$\repl=D(1;w)$. Then $\|\mm'\|_2\le d_M$ and
$w\cdot \mm'\ge d_M-s$. Expanding the two squares gives
\[
 \|\mm'/d_M-w\|_2^2\le 2s/d_M,\qquad
 M^2=2d_M\repl M-\|\mm'-d_Mw\|_2^2\le2d_Ms .
\]
Thus $KM/d_M=-3+\sum_\nu \mm'_\nu/d_M=\kappa+o(1)$.
The compact set has a positive lower bound on $\kappa$,
so $KM>0$ eventually.

If a general member $\Gamma$ is integral, restriction gives
$h^0(M)\le1+h^0(\mathcal L)$ for
$\mathcal L=\calO_\Gamma(M)$. We claim $h^0(\mathcal L)\le1+M^2/2$.
This is immediate if $h^0(\mathcal L)=0$. If $h^1(\mathcal L)=0$,
adjunction and Riemann--Roch give $h^0(\mathcal L)=(M^2-KM)/2$.
Now assume $h^0(\mathcal L),h^1(\mathcal L)>0$. As a Cartier divisor
on a smooth surface, $\Gamma$ is Gorenstein, so $\omega_\Gamma$ is invertible
and $h^1(\mathcal L)=h^0(\omega_\Gamma\otimes\mathcal L^{-1})$
by Serre duality. At a smooth point of the integral curve choose
bases of sections of $\mathcal L$ and $\omega_\Gamma\otimes\mathcal L^{-1}$
with strictly increasing orders. Such bases exist by
successive elimination of Taylor coefficients. If the
orders are $\alpha_1<\cdots<\alpha_l$ and
$\beta_1<\cdots<\beta_m$, the products have among their orders
\[
 \alpha_1+\beta_1<\cdots<\alpha_l+\beta_1
     <\alpha_l+\beta_2<\cdots<\alpha_l+\beta_m .
\]
The corresponding products are nonzero by integrality and
independent by their orders. Thus
$l+m-1\le h^0(\omega_\Gamma)=p_a(\Gamma)$.
Adding the Riemann--Roch identity
$l-m=M^2+1-p_a(\Gamma)$ gives $2l\le M^2+2$.
This uses only a smooth point of $\Gamma$, so singularities
elsewhere cause no change.
Thus
$h^0(M)\le2+M^2/2\le 2+d_Ms$ in the integral case.

Otherwise resolve the base points of the moving system. The
image of the resulting morphism must be a curve. Indeed, for
a surface image Bertini's irreducibility theorem gives an
integral general member upstairs and hence also downstairs.
After Stein factorization let $f:\widetilde Y\to B$ be
the morphism with connected fibers. Since
$f_*\calO_{\widetilde Y}=\calO_B$, the group $H^1(B,\calO_B)$
injects into $H^1(\widetilde Y,\calO_{\widetilde Y})=0$.
Thus $B\simeq\PP^1$. The free system comes from a line
bundle of degree $k'>0$ on $B$, so the projection formula
gives $h^0(M)\le k'+1$. Pushing forward the pullback of a
general divisor of degree $k'$ gives $M\sim k'F$, where
$F$ is the pushforward of a general fiber to $Y$.
Two such curves have no common component, so $F^2\ge0$.

If $F^2>0$, integrality gives $(k')^2\le M^2=O(R)$, and
$h^0(M)/R\to0$. If $F^2=0$, then $KF=KM/k'>0$ and
adjunction makes $KF$ even. Thus
\[
   k'\le KM/2=(\kappa/2+o(1))d_M\le(\kappa/2+o(1))R .
\]
Together with the integral case this contradicts any fixed
positive excess over \eqref{q:18}, proving uniformity.
\end{proof}

\subsection{The two systems that could obstruct lifting}
\begin{proof}[Proof of Theorem~\ref{thm:asym}]
We work locally with fixed choices and strict margins, then take
a finite cover of $Q$. At either critical degree, every special
candidate $C$ in \eqref{q:7} satisfies
$0\le s=\repl C\le\kappa+o(1)$ by the two endpoints of
Section~\ref{sec:transition}. Indeed, a positive $h^0$ rules
out $s<0$ and a positive $h^1$ rules out $s\ge\kappa+\eta$
for each fixed $\eta>0$ once $R$ is large. Keep any coefficient
$-1$ when computing $s$, even though replacing it by zero
preserves $h^0$ and $\chi$. In \eqref{q:15} the term
$2s-\kappa$ after doubling is at most $s+o(1)$, so
$2h^0(C)/R\le s+v+o(1)$. By \eqref{q:18} the same bound
holds with $\kappa$ in place of $v$, since
$2\max(s,\kappa/2)\le s+\kappa+o(1)$ here.
Take the smaller bound and subtract twice the Euler
characteristic in \eqref{q:13} to estimate $2h^1(C)$.
As $h^2(C)=0$, this gives
\begin{equation}\label{eq:bothdefects}
 \frac{2h^0(C)}R\le s+\mu+o(1),\qquad
 \frac{2h^1(C)}R\le\kappa-s+\mu+o(1).
\end{equation}

Suppose \eqref{q:11} fails for disjoint $X,X'\subseteq\Iodd$.
Write $Z=\Iodd\setminus(X\cup X')$ and $e_T=\sum_{i\in T}e_i$.
Recall from the proof of Theorem~\ref{thm:nefquart} the maximizing
even sets $J_-,J_+$ in \eqref{q:7}. Here we need the signed divisors
\[
 D_-=A-\strictE_{J_-}-\strictE_X,\qquad
 D_+=A-\strictE_{J_+}+\strictE_{X'} .
\]
Passing to $\widehat D_\pm$ in Section~\ref{sec:finite-nef}
preserved $h^0$ and $\chi$, hence also $h^1$ by vanishing of
$H^2$. For intersections with $\repl$ we keep the coefficients
$-1$ in the multiplicity vectors of $D_\pm$.
Both are special by the reduction in
Section~\ref{sec:finite-nef}. In particular the two dimensions
are positive before any limit is taken. To quantify this,
write $c_Z=\sum_{i\in Z}(b_i-1)$. Failure means
$k_X+z_{X'}>\max(k,z)+c_Z$. Subtracting $z_{X'}\le z$
and $k_X\le k$ separately gives
\[
 \min(k_X,z_{X'})>c_Z=Re_Z/2+O(1),
\]
since $h_i=Re_i+2$ at odd centers and $b_i=\lfloor h_i/2\rfloor$.
Adding the two bounds in \eqref{eq:bothdefects} gives
$\Delta_\pm/R\le\kappa/2+\mu+o(1)$ for
$\Delta_\pm=h^0(D_\pm)+h^1(D_\pm)$. In \eqref{q:23}
the term $2b_{\mathrm e}$ accounts for all even $Re_i$,
and the sums over $X,X'$ account for the odd ones outside
$Z$, up to bounded errors. Thus
\[
 2e_Z+O(1/R)\le\frac{2(k_X+z_{X'})}R
       \le\kappa+2\mu-e_\Sigma+e_Z+o(1).
\]
In particular $e_\Sigma+e_Z\le\kappa+2\mu+o(1)$, excluding
the first inequality of \eqref{q:1}.

Now choose a quartet $i_0$ with $e_{i_0}>\kappa+\mu$. On a smaller neighborhood
choose $\varepsilon>0$ with $e_{i_0}\ge\kappa+\mu+\varepsilon$.
If $i_0\in Z$, then $e_\Sigma+e_Z\ge2e_{i_0}>\kappa+2\mu$
with a uniform margin, a contradiction. Also
\[
   e_\Sigma-e_{i_0}\le\kappa+2\mu-e_{i_0}+o(1)
                   \le\mu-\varepsilon+o(1).
\]
If $i_0\in\Iev$, the identities
\[
 k_X=h^0(D_-)-\sum_{i\in\Iev\setminus J_-}b_i,\qquad
 z_{X'}=h^1(D_+)-\sum_{i\in J_+}(b_i+1)
\]
follow from \eqref{q:7} and the change of index. Indeed,
subtracting the relaxed index from the maximizing kernel
expression leaves $h^1(D_+)$ minus the penalties for
$J_+$. Both $2h^0(D_-)/R$ and $2h^1(D_+)/R$ are bounded by
$\kappa+\mu+o(1)$ by \eqref{eq:bothdefects}. If $i_0\notin J_-$,
the first identity subtracts $b_{i_0}$ from $h^0(D_-)$, and
if $i_0\in J_+$ the second subtracts $b_{i_0}+1$ from $h^1(D_+)$.
Either contradicts positivity because $2b_{i_0}/R=e_{i_0}$.
Hence $i_0\in J_-\setminus J_+$. If $i_0\in\Iodd$, it belongs to
$X\cup X'$. In both cases $e_{i_0}$ enters the difference below
with a plus sign, and every other $e_i$ with coefficient at
least $-1$. Consequently
\[
 \repl D_+-\repl D_-=e_X+e_{X'}+e_{J_-}-e_{J_+}
       \ge e_{i_0}-(e_\Sigma-e_{i_0})>\kappa
\]
with a uniform margin. Yet for two special systems both
intersections belong to $[0,\kappa+o(1)]$. This contradiction
proves \eqref{q:11} in the two critical degrees. There are
only finitely many parities and subsets, and finitely many
of the chosen neighborhoods cover $Q$. Taking the largest
threshold and propagating the two ranks proves the theorem.
Zero singleton
multiplicities cause no change. In the adjoint test they become one,
and only a coefficient bounded away from zero is used for
the moving-point estimate.
\end{proof}

\begin{remark}\label{rem:prescribed-parity}
For a prescribed parity pattern there is another sufficient
condition. It is enough that some $i_0\in\Iodd$ satisfy
$e_{i_0}>\kappa+e_{\Iev}$. In particular $e_{i_0}>\kappa$ suffices
if all quartets are odd. As in the theorem, take compact sets
with strict margins for the pattern in question.

Indeed failure of \eqref{q:11} requires $k,z>0$. Take one
maximizer $J$ in \eqref{q:7} for the unmodified system and
put $C=A-\strictE_J$. The even penalties give
$k\le h^0(C)$ and $z\le h^1(C)$, so $C$ is special.
Since $h^2(C)=0$, the smaller of the latter two dimensions
is $h^0(C)-[\chi(C)]_+$. With $s=\repl C$,
\eqref{q:13} and \eqref{q:18} yield
\[
 \min(k,z)/R\le\max(s,\kappa/2)-[s-\kappa/2]_++o(1)
                                  \le\kappa/2+o(1).
\]
But failure gives $\min(k,z)>Re_Z/2+O(1)$, so $i_0\notin Z$.
The two special systems in the proof then satisfy
$\repl D_+-\repl D_-\ge e_{i_0}-e_{\Iev}>\kappa$ with a uniform
margin, a contradiction.
\end{remark}

\subsection{A numerical application}
\begin{samepage}
\begin{corollary}\label{cor:cap}
Take $n\ge35$, $u\in\RR^n$ with $\|u\|_2=1$ and $S=\sum_\nu u_\nu>\sqrt{n-1}$.
Order the coordinates decreasingly, form consecutive quartets,
and retain the last $r=n\bmod4$ entries as singletons.
Then every $e_i>0$ and $e_\Sigma>\kappa+2$.
For $n=35$ and for $n\ge37$ one also has $\kappa>0$.
For all $n\ge35$, if the transformed direction has a
relative nef neighborhood on the corresponding marked
surface, then exact interpolation holds at large scale
in a neighborhood of $u$.
\end{corollary}
\end{samepage}
\begin{proof}
The projection of $\one$ onto the line through $u$ gives
$\|Su-\one\|_2^2=n-S^2<1$. Thus $0<Su_\nu<2$ for every $\nu$.
For any vector $v_0$ supported on four labels with entries
$(1,-1,-1,-1)$ we have
\[
 S\,v_0\cdot u=-2+v_0\cdot(Su-\one)<-2+\|v_0\|_2=0 .
\]
In particular each entry is smaller than the sum of any three others.
Put $p=(n-r)/4$, the number of quartets.
In a sorted quartet $x_i\ge y_i\ge z_i\ge w_i$ the pair sums give
\[
 \begin{aligned}
 \sum_a k_{ia}^*
 &=x_i-w_i+\tfrac12|(x_i-y_i)-(z_i-w_i)|
                       \le\tfrac32(x_i-w_i),\\
 e_i&=\min\{2w_i,y_i+z_i+w_i-x_i\}>0 .
 \end{aligned}
\]
Since $w_i\ge x_{i+1}$ and each singleton is at most $w_p$,
\[
       B\le3\sum_i(x_i-w_i)+r w_p
        \le3x_1-(3-r)w_p\le3x_1 .
\]
Apply Cauchy--Schwarz to the remaining $n-1$ entries. With
$s=\sqrt{n-1}$ we obtain
\[
 (s-x_1)^2<(S-x_1)^2\le (n-1)(1-x_1^2),
 \qquad\text{hence}\qquad nx_1<2s .
\]
Thus $B\le3x_1<6s/n<1$ for every $n\ge35$, since
$n^2-36(n-1)=(n-35)(n-1)+1$. We have
$2\kappa=S+B-6$ by summing the transformed weights, so
$\kappa>0$ for $n\ge37$. To treat $n=35$ and prepare for
the case $n=36$, use $\|Su-\one\|_2<1$ once more. On
any set $J$ of $j>0$ labels Cauchy--Schwarz gives
\[
                  S\sum_{\nu\in J} u_\nu>j-\sqrt j.
\]
At $n=35$ the three singletons contribute at least
$(3-\sqrt3)/\sqrt{35}$ to $B$, so
$S+B>\sqrt{34}+(3-\sqrt3)/\sqrt{35}>6$.

Keep the grouping fixed on a neighborhood of $u$. By continuity,
$B<1$ and $e_i>0$ persist even if equal entries change order.
Under the relative nef hypothesis the direct bound after
Remark~\ref{rem:move} applies on a smaller compact neighborhood.
\end{proof}

\begin{remark}[The role of the grouping at thirty-six points]\label{rem:thirtysix}
At equal weights, $p$ quartets and $r$ singletons give
$(2^p,1^r)/\sqrt n$ at the ordinary points, with zero
weights in the first directions. Thus
$\kappa=(2p+r)/\sqrt n-3$. Nine quartets at $n=36$ give
$\kappa=0$. The class on the nine centers is nef by
the cubic, but Lemma~\ref{lem:irrational} rules out the
required relative nef neighborhood. In fact, keep the
four entries in each quartet equal and vary the weights
slightly between quartets on the unit sphere. Then
$S>\sqrt{35}$ still holds, while $B=0$ and $S<6$.
The list at the nine centers is a unit vector with sum
$S/2<3$. The cubic has positive intersection $3-S/2$
with this class. Choose the variation so that at
least one center weight is irrational. Lemma~\ref{lem:irrational}
then excludes nefness already at the nine centers. The
zero weights in the three directions just give a pullback. For every
variation with $\kappa\le0$, including rational ones,
the same lemma excludes a relative nef neighborhood.

There is a numerical alternative whenever $n=36$ and
$\kappa\le0$. Keep the first eight quartets and leave the
last four labels as singletons. Their sum $T$ satisfies
\[
      2/S<T\le 4S/36\le2/3 .
\]
The new cost $B'$ satisfies
\[
 T\le B'\le B+T\le 6-S+T<6-\sqrt{35}+2/3<1.
\]
Indeed $B'$ removes the final quartet's nonnegative
directional cost and adds $T$. Since $S>\sqrt{35}$,
$S+B'\ge S+T>S+2/S>6$, and the eight remaining $e_i$
are positive. At equal weights $T=2/3$ and $B'=T$, so the
new $\kappa$ is $1/3$. The strict inequalities $B'<1$,
$\kappa>0$ and $e_i>0$ persist locally with the grouping fixed.
Applying Theorem~\ref{thm:asym} still requires a relative
nef neighborhood on the surface with eight centers,
their first directions and four singletons. A nef class
at the former nine centers supplies no such neighborhood.

For the homogeneous conclusion itself see \cite[Theorem~1.1]{Z36}.
For $n\equiv1\bmod4$ that argument leaves five singletons,
whereas Corollary~\ref{cor:cap} leaves one.
\end{remark}

\addtocontents{toc}{\protect\addvspace{4pt}}
\section*{Lean formalization}
The Lean~4 formalization treats Parts~I and~II together.
The last three conjuncts of
\href{https://github.com/hanz-g/Exact-Plane-Interpolation/blob/d897ab1ce6d4f49fa41952c74706946e41776b4e/results/epi-i-ii/Lean/EPI/I_II/Explicit.lean}{\texttt{EPI.I\_II.simultaneous\_explicit}}
concern this paper. The joint statement uses only constants from
Lean and Mathlib. Its proof also uses the auxiliary library TauCeti.

For Theorem~\ref{thm:finite}, the fourth conjunct writes the
outer spaces as $H^0(Y,D_0\otimes\mathcal I_p^\ell)$, where
$\mathcal I_p$ is the ideal sheaf of $p$. On the inner plane,
\texttt{planeDim} uses a strict degree bound. Its arguments
$k$ and $k+1$ therefore correspond to degrees $k-1$ and $k$.
When $T=\jetlen(k)$, the statement requires only the lower
degree on the plane and multiplicity $k$ at the center.

For Theorem~\ref{thm:transport}, the fifth conjunct gives the
insertion map and its inverse and proves smoothness in both
directions. The two components of the inverse are \texttt{collapse},
which replaces the block by its norm, and \texttt{peelBlock},
which divides the block by that norm. The same conjunct proves
exactness uniformly on compact sets of directions with the
threshold \eqref{eq:threshold}, called \texttt{Chord.threshold}
in Lean.

For Theorem~\ref{thm:multi}, the last conjunct assumes explicitly
that $H^0(Y,D_0)$ is finite-dimensional. Recall that $H_J$
counts sections after raising the multiplicities at the centers in
$J$. In terms of the point ideals the count is
\[
 H_J=h^0\left(Y,D_0\otimes
      \prod_{i\in I}\mathcal I_{p_i}^{\,k_i+\one_J(i)}\right),
\]
where $\one_J$ is the indicator of $J$. The formalization identifies
both expressions in \eqref{eq:multi} with $\min_\varphi M_\varphi(\mathbf k)$
and proves the bounds for $h^0_{\mathrm{gen}}(D)$ on a dense open
set of ordered configurations.

The \href{https://github.com/hanz-g/Exact-Plane-Interpolation/blob/d897ab1ce6d4f49fa41952c74706946e41776b4e/results/epi-i-ii/Statements.md\#paper-ii}{index of formalized results}
links 31 numbered results in this paper to Lean declarations,
including results outside the joint statement. Examples are the
first differential in Lemma~\ref{lem:lift}, the limit ideal in
Lemma~\ref{lem:quartet} and the open nef set criterion in
Theorem~\ref{thm:asym}.

\section*{Declaration of generative AI use}
I developed the framework and directed the research.
Under my guidance, \mbox{GPT Astra~6.3} extended both exact
degeneration and Biran-type gluing to the level of generality
presented here. It also carried out much
of the Lean~4 formalization. Claude and Gemini assisted with
auditing and editing. I reviewed and revised the manuscript
and take full responsibility for its content and mathematical
correctness. For the full account see
\cite[``Use of AI and verification'']{I}.

\end{document}